\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  american,
  11pt,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
  \usepackage{mathrsfs} % script math alphabet under pdfLaTeX
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifPDFTeX
\else
\babelfont{rm}[BoldFont=lmroman10-bold.otf,ItalicFont=lmroman10-italic.otf,BoldItalicFont=lmroman10-bolditalic.otf]{lmroman10-regular.otf}
\fi
\ifLuaTeX
  \usepackage{selnolig} % disable illegal ligatures
\fi
\usepackage{microtype}
\usepackage{etoolbox}
\allowdisplaybreaks[2]
\AtBeginEnvironment{longtable}{\footnotesize\setlength{\tabcolsep}{4pt}}
\AtBeginDocument{\hypersetup{pdfauthor={HUANG Man},pdfsubject={Joint compatibility and calibration-radius inference},pdfkeywords={moment problem, partial identification, heterogeneous mixtures, finite-sample testing}}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Separate fits and joint compatibility in heterogeneous coverage: finite-label models with shared calibration},
  pdfauthor={HUANG Man},
  pdflang={en-US},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Separate fits and joint compatibility in heterogeneous coverage:
finite-label models with shared calibration}
\author{HUANG Man\\[3pt]\small Independent Researcher, Shanghai, China\\\small\href{mailto:huangman@technocentrics.com}{huangman@technocentrics.com}\\\small ORCID: \href{https://orcid.org/0009-0003-3809-5105}{0009-0003-3809-5105}\qquad Zenodo version DOI: \href{https://doi.org/10.5281/zenodo.24412395}{10.5281/zenodo.24412395}}
\date{11 November 2026}

\begin{document}
\maketitle

\section{Abstract}\label{abstract}

Two preparation experiments can each fit a heterogeneous coverage model
and still fail a shared-environment explanation. We characterize joint
compatibility for finite-label probability representations with
half-step source probes and pointwise calibration error. Absolute
weaker-source void probabilities require the weighted calibration
marginals to share mass at least \(\kappa=(\beta_1+\beta_2-1)_+\).
Combining this observed budget with exposure moments and a shared
calibration band gives an exact criterion for the closure of the
representation. A deterministic-anchor example requires error radius
\(0.10376\) for separate fits and \(0.33048\) for joint compatibility.
On an explicit three-moment family, matching bounds identify the
first-order heterogeneous coefficient \(\sqrt\kappa\); four environments
preserve the anchors and give second-order stability of the minimum
radius over unknown centers. A calibration-preserving moment repair and
response-opening geometry yield sharp local inverse bounds with unknown,
unequal group masses and first anchors. For prescribed mass and
standard-deviation envelopes \(p_n,h_n\) with \(h_n^2\le bp_n\), the
matching radius-estimation risk is
\(\min\{1,[n^{-1/2}+\min(h_n,n^{-1/4})]/p_n\}\). Uniform consistency has
a corresponding two-scale necessary and sufficient criterion. Unknown
envelopes introduce distinct adaptation costs. An interval honest over
the full envelope union has matching expected diameter
\(\min\{1,n^{-1/4}/p_n\}\) even on the deterministic subclass. Under
uniform protection of the deterministic regular risk, point estimators
pay a sharp logarithmic cost elsewhere: one scale-free thresholded
projection attains
\(\min\{1,[n^{-1/2}+\min(h_n,(\log(en)/n)^{1/4})]/p_n\}\), and a
constrained-risk lower bound matches it. The larger mass-unrestricted
moment class admits no uniformly consistent radius estimator.
Simultaneous Bernoulli confidence events also give finite-sample
compatibility certificates.

\textbf{Keywords:} truncated moment problem; heterogeneous mixtures;
shared calibration; overlapping measures; partial identification;
finite-sample testing.

\section{1. Introduction}\label{introduction}

Can two preparation experiments that are separately consistent with
heterogeneous coverage be explained by the same environment and a shared
calibration? Separate fits constrain two response curves. Joint
compatibility also constrains how their latent exposure and calibration
laws can occupy one probability space. This paper identifies the
information that makes those requirements differ.

Each experiment records a terminal binary void response under three
source settings and two affine source probes. An environment is drawn
before controlled Poisson births and held fixed during a complete
repeat. The calibration can vary with that environment, subject to a
pointwise error band shared by both preparations. Conditional thinning
gives a mixture-of-exponentials probability representation. The weaker
probe has an absolute void probability \(\beta_j\) in preparation \(j\);
dividing the other probabilities by it gives the familiar normalized
moment problem.

The absolute probabilities supply an additional joint restriction. Each
weighted calibration marginal is a submeasure of the same environmental
probability law. Their common mass must therefore be at least
\(\kappa=(\beta_1+\beta_2-1)_+\). Theorem 1 combines this observed mass
budget with the exposure-response moments and the calibration band, and
proves an exact compatibility boundary for the closure of the
finite-label representation. If \(\beta_1+\beta_2\le1\), separate
expanded profiles can be assembled on disjoint active environment
blocks. Above that threshold, their required common mass can make the
separate fits incompatible.

The identification difference has an explicit magnitude. The
separate-fit benchmark places both preparations inside one calibration
band while allowing their weighted environmental laws to be allocated
independently. Take equal anchor exposure \(r=1/2\), weaker-source void
probability \(\beta=3/4\), and normalized intermediate responses
\((t_1,t_2)=(3/5,4/5)\). Corollary 2.1 gives:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Requirement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact minimum calibration-error radius
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Approximate value
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Separate preparation fits within one error band & \(\log(4/3)/(4\log2)\)
& \(0.10376\) \\
Shared environment and calibration & \(\log(5/2)/(4\log2)\) &
\(0.33048\) \\
\end{longtable}
}

At error radius \(1/8\), each experiment fits its own heterogeneous
coverage explanation inside the common band, while the pair has no joint
representation. Theorem 2 derives the full fixed-band boundary for
unequal deterministic anchors. Theorem 3 extends the exclusion to
heterogeneous anchors through observable quadratic deviations. Its
example passes both separate expanded profiles and the earlier
determinant allowance; a fixed rational linear certificate still rejects
it. These results quantify the joint identification gained by retaining
absolute source-void probabilities.

Theorems 4--5 resolve the local effect of heterogeneous anchors.
Centering at the observed first moment improves the response remainder
to variance plus calibration width times standard deviation. For equal
weak-source masses above one half and anchor mean \(r\le e^{-2}\), a
common-block variance calculation identifies the exact first-order
joint-boundary coefficient. Four environments attain it on the explicit
three-moment family (22e); the upper bound permits every admissible
third anchor. Along this family the minimum radius over unknown centers
stays within \(O(\sigma^2)\) of the realizing radius, whereas replacing
the heterogeneous anchors by a point mass raises the required radius by
an explicit positive multiple of \(\sigma\). Here \(\sigma\) is the
normalized exposure standard deviation. Corollary 5.1 converts the
radius comparison into a square-root lower modulus in
observed-probability distance and a local \(n^{-1/4}\) estimation lower
bound. Its two comparison arrays each admit a shared-environment
representation.

Theorems 6--7 close the inverse problem on a specified local class. A
moment-repair kernel changes the exposure moments at square-root
transportation cost while preserving calibration marginals. Expanding
the calibration band then opens a two-dimensional neighborhood of
intermediate responses. These two constructions prove a pairwise
square-root upper modulus on an observable regular-moment cone with
fixed weak-source mass and first anchor. The lower-bound arrays belong
to that same class, giving matching \(n^{-1/4}\) estimation risk and
confidence sets with a matching diameter guarantee. A mass-one
counterexample shows that uniform continuity fails on the full model.

Theorems 8--9 allow both preparations' masses and first anchors to be
unknown and unequal. A joint mass adjustment preserves one ambient
calibration law and therefore the updated overlap budget. Affine mean
adjustment and a uniform higher-moment repair then establish the same
pairwise exponent over a prespecified local nuisance class. Estimation
and confidence inversion vary these nuisance parameters jointly with all
other raw probabilities, preserving both \(n^{-1/4}\) matching
conclusions.

Theorems 10--11 quantify the degeneration as masses approach one. Let
\(p\) be the scale of the private masses \(1-\beta_j\). In a specified
triangular frontier tube, the private/common response triangle opens at
order \(p\) rather than \(p^2\). The raw-array modulus consequently has
factor \(1/p\), and matching pairs show minimax risk and
fixed-confidence expected diameter of order \(\min\{1,n^{-1/4}/p\}\).
The critical condition is \(np^4\to\infty\). Corollary 11.1 uses a union
of frontier tubes to attain these rates without knowing the true mass
scale.

For prescribed envelope scales \(p,h\), Theorem 12 enlarges the
standard-deviation envelope from order \(p\) to \(h\) with
\(h^2\le bp\), for a fixed small variance-to-mass budget \(b\).
Two-sided band expansion handles optimal bands near either endpoint or
in the interior. The resulting modulus combines direct moment
replacement at cost \(h\) with square-root repair, giving matching risk
\(\min\{1,[n^{-1/2}+\min(h,n^{-1/4})]/p\}\). The deterministic and
heterogeneous lower pairs belong to this same larger class. This
identifies the transition between the deterministic-anchor edge and the
fourth-root regime.

Theorems 13--14 resolve unknown-envelope inference on the enlarged
class. Joint projection adapts to the unknown mass scale. Honesty over
the full variance-envelope union forces fourth-root expected diameter
even on the deterministic subclass. Point estimation has a different
optimal tradeoff: uniformly preserving the deterministic regular rate
requires replacing the fourth-root term by \((\log(en)/n)^{1/4}\). A
variance-thresholded pair of projections attains this cost, and a
same-model constrained-risk bound proves it necessary.

The statistical analysis turns the compatibility restrictions into
finite decisions. Eighteen Bernoulli frequencies from independently
repeated complete experiments define one simultaneous confidence event.
Theorem 15 uses it for a finite cover of possible central ratios, with
all selected separating directions covered together. Its distance-based
replication order calibrates inference over the full testing class. The
overlap boundary supplies the model-specific identification result, and
the statistical theory supplies its sampling guarantee.

Moment restrictions for exponential mixtures provide the marginal
benchmark. Heckman, Robb and Walker {[}10, abstract{]} describe
nonparametric Bayesian and classical tests, consistent estimation of the
number of discrete support points, and method-of-moments estimation of
the mixing distribution. Robb, Frydman and Robertson {[}11, Section 2,
Proposition 1{]} relate finite-period survival probabilities to positive
semidefinite Hankel matrices and extension to a completely monotone
sequence. Their competing-risk results preserve such restrictions under
stated hazard assumptions {[}11, Sections 3--4{]}. Gaussian and Lobatto
extrema {[}13{]} give the sharp zero-error marginal profiles used here.

Our joint criterion asks whether two marginal fits can occupy one
environmental probability space with a shared calibration band. In each
preparation the normalized exposure law must satisfy its own moment
restrictions. Joint feasibility also requires their weighted calibration
marginals to share at least \(\kappa\) mass, with \(\kappa\) determined
by the absolute void probabilities. Theorem 1 imposes both requirements
simultaneously. Corollary 2.1 and Theorem 3 give explicit arrays
satisfying the separate expanded profiles while violating the joint
condition. These constructions establish strict additional exclusion
power relative to the conjunction of separate marginal feasibility
conditions in the stated finite-label model.

The testing contracts also differ. The three-period test in {[}11,
Section 5, equations (5)--(6){]} uses estimated multinomial
probabilities and a statistic with an asymptotically standard normal
boundary law. Section 6 here constructs simultaneous finite-sample
Bernoulli confidence events and inverts joint feasibility over the
common calibration band. The radius-estimation results concern the
geometry of that joint identified set. Their square-root modulus and
mass-margin degeneration determine the sampling rates under the
observation contract in Section 6.1.

Common-submeasure geometry also appears in robust statistics. For equal
masses \(\beta\), the overlap condition is equivalent to total variation
at most \((1-\beta)/\beta\) between normalized calibration marginals,
the contamination threshold underlying Chen, Gao and Ren's modulus
{[}15, Theorem 3.2{]}. Palomba {[}16, Sections 3--5{]} combines moment
restrictions, population-share neighborhoods and convex duality around a
specified or identified baseline law. Partial transport {[}18, Section
1{]} likewise uses couplings with prescribed mass and dominated
marginals. In the present experiment both weighted calibration marginals
are unknown, each carries its own exposure-response moments, and both
must lie in a shared calibration band. Their compulsory common mass is
determined by observed void probabilities. Resolving these requirements
together yields the explicit source-probability boundary, the exact
calibration radius and the heterogeneous exclusion.

The contribution and its supporting results have distinct roles:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Role
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Object resolved
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Evidence
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Joint identification & Observable weak-source masses, exposure moments
and calibration bands constrained on one environment & Theorems 1--5;
exact boundaries and matching finite-environment constructions \\
Local inverse geometry & Calibration-preserving repair, two-response
opening and its private-mass degeneration & Lemmas 6.1--6.2, 8.1--8.2,
10.1--10.3, 12.1 and 13.1; Theorems 6, 8, 10 and 12 \\
Marginal benchmarks & Separate moment feasibility and simpler profile or
determinant restrictions & Theorems 16--18; explicit arrays comparing
their exclusion power \\
Statistical consequences & Matching risk and honest expected diameter,
the triangular critical boundary and compatibility certificates &
Theorems 7, 9 and 11--15; Corollaries 5.1 and 11.1 \\
\end{longtable}
}

The underlying tools include Poisson marking and thinning {[}1{]},
unknown-link identification {[}2{]}, exponential tilting {[}3{]},
variance-sensitive concentration {[}4{]}, and variance-controlled Jensen
bounds {[}12{]}. Shared-frailty identifiability {[}7{]} provides a
related setting in which heterogeneity and response variation can be
confused. Our observation contract consists of binary terminal responses
and certified source interventions.

The author's public preprints resolve different questions. The survival
paper {[}17{]} establishes a moment criterion for a positive survival
phase under renewed spatial catastrophes. The finite-preparation paper
{[}9{]} identifies response amplitudes through recovery-front speeds and
preparation histories. Its Section 8.3 supplies the
nonlinear-calibration example, and Proposition 8.1 supplies the
finite-cone framework evaluated in Appendix E. Theorems 1--15 here use
the finite-label response representation and certified source relations;
their proofs are self-contained and require no survival criterion,
front-speed estimate or long-time response theorem. References {[}9{]}
and {[}17{]} identify the public version-1 source records used for this
comparison.

Section 2 defines the experiment. Section 3 develops the joint boundary,
the calibration radius and its inference. Section 4 establishes marginal
benchmarks; Section 5 gives response-data obstructions. Section 6 states
the replication contract and confidence construction, Section 7 records
reproducibility, and the appendices supply alternative budgets, count
certificates and the cooperative-model illustration.

\section{2. The preparation experiment and finite-label
model}\label{the-preparation-experiment-and-finite-label-model}

\subsection{2.1. Probability
representation}\label{probability-representation}

Fix an observation time \(T\ge1\) and preparation lengths \(N_1<N_2\).
For proportional preparation one can take \(N_j=\lfloor H_jT\rfloor\),
with fixed \(0<H_1<H_2\). Every arm begins at its preparation start with
no grains. Three settings act during the old stage; the target stage is
common.

An external environment \(E\) is drawn before controlled births and held
fixed during a complete experiment. Conditional on \(E\), births are
Poisson and their grain marks are independent of the controlled birth
realizations and unchanged across settings. The marks specify a grain's
entire shape, lifetime and motion. At the observation point, independent
thinning gives \[
v_{i,j}=1-q_{i,j}
=\mathbb E\!\left[Z_j(E)e^{-\phi_i(E)N_j^*(E)}\right]>0,
\qquad i=1,2,3,\quad j=1,2.                                      \tag{1}
\] Here \(N_j^*\ge0\) is the finite old covering mean per unit rate, and
\(0\le Z_j\le1\) is the common conditional void factor from the target
stage and any control-independent component. We use the star to
distinguish this covering mean from the integer preparation length. The
environment cannot include the future realizations of the controlled
Poisson births. The calibration values \(\phi_i\) and the environmental
distribution are common across preparations. The factors \(Z_j\) and
covering means may depend on preparation.

Equation (1) defines the finite-label probability model tested here.
Across preparations it shares the environmental law and calibration,
while \(Z_j\) and \(N_j^*\) remain preparation-dependent. Ordering the
covering means, imposing a common lifetime kernel or prescribing a
cross-preparation data law defines a smaller class. A specified
space-time grain process may supply these additional relations.

Define the paired responses and determinants \[
\delta_{i,j}=q_{i,j}-q_{1,j}=v_{1,j}-v_{i,j},
\qquad
\mathscr D=\delta_{3,2}\delta_{2,1}
           -\delta_{3,1}\delta_{2,2},                               \tag{2}
\] \[
\ell_{i,j}=\log(v_{i,j}/v_{1,j}),\qquad
L=\ell_{3,2}\ell_{2,1}-\ell_{3,1}\ell_{2,2}.                         \tag{3}
\] These are products of marginal responses, rather than covariances of
experimental observations.

\subsection{2.2. Calibration bands and source
probes}\label{calibration-bands-and-source-probes}

For the ordered-source experiment assume \[
0\le\phi_1(E)\le\phi_2(E)\le\phi_3(E)<\infty.
\] Set \(\Delta_i=\phi_i-\phi_1\) and \[
Y_j=\Delta_3N_j^*,\qquad
dQ_j=\frac{Z_je^{-\phi_1N_j^*}}{v_{1,j}}\,dP,\qquad
u_j=-\ell_{3,j}\ge0.                                                \tag{4}
\] The measure \(Q_j\) weights environments by their reference void
probability and is used by the variance benchmark in Section 4.4.

Where \(\Delta_3>0\), let \(x_E=\Delta_2/\Delta_3\). Where
\(\Delta_3=0\), assign \(x_E=x\). Assume that some common \(x\in[0,1]\)
satisfies \[
|x_E-x|\le\epsilon\quad P\text{-almost surely},\qquad 0\le\epsilon\le1.
                                                                    \tag{5}
\] The value of \(x\) can be unknown. The bound is pointwise in the
environment and cannot be replaced by an unweighted average calibration
error.

Two optional probes act only on the old birth source: \[
\phi_-=\phi_1-s\Delta_3,\qquad
\phi_+=\phi_1+s\Delta_3,\qquad
s>0,\quad \phi_-\ge0\quad P\text{-almost surely}.                     \tag{6}
\] They preserve the original \(Z_j\), environmental distribution,
preparation length and grain marks. Their void probabilities are denoted
\(v_{-,j},v_{+,j}\); extend \(\delta_{a,j}=v_{1,j}-v_{a,j}\) and
\(\ell_{a,j}=\log(v_{a,j}/v_{1,j})\) to \(a=-,+\). Relation (6) is an
externally certified relation between rates. Midpoints of an unknown
laboratory control knob do not certify it. In particular,
\(\phi_1=0<\phi_3\) rules out any positive weaker-probe step at that
environment.

One way to enforce (6) without observing the absolute environmental
rates is to build conditional Poisson source streams with nonnegative
rates \(c(E)\) and \(d(E)\), common marks, and conditionally independent
source noise. Define \[
\phi_1=c+sd,\quad \phi_3=c+(s+1)d,\quad
\phi_-=c,\quad\phi_+=c+2sd.
\] Controlled superposition and thinning then certify \(\Delta_3=d\) and
(6) for every environment. The construction also requires an
intermediate stream at rate \(c+(s+x_E)d\) with the pointwise ratio
budget (5). These are source-design conditions; the terminal frequencies
estimate their consequences. A device exposing only an unknown control
knob supplies neither this decomposition nor the ratio budget
automatically.

Sections 3 and 4.1--4.3 use half-step probes, \(s=1/2\). The variance
certificate in Section 4.4 allows any feasible fixed \(s>0\); its
numerical implementation accepts \(10^{-6}\le s\le1/2\).

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Input or output
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Experimental meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Observed inputs & Five-arm terminal binary frequencies in each
preparation, recorded in independently repeated complete experiments \\
Certified design inputs & A common environmental sampling law, unchanged
target and mark rules across source arms, the affine probe relation (6),
and the pointwise ratio budget (5) \\
Population output & The joint compatibility region for the ten marginal
void probabilities, and the minimum admissible calibration radius in the
equal-anchor case \\
Finite-sample output & A rejection certificate on the simultaneous
confidence event; failure to obtain a strict certificate leaves the data
inconclusive \\
\end{longtable}
}

\section{3. Joint compatibility under a shared
environment}\label{joint-compatibility-under-a-shared-environment}

\subsection{3.1. The exact common-environment
boundary}\label{the-exact-common-environment-boundary}

Throughout Section 3 take \(s=1/2\) in (6). When the ratio varies within
a band, each preparation's intermediate response depends on a joint law
of exposure and calibration. A second restriction comes from the
absolute weaker-probe probabilities, which normalization removes. Use
\(R_j=e^{-\Delta_3N_j^*/2}\) and \(m_{k,j}=v_{a_k,j}/v_{-,j}\), with
\((a_1,a_2,a_3)=(1,+,3)\). Write \[
\begin{aligned}
\beta_j&=v_{-,j},\quad U=x_E,\quad A_j=Z_je^{-\phi_-N_j^*}\in[0,1],\\
\mathbf v_j&=(\beta_j,v_{1,j},v_{+,j},v_{3,j},v_{2,j}),\qquad
g(r,u)=(1,r,r^2,r^3,r^{1+2u}).
\end{aligned}
\tag{7}
\] The joint feasible set in this section is the finite-label interface
(1). For a fixed calibration band \(B=[l,h]\subset[0,1]\), the half-step
representation is \(\mathbf v_j=E[A_jg(R_j,U)]\) on one probability
space, with the same \(U\in B\). In this section the compactified class
permits \(R_j=0\) and describes the closure of the finite-covering-mean
model. Positive \(R_j\) recover actual finite covering means by
\(N_j^*=-\log R_j\), \(Z_j=A_j\), and source rates \((0,1,2,3)\) with
intermediate rate \(1+2U\).

Define \(\mathcal K_B\) as the convex hull of all ten-dimensional
vectors \((a_1g(r_1,u),a_2g(r_2,u))\) with \(a_j\in\{0,1\}\),
\(r_j\in[0,1]\) and \(u\in B\). This compact convex set includes
zero-mass boundaries; the overlap formulation below describes its slices
with \(\beta_j>0\).

Let \(\mathcal M_j(B)\) be the set of finite nonnegative measures
\(\nu_j\) on \([0,1]\times B\) satisfying
\(\int g\,d\nu_j=\mathbf v_j\). Their masses are \(\beta_j\). Denote
their \(U\) marginals by \(\lambda_j\). For two finite measures define
their overlap as \[
\operatorname{ov}(\lambda_1,\lambda_2)
=\int\min\left(\frac{d\lambda_1}{d\rho},\frac{d\lambda_2}{d\rho}\right)d\rho,
\qquad \rho=\lambda_1+\lambda_2,
\qquad \kappa=(\beta_1+\beta_2-1)_+.
\tag{8}
\]

\textbf{Theorem 1 (exact overlap boundary).} Fix \(B\) and
\(0<\beta_j\le1\). The following statements are equivalent.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  The array belongs to the compactified common-environment model with
  \(U\in B\).
\item
  There are \(\nu_j\in\mathcal M_j(B)\) whose calibration marginals have
  overlap at least \(\kappa\).
\item
  There are a common measure \(\gamma\) on \([0,1]^2\times B\) of mass
  \(\kappa\) and residual measures \(\sigma_j\) on \([0,1]\times B\) of
  masses \(\beta_j-\kappa\) such that \[
  \mathbf v_j=\int g(r_j,u)\,d\gamma(r_1,r_2,u)
           +\int g(r,u)\,d\sigma_j(r,u).
  \tag{9}
  \] Thus, if both single-preparation moment sets are nonempty, define
  \[
  \mathcal O_B(\mathbf v)=
  \max_{\nu_j\in\mathcal M_j(B)}\operatorname{ov}(\lambda_1,\lambda_2).
  \tag{10}
  \] The exact compatibility condition is
  \(\mathcal O_B(\mathbf v)\ge\kappa\). The maximum is attained. A
  compatible compactified array has a representation with at most eleven
  environments and \(A_j\in\{0,1\}\). Compatibility with positive
  exposure coordinates gives actual finite covering means; the
  compactified criterion itself includes closure points.
\end{enumerate}

\textbf{Proof.} A common environment induces
\(\nu_j(C)=E[A_j\mathbf1_{(R_j,U)\in C}]\). If \(p\) is its \(U\)
marginal, then \(\lambda_j\le p\), since \(A_j\le1\). The least measure
dominating both marginals has mass
\(\beta_1+\beta_2-\operatorname{ov}(\lambda_1,\lambda_2)\le1\). This
proves (b).

Conversely, choose a common submeasure \(\eta\le\lambda_j\) of mass
exactly \(\kappa\). Disintegrate \(\nu_j\) conditional on \(U\). Taking
the proportion \(d\eta/d\lambda_j\) of each conditional measure produces
submeasures with the same \(U\) marginal \(\eta\). Couple their exposure
coordinates conditionally on \(U\) to form \(\gamma\); the remainders
are \(\sigma_j\). This gives (c).

To reconstruct an environment from (c), use four disjoint blocks. Give
the common block mass \(\kappa\) and weights \((A_1,A_2)=(1,1)\), the
two residual blocks masses \(\beta_1-\kappa,\beta_2-\kappa\) and weights
\((1,0),(0,1)\), and an inactive block mass \(1-\beta_1-\beta_2+\kappa\)
with weights \((0,0)\). Every mass is nonnegative. Unused exposure
coordinates can equal one. This proves (a).

The moment constraints and domination by a common submeasure are closed
under weak convergence on compact spaces. Maximizing the mass of that
submeasure therefore attains (10). The same reconstruction identifies
the feasible arrays with \(\mathcal K_B\). A point in a convex hull in
\(\mathbb R^{10}\) needs at most eleven generators. Replacing zero
exposure nodes by positive nodes shows that this compactified class is
exactly the finite-mean model's closure. \(\square\)

For equal masses \(\beta_1=\beta_2=\beta\), write
\(\mu_j=\lambda_j/\beta\) and use
\(\operatorname{TV}(\mu_1,\mu_2)=\tfrac12\int|d\mu_1-d\mu_2|\). Then
\(\operatorname{ov}(\lambda_1,\lambda_2)=\beta\{1-\operatorname{TV}(\mu_1,\mu_2)\}\).
Condition (10) requires an admissible pair with
\(\operatorname{TV}(\mu_1,\mu_2)\le(1-\beta)/\beta\), automatic when
\(\beta\le1/2\). Setting the contamination share to \(\eta=1-\beta\)
gives exactly the classical threshold \(\eta/(1-\eta)\) in {[}15,
Theorem 3.2{]}. The common-submeasure and coupling construction is
established measure geometry, also used in partial transport {[}18{]}.

The identification problem begins with the admissible pairs: each
unknown marginal must lift to an exposure-calibration measure satisfying
its observed anchor and fractional-response moments inside \(B\).
Theorem 1 resolves that simultaneous feasibility problem through the
observed common-mass budget. Theorems 2--3 then evaluate and separate it
in ways that independent moment fits miss. Retaining \(\beta_j\)
alongside normalized moments preserves the budget; using only the
normalized curves removes it.

The observed mass threshold also determines whether separate expanded
profiles are sufficient; Corollary 16.1 in Section 4.1 establishes the
distinction.

\subsection{3.2. Closed-form boundaries and the minimum calibration
radius}\label{closed-form-boundaries-and-the-minimum-calibration-radius}

Suppose the anchor moments satisfy \(m_{k,j}=r_j^k\) for \(k=1,2,3\),
with \(0<r_j<1\). The first two moments force \(R_j=r_j\) under the
active measure. Define \[
c_j=-2\log r_j,\qquad t_j=\frac{v_{2,j}}{\beta_jr_j},\qquad
L_j=e^{-c_jh},\quad H_j=e^{-c_jl},\quad p=c_2/c_1.
\tag{11}
\] These assumptions describe deterministic anchor exposure, while the
calibration \(U\) and its selection weights can remain heterogeneous.

\textbf{Theorem 2 (closed-form nonzero-error boundary).} For a fixed
nondegenerate band \(B=[l,h]\), the following are necessary and
sufficient for compatibility with finite \(N_j^*\) within (1).

If \(\kappa=0\), require \(L_j\le t_j\le H_j\) for both groups. If
\(\kappa>0\), define \[
C_j^-=\max\left(L_j,\frac{\beta_jt_j-(\beta_j-\kappa)H_j}{\kappa}\right),
\qquad
C_j^+=\min\left(H_j,\frac{\beta_jt_j-(\beta_j-\kappa)L_j}{\kappa}\right).
\tag{12}
\] Require \(C_j^-\le C_j^+\) and, with \[
\Lambda(z)=\frac{(H_1-z)L_1^p+(z-L_1)H_1^p}{H_1-L_1},
\tag{13}
\] also require \[
\begin{array}{ll}
p>1:&(C_1^-)^p\le C_2^+,\quad \Lambda(C_1^+)\ge C_2^-;\\
0<p<1:&\Lambda(C_1^-)\le C_2^+,\quad (C_1^+)^p\ge C_2^-;\\
p=1:&\max(C_1^-,C_2^-)\le\min(C_1^+,C_2^+).
\end{array}
\tag{14}
\] For a singleton \(B=\{l\}\) the condition is simply
\(t_j=e^{-c_jl}\).

\textbf{Proof.} Normalize the common measure of mass \(\kappa\) to a
probability law \(Q\). Its two contributions are \(a_j=E_Qe^{-c_jU}\).
The residual measure of mass \(\beta_j-\kappa\) contributes any scalar
between that mass times \(L_j\) and that mass times \(H_j\). Solving
these two inequalities for \(a_j\) gives exactly (12).

On the common block put \(S=e^{-c_1U}\in[L_1,H_1]\). Then \(a_1=ES\),
\(a_2=ES^p\). For \(p>1\), the exact moment region is
\(a_1^p\le a_2\le\Lambda(a_1)\): Jensen's inequality and the endpoint
chord give the bounds, attained by a point mass and an endpoint mixture;
their mixtures fill each vertical interval. For \(p<1\) the order
reverses. Both boundaries increase with \(a_1\), so projecting the part
over \([C_1^-,C_1^+]\) gives the interval from the left lower boundary
to the right upper boundary. Its intersection with \([C_2^-,C_2^+]\) is
exactly (14). Theorem 1 reconstructs the environment from this common
block and the two residual scalar contributions. All exposure nodes
equal positive \(r_j\), and finite mixtures attain the scalar bounds.
\(\square\)

For equal anchors \(r_1=r_2=r\) and equal weaker voids
\(\beta_1=\beta_2=\beta\), with \(1/2<\beta\le1\), Theorem 2 simplifies
to \[
t_1,t_2\in[L,H],\qquad
\beta|t_1-t_2|\le(1-\beta)(H-L),
\quad L=r^{2h},\ H=r^{2l}.
\tag{15}
\] Each group's private mass \(1-\beta\) carries the difference between
the two responses. This is a restriction on the joint calibration law
even when every exposure moment is already known.

\textbf{Corollary 2.1 (minimum pointwise-error radius).} Let
\(1/2<\beta<1\), \(r\in(0,1)\), \(q=r^2\), \(t_-=\min(t_1,t_2)\),
\(t_+=\max(t_1,t_2)\), and \[
D=\frac{\beta(t_+-t_-)}{1-\beta}.
\tag{16}
\] Compatibility for some central ratio and some error radius exists if
and only if \(q\le t_-\le t_+\le1\) and \(D\le1-q\). When these
conditions hold, put \(z_*=\min(t_-,1-D)\). The exact minimum radius is
\[
\epsilon_*=
\frac{\log[(z_*+D)/z_*]}{-4\log r}.
\tag{17}
\] It is attained with band endpoints \(-\log(z_*+D)/c\) and
\(-\log z_*/c\), where \(c=-2\log r\), and center their midpoint. In
particular \(\epsilon_*\le1/2\). If the conditions fail, no ratio-error
budget restores compatibility. For \(\beta=1\) compatibility requires
\(t_1=t_2\in[q,1]\) and then \(\epsilon_*=0\). For \(0<\beta\le1/2\) the
minimum is instead \(\log(t_+/t_-)/(-4\log r)\), provided both responses
lie in \([q,1]\).

\textbf{Proof.} Write \(s=r^{2h}\) and \(t=r^{2l}\). The equal-anchor
condition (15) is \(q\le s\le t_-\), \(t_+\le t\le1\), and \(t-s\ge D\).
Minimizing the band width is equivalent to minimizing \(\log(t/s)\). At
fixed \(s\), choose \(t=\max(t_+,s+D)\). The resulting ratio decreases
with \(s\), so the largest feasible \(s\) is \(z_*\). Since
\(D\ge t_+-t_-\), the corresponding upper endpoint is \(z_*+D\). This
proves (17), including \(D=0\). Any band of width \(h-l\) fits a
centered radius \((h-l)/2\), and every original pointwise-error band has
width at most \(2\epsilon\). Thus the minimized half-width is exactly
the original model's minimum radius. With no compulsory overlap, each
preparation can use its own deterministic \(U\), giving the last
formula. \(\square\)

For \(r=1/2\), \(\beta=3/4\), \((t_1,t_2)=(3/5,4/5)\), the separate
profiles require only \(\epsilon\ge\log(4/3)/(4\log2)\simeq0.10376\).
The joint model requires \[
\epsilon\ge\frac{\log(5/2)}{4\log2}\simeq0.3304820.
\tag{18}
\] Thus \(\epsilon=1/8\) passes the expanded profiles and fails the
exact common-environment boundary. The observed active-mass overlap
raises the minimum error radius while the exposure moments stay fixed.

Holding the normalized curves fixed exposes a second projection of the
boundary. For \(q\le t_-\le t_+\le1\), compatibility at some radius is
equivalent to \(\beta\le\beta_*=(1-q)/(1-q+t_+-t_-)\). For \(\beta>1/2\)
this rearranges \(D\le1-q\); for \(\beta\le1/2\) it holds automatically
because \(t_+-t_-\le1-q\). In this example \(\beta_*=15/19\): the
minimum radius is \(1/2\) at that mass, and any larger \(\beta\)
excludes joint compatibility even on the full band \([0,1]\). Every
separate normalized moment calculation is identical across these mass
levels.

\subsection{3.3. Observable exclusions with heterogeneous
anchors}\label{observable-exclusions-with-heterogeneous-anchors}

The preceding boundary is exact at deterministic anchors. A necessary
inequality for the full heterogeneous model extends its exclusions to
open sets of arrays. For any \(r\in(0,1)\) define \[
\begin{aligned}
V_j(r)&=v_{+,j}-2rv_{1,j}+r^2\beta_j=E[A_j(R_j-r)^2],\\
m&=\min(\beta_1,\beta_2,1-\beta_1,1-\beta_2),\quad
W_\epsilon(r)=1-r^{4\min(\epsilon,1/2)}.
\end{aligned}
\tag{19}
\]

\textbf{Theorem 3 (stable overlap inequality).} Every array in the full
half-step pointwise-error model satisfies \[
|v_{2,1}-v_{2,2}|
\le r\{|\beta_1-\beta_2|+mW_\epsilon(r)\}
 +3\{\sqrt{\beta_1V_1(r)}+\sqrt{\beta_2V_2(r)}\}.
\tag{20}
\] For equal weaker voids and \(R_1=R_2=r\), its first term is attained
for every \(0\le\epsilon\le1/2\). Thus the mass factor and the
error-band width in that term are sharp. A strict violation persists
under sufficiently small changes of all marginal probabilities.

\textbf{Proof.} Put \(f(U)=r^{2U}\). Theorem 1 decomposes each
calibration marginal into the same common mass and private masses
\(\beta_j-\kappa\). Write \(H=\max_B f\), \(L=\min_B f\). If
\(\beta_1\ge\beta_2\), the difference of the weighted \(f\) integrals is
bounded above by \((\beta_1-\beta_2)H+(\beta_2-\kappa)(H-L)\), and its
negative has a no larger bound. Here \(\beta_2-\kappa=m\), \(H\le1\),
and \(H-L\le1-r^{4\min(\epsilon,1/2)}\). Interchanging labels covers the
other ordering.

Uniformly in \(u\in[0,1]\), the derivative of \(t^{1+2u}\) in
\(t\in[0,1]\) is at most three. Consequently
\(|v_{2,j}-rE[A_jf(U)]|\le3E[A_j|R_j-r|]\le3\sqrt{\beta_jV_j(r)}\).
Combining these bounds gives (20). For sharpness take \(R_j=r\), put the
private masses at opposite endpoints of \(B=[0,2\epsilon]\), and put the
shared mass anywhere in that band. All weights and rates give an actual
finite-mean representation. Continuity gives the final assertion.
\(\square\)

For a nondegenerate example let both active exposure laws put equal mass
at \(0.49,0.51\), and let \(\beta_1=\beta_2=0.9\). Evaluate the
intermediate response at \(U_1=3/8\) in preparation 1 and \(U_2=1/8\) in
preparation 2. Both separate curves are complete two-point mixtures.
Their common anchor moments are \((m_1,m_2,m_3)=(0.5,0.2501,0.12515)\),
satisfying the strict moment conditions (29). Both pass the expanded
profiles with center \(1/4\), error \(1/8\). With \(r=1/2\), \[
V_1=V_2=0.00009,\qquad
|v_{2,1}-v_{2,2}|>0.11078519,\qquad
\text{right side of (20)}<0.06864467.
\tag{21}
\] The new population margin exceeds \(0.04214052\). For the same data
the old determinant is about \(0.47976040\), below its variance
allowance \(0.48183559\) at error \(1/8\). Even the completely
uninformative ratio budget \(\epsilon=1/2\) leaves an overlap-exclusion
margin above \(0.01928519\). Hence interval expansion and the
determinant allowance miss a common-environment obstruction retained by
absolute source-void probabilities. The positive \(V_j\) and strict
margins give an open neighborhood of excluded heterogeneous arrays.
Rational bounds certify the population exclusion.

Inequality (20) also gives a direct finite certificate on the
eighteen-frequency event. Each \(\beta_j=v_{1,j}-\delta_{-,j}\) has an
interval \([\beta_j^-,\beta_j^+]\subset[0,1]\). The expression
\(V_j=(1-r)^2v_{1,j}-\delta_{+,j}-r^2\delta_{-,j}\) has an interval by
absolute-coefficient propagation. If its upper endpoint is negative, the
moment model is already excluded. Otherwise use
\(V_j^+=\max(0,\overline V_j)\), the upper endpoints for \(\beta_j\),
the largest interval value of \(|\beta_1-\beta_2|\), and
\(m^+=\min(\beta_1^+,\beta_2^+,1-\beta_1^-,1-\beta_2^-)\) on the right.
A lower endpoint for the left exceeding that bound rejects. This rule
needs neither safe logarithms nor empirical variance estimates under a
tilted law. Its false rejections, combined with the previous rules,
remain outside the same confidence event.

\textbf{Corollary 3.1 (an explicit linear certificate for arbitrary
calibration).} For every \(r\in(0,1)\) and \(\lambda>0\), the full
half-step model satisfies \[
r\beta_1-r^3\beta_2+v_{2,2}-v_{2,1}
-\lambda\{V_1(r)+V_2(r)\}
\le r-r^3+\frac9{2\lambda}.
\tag{22}
\] This holds for any environmental ratio \(U\in[0,1]\), without a
specified error radius. Interchanging group labels gives the reversed
certificate. Its left side is a linear functional of the observed anchor
and intermediate probabilities, so the radius in (26) applies directly.

\textbf{Proof.} For \(a=1+2u\) and any \(s\in[0,1]\),
\(\pm s^a-\lambda(s-r)^2\le\pm r^a+9/(4\lambda)\) by the derivative
bound and completing the square. Conditional on \(u\), maximizing the
two active contributions is therefore bounded by
\([r-r^a+9/(4\lambda)]_+ +[r^a-r^3+9/(4\lambda)]_+\). Both terms inside
the positive parts are nonnegative because \(r^3\le r^a\le r\). Their
sum is the right side of (22). Averaging proves the result. \(\square\)

For the heterogeneous example, take \(r=1/2\), \(\lambda=150\). The
certified rational support upper bound in (22) is \(0.405\), while the
population left side exceeds \(0.42128519\). This is a fixed rational
separating direction for the full band \([0,1]\), so it also certifies
every central ratio at error \(1/8\). Appendix D gives a finite-count
certificate in this direction. It is an explicit instance of the general
support construction below.

\subsection{3.4. Sharp local boundaries and calibration-radius
stability}\label{sharp-local-boundaries-and-calibration-radius-stability}

The first anchor supplies a centering identity that improves the
heterogeneous remainder in (20). Suppose \(v_{1,j}=\beta_jr\), with
\(0<r<1\). Then \(E[A_j(R_j-r)]=0\). Put \(f_u(t)=t^{1+2u}\) and
\(D_r(u)=\partial_t f_u(r)=(1+2u)r^{2u}\). Define \[
C_r=\sup_{\substack{0\le u,t\le1\\t\ne r}}
\frac{|f_u(t)-f_u(r)-D_r(u)(t-r)|}{(t-r)^2},
\qquad L_r=\max_{0\le u\le1}|D_r'(u)|.
\tag{22a}
\] Both constants are finite. For example, \(C_r\le16/r^2\): within
\(|t-r|<r/2\), the second derivative is bounded by \(12/r\), while
outside that neighborhood the numerator is at most four. Also
\(L_r\le2(1+3|\log r|)\). Subtracting \(D_r(x)E[A_j(R_j-r)]=0\) from the
linear term and applying Cauchy--Schwarz gives \[
\left|v_{2,j}-rE[A_jr^{2U}]\right|
\le C_rV_j(r)+L_r\epsilon\sqrt{\beta_jV_j(r)}.
\tag{22b}
\] Consequently the last term in (20) can be replaced by the sum of
these two remainders whenever the observed first anchors equal
\(\beta_jr\). The original bound remains available for arbitrary first
anchors. With \(V_j=\beta_j\sigma_j^2\), the refined remainder has order
\(\beta_j(\sigma_j^2+\epsilon\sigma_j)\).

Centered Taylor bounds and variance terms are established sensitivity
tools {[}12{]}. Lam {[}19, Theorem 3.1{]} derives local worst-case
expansions under a shrinking KL neighborhood of a baseline distribution.
Here the constraints fix observed exposure moments and compulsory shared
mass; the local problem determines how that mass can be allocated across
two preparations.

The next result resolves the first-order coefficient of the joint
boundary, including the allocation of the compulsory common mass. It
uses a range of anchor means on which the derivative geometry is
monotone. This yields a uniform result for an unknown central ratio.

\textbf{Theorem 4 (matched local joint boundary).} Fix \(1/2<\beta<1\)
and \(0<r\le e^{-2}\). Write \(p=1-\beta\), \(\kappa=2\beta-1\), and
\(\ell_r=-\log r\). For \(0\le\epsilon\le1/2\) define \[
F_\epsilon=r(1-r^{4\epsilon}),\qquad
G_\epsilon=1-(1+4\epsilon)r^{4\epsilon},\qquad
H_\sigma(\epsilon)=pF_\epsilon+\sigma\sqrt\kappa\,G_\epsilon.
\tag{22c}
\] There are constants \(\sigma_0>0\) and \(K<\infty\), depending only
on \(\beta,r\), with the following properties.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Every compatible array with equal weaker voids \(\beta\), common
  normalized first anchor \(r\), and common normalized second anchor
  \(r^2+\sigma^2\), satisfies \[
  |v_{2,1}-v_{2,2}|\le H_\sigma(\epsilon)+2C_r\beta\sigma^2,
  \qquad 0\le\sigma\le\sigma_0.
  \tag{22d}
  \] The central ratio is unrestricted. The bound holds for every
  admissible third anchor.
\item
  Set \(R_+=r+\sigma\sqrt\kappa\) and \(R_-=r-\sigma/\sqrt\kappa\), and
  take \(\sigma>0\) small enough that these nodes lie in \((0,1)\). Let
  both preparations have the same normalized anchor law \[
  \mu_\sigma=\frac1{2\beta}\delta_{R_+}
   +\frac\kappa{2\beta}\delta_{R_-}.
  \tag{22e}
  \] Its first three moments are \(r\), \(r^2+\sigma^2\), and
  \(r^3+3r\sigma^2+(\kappa-1)\sigma^3/\sqrt\kappa\). Among arrays
  matching these three anchor moments and the weaker voids, let
  \(S_\sigma(\epsilon)\) be the supremum of \(v_{2,1}-v_{2,2}\) over the
  compactified shared model with error radius at most \(\epsilon\).
  Uniformly over \(\epsilon\in[0,1/2]\), \[
  H_\sigma(\epsilon)-K\sigma^2
  \le S_\sigma(\epsilon)
  \le H_\sigma(\epsilon)+K\sigma^2.
  \tag{22f}
  \] The lower bound is realized by a four-environment model with
  positive exposure nodes. Thus \(\sqrt\kappa\,G_\epsilon\) is the exact
  first-order heterogeneous correction to this joint support boundary.
\end{enumerate}

\textbf{Proof.} First fix a band \(B=[l,h]\). Here \(h\) is a band
endpoint, not the dispersion parameter \(\sigma\). By Theorem 1,
represent the two active laws using a common block of mass \(\kappa\)
and two private blocks of mass \(p\). Put \(F=f_l(r)-f_h(r)\) and
\(G=D_r(l)-D_r(h)\). For the assumed \(r\), \(D_r\) is decreasing and
convex: with \(a=1+2u\), \(D_r'(u)=2r^{2u}(1-a\ell_r)\) and
\(D_r''(u)=4\ell_r r^{2u}(a\ell_r-2)\). If \(l<h\), then \(G>0\). Set
\(t(u)=(D_r(u)-D_r(h))/G\in[0,1]\).

The zeroth-order intermediate contrast is \(pF-Q\), where
\(Q=\int_{\mathrm{private\ 1}}[f_l(r)-f_U(r)]+\int_{\mathrm{private\ 2}}[f_U(r)-f_h(r)]\ge0\).
Define \(c=\int_{\mathrm{common}}t\in[0,\kappa]\),
\(e_1=\int_{\mathrm{private\ 1}}(1-t)\),
\(e_2=\int_{\mathrm{private\ 2}}t\), and \(e=e_1+e_2\). Since
\(|D_r'(u)|/|\partial_u f_u(r)|\le M_r=(3\ell_r-1)/(\ell_r r)\), we have
\(Ge\le M_rQ\).

For each active law, let \(T_j=\int A_jt^2-(\int A_jt)^2/\beta\) denote
its unnormalized centered second moment. Its means are \(p+c-e_1\) and
\(c+e_2\). Using \(t^2\le t\) on the common and second private blocks,
and \(t^2\le1\) on the first private block, gives \[
\begin{aligned}
\beta(T_1+T_2)
&\le\beta(p+2c+e_2)-(p+c-e_1)^2-(c+e_2)^2\\
&=p\kappa+2\kappa c-2c^2+2(p+c)e_1+(\beta-2c)e_2-e_1^2-e_2^2\\
&\le p\kappa+2\kappa c-2c^2+2\beta e
\le\frac\kappa2+2\beta e.
\end{aligned}
\tag{22g}
\] Here \(T_j=\beta\operatorname{Var}_{\nu_j/\beta}(t)\) is
unnormalized. With \(\bar t_j=\int t\,d\nu_j/\beta\), Cauchy--Schwarz
reads \(|\int(R_j-r)(t-\bar t_j)\,d\nu_j|\le\sqrt{\beta\sigma^2T_j}\).
For the linear Taylor contribution this gives the upper bound
\(\sigma G(\sqrt{\beta T_1}+\sqrt{\beta T_2})
\le\sigma G\sqrt{\kappa+4\beta e}
\le\sigma G\sqrt\kappa+(2\beta\sigma M_r/\sqrt\kappa)Q\). Adding the two
Taylor remainders yields \[
v_{2,1}-v_{2,2}
\le pF+\sigma\sqrt\kappa G
-\left(1-\frac{2\beta\sigma M_r}{\sqrt\kappa}\right)Q
+2C_r\beta\sigma^2.
\tag{22h}
\] Take \(\sigma_0\le\sqrt\kappa/(2\beta M_r)\). A singleton band
follows directly from centering. Interchanging preparations proves the
absolute-value bound. For any band of width at most \(2\epsilon\), the
decreasing exponential and the decreasing magnitude of \(D_r'\) imply
\(F\le F_\epsilon\) and \(G\le G_\epsilon\). This proves (a), uniformly
in the center.

For (b), use the following four atoms. Unused exposure coordinates equal
one.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}rrll@{}}
\toprule\noalign{}
Environmental mass & \(U\) & \((A_1,A_2)\) & Active exposure
coordinates \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(p\) & \(0\) & \((1,0)\) & \(R_1=R_+\) \\
\(\kappa/2\) & \(0\) & \((1,1)\) & \((R_1,R_2)=(R_+,R_-)\) \\
\(\kappa/2\) & \(2\epsilon\) & \((1,1)\) & \((R_1,R_2)=(R_-,R_+)\) \\
\(p\) & \(2\epsilon\) & \((0,1)\) & \(R_2=R_+\) \\
\end{longtable}
}

The masses sum to one. Each preparation has active mass \(\beta\) and
normalized exposure law (22e). Take the central ratio to be \(\epsilon\)
and use the source reconstruction following (7); all covering means are
finite. The two intermediate voids are \[
y_1(\sigma,\epsilon)=\tfrac12 f_0(R_+)+\tfrac\kappa2f_{2\epsilon}(R_-),\qquad
y_2(\sigma,\epsilon)=\tfrac\kappa2 f_0(R_-)+\tfrac12 f_{2\epsilon}(R_+).
\tag{22i}
\] Their difference is \(\tfrac12 F(R_+)-\tfrac\kappa2F(R_-)\), where
now \(F(t)=t-t^{1+4\epsilon}\). Its constant and linear terms are
precisely \(pF_\epsilon\) and \(\sigma\sqrt\kappa G_\epsilon\). Since
\(f_0(t)=t\), (22a) bounds the remainder by \(\beta C_r\sigma^2\),
uniformly over \(\epsilon\). Equation (22d) supplies the matching upper
bound over every law with the same three observed anchor moments; one
may take \(K=2\beta C_r\) in (22f). \(\square\)

The coefficient \(\sqrt\kappa\) records the shared allocation
restriction. Separate variance bounds would allow the larger coefficient
\(\beta\), since \(\beta^2-\kappa=(1-\beta)^2>0\). The common-block
calculation (22g) and the four-atom realization identify the smaller
coefficient exactly. Both the upper bound and its realization keep all
three measured anchor moments; the upper bound permits any alternative
representation of those moments.

\textbf{Theorem 5 (minimum-radius stability and a sharp heterogeneity
correction).} Fix the parameters of Theorem 4 and \(0<\epsilon_0<1/2\).
Let \(\mathbf v^\sigma\) have weaker voids \(\beta\), anchors from
(22e), and intermediate voids \(y_j(\sigma,\epsilon_0)\) from (22i). Let
\(\epsilon_{\rm joint}(\sigma)\) be its minimum error radius in the
compactified model, optimizing over the central ratio. Then, for small
\(\sigma\), \[
\epsilon_0-K_0\sigma^2
\le\epsilon_{\rm joint}(\sigma)\le\epsilon_0.
\tag{22j}
\] One may take \(K_0=3\beta C_r/[4p\ell_r r^{1+4\epsilon_0}]\).
Constants and the small-dispersion range are for fixed
\((\beta,r,\epsilon_0)\). The same bounds hold for the infimum radius
over positive-exposure representations.

For comparison, replace its second and third normalized anchors by
\(r^2,r^3\), preserving \(\beta,r\) and the two intermediate voids, and
denote the minimum radius of this deterministic-anchor array by
\(\epsilon_{\rm det}(\sigma)\). It is feasible for small \(\sigma\) and
satisfies \[
\epsilon_{\rm det}(\sigma)-\epsilon_{\rm joint}(\sigma)
=\sigma\frac{\sqrt\kappa\,[1-(1+4\epsilon_0)r^{4\epsilon_0}]}
 {4(1-\beta)\ell_r r^{1+4\epsilon_0}}
+O(\sigma^2).
\tag{22k}
\] Thus the observed heterogeneous anchors change the required radius at
first order, with an explicit positive coefficient, while the realizing
family's joint radius remains stable to second order around
\(\epsilon_0\).

\textbf{Proof.} The construction gives the upper bound in (22j) using
positive exposure nodes. Put \(d_\sigma=y_1-y_2\). Theorem 4 gives
\(d_\sigma=H_\sigma(\epsilon_0)+O(\sigma^2)\) and, at any compatible
radius \(\epsilon\le\epsilon_0\),
\(d_\sigma\le H_\sigma(\epsilon)+2C_r\beta\sigma^2\). The construction
loses at most \(\beta C_r\sigma^2\) and the outer bound spends at most
\(2\beta C_r\sigma^2\), so
\(H_\sigma(\epsilon_0)-H_\sigma(\epsilon)\le3\beta C_r\sigma^2\). Since
\(H_\sigma'\ge pF_\epsilon'=4p\ell_r r^{1+4\epsilon}\ge4p\ell_r r^{1+4\epsilon_0}>0\)
on this interval, subtraction gives the lower bound. The compactified
minimum exists by compactness of the joint parameter and probability
set. Every positive-exposure representation lies in that set and the
displayed construction belongs to the positive class, proving the
infimum assertion.

For the deterministic comparison, at \(\sigma=0\) the normalized smaller
intermediate response is
\(t_-=(\kappa+r^{4\epsilon_0})/(2\beta)>r^{4\epsilon_0}\), while both
responses lie strictly between \(r^2\) and one. Hence the branch
\(z_*=1-D\) of Corollary 2.1 persists for small \(\sigma\), with
\(D=d_\sigma/(pr)\). On this branch
\(pF_{\epsilon_{\rm det}}=d_\sigma\). Expanding the inverse of this
strictly increasing function gives
\(\epsilon_{\rm det}=\epsilon_0+\sigma\sqrt\kappa G_{\epsilon_0}/(pF'_{\epsilon_0})+O(\sigma^2)\).
Combining this identity with (22j) proves (22k). \(\square\)

\textbf{Corollary 5.1 (pairwise radius sensitivity and an estimation
lower bound).} Write \(\varepsilon_*(\mathbf v)\) for the minimum
compactified compatibility radius of an array in the full-band model
\(\mathcal K_{1/2}:=\mathcal K_{[0,1]}\), and let \(a_*>0\) be the
coefficient of \(\sigma\) in (22k). Denote the deterministic-anchor
comparison array in Theorem 5 by \(\widetilde{\mathbf v}^{\sigma}\) and
their common limit by \(\mathbf v^0\). For small \(\sigma\), \[
 d_\sigma^*=\|\widetilde{\mathbf v}^{\sigma}-\mathbf v^{\sigma}\|_\infty
 =\beta\sigma^2,\qquad
 \varepsilon_*(\widetilde{\mathbf v}^{\sigma})-\varepsilon_*(\mathbf v^{\sigma})
 =\frac{a_*}{\sqrt\beta}\sqrt{d_\sigma^*}+O(d_\sigma^*).
\tag{22l}
\] Every neighborhood of \(\mathbf v^0\) therefore fails to admit a
uniform pairwise Hölder bound for \(\varepsilon_*\) of any exponent
greater than \(1/2\) on its compatible arrays.

Under the complete-repeat sampling contract of Section 6.1, fix any open
neighborhood \(\mathcal N\) of \(\mathbf v^0\). Let
\(\mathfrak P(\mathcal N)\) contain all allowed sampling laws whose
marginal arrays belong to \(\mathcal N\cap\mathcal K_{1/2}\). With \(n\)
repeats per preparation, there are \(c>0\) and \(n_0\) such that \[
 \inf_{\widehat\varepsilon_n}\ 
 \sup_{P\in\mathfrak P(\mathcal N)}
 E_P\left|\widehat\varepsilon_n-\varepsilon_*(\mathbf v(P))\right|
 \ge c n^{-1/4},\qquad n\ge n_0.
\tag{22m}
\] This is a local lower bound for radius estimation under the allowed
coupling class.

\textbf{Proof.} Only the second and third anchor coordinates change
between the arrays. Their absolute differences in each group are
\(\beta\sigma^2\) and
\(\beta|3r\sigma^2+(\kappa-1)\sigma^3/\sqrt\kappa|\). Since
\(3r\le3e^{-2}<1\), the first is the larger for sufficiently small
\(\sigma\). Equation (22k) proves (22l). Both arrays converge to
\(\mathbf v^0\), so their radius difference divided by
\((d_\sigma^*)^\gamma\) diverges for every \(\gamma>1/2\). This is a
pairwise neighborhood statement.

For (22m), select independent Bernoulli arms and independent preparation
samples for both arrays; these are allowed by Section 6.1. Their
limiting void probabilities lie strictly inside \((0,1)\). The two
one-repeat laws differ in four anchor probabilities by \(O(\sigma^2)\),
so the product-law divergence for \(n\) repeats per preparation is at
most \(C n\sigma^4\). Set \(\sigma=\tau n^{-1/4}\) for a sufficiently
small fixed \(\tau>0\). Both arrays eventually lie in \(\mathcal N\),
and their data laws then have total variation at most \(1/2\) by
Pinsker's inequality. Their radius gap is at least \(a_*\sigma/2\).
Testing by the nearer of the two radius values shows that the larger of
the two expected absolute estimation errors is at least one quarter of
their radius gap times one minus this total variation. This proves the
asserted lower bound. \(\square\)

The two alternatives in this estimation argument each admit a
shared-environment explanation at their own minimum radius. The
difficulty concerns the radius required by those explanations. Equation
(22l) supplies a square-root lower modulus. Section 3.5 establishes a
matching upper modulus and inference on an observable regular-moment
class containing these arrays. The probability-distance testing rate in
Theorem 15 concerns a different target.

For \(\beta=3/4\), \(r=1/10\) and \(\epsilon_0=1/10\), the coefficient
in (22k) is approximately \(3.41452\). The array is given exactly by
(22e) and (22i): its heterogeneous joint radius is \(1/10+O(\sigma^2)\)
with upper bound \(1/10\), while its deterministic-anchor comparison
requires \(1/10+3.41452\ldots\,\sigma+O(\sigma^2)\).

The centered remainder (22b) also has two distinct sharp orders across
the model. To see the quadratic order at zero calibration error, take
\(\beta=1\), \(U=1/4\), fixed \(0<a<\min(r,1-r)\), and compare the
symmetric law on \(r\pm\sigma\) with
\(\nu_\sigma=(1-\sigma^2/a^2)\delta_r+\sigma^2(\delta_{r-a}+\delta_{r+a})/(2a^2)\).
Both have moments \(r,r^2+\sigma^2,r^3+3r\sigma^2\). For
\(f(t)=t^{3/2}\) the difference between their fractional moments is
\(\sigma^2\{[f(r+a)+f(r-a)-2f(r)]/(2a^2)-f''(r)/2\}+O(\sigma^4)\). The
coefficient is strictly positive because \(f''''>0\) on this interval.
The two laws can be coupled on a common environment with constant \(U\),
giving an actual compatible array. For the mixed order, the four-atom
construction at \(\beta=1\) has symmetric exposure nodes and contrast
\(\sigma G_\epsilon+O(\epsilon\sigma^3)\); as \(\epsilon\downarrow0\),
\(G_\epsilon=4(\ell_r-1)\epsilon+O(\epsilon^2)\) when \(r<e^{-2}\).
Hence neither the variance term nor the
calibration-width-times-standard-deviation term can be uniformly
removed. These order examples concern (22b); Theorems 4--5 give the
matched joint boundary and full-array radius result on their stated
anchor family.

For finite data, (22b) extends directly to a centering residual: its
right side gains \(3|v_{1,j}-\beta_jr|\). Thus exact equality of
empirical anchor ratios is unnecessary for that certificate. All
quantities are linear mean functions or square-root combinations of them
and can be enclosed on the event of Section 6.1. The sharp coefficient
in Theorem 4 is a population statement for its specified anchor slice;
noisy data must retain uncertainty in that slice when using it.

\subsection{3.5. A local upper modulus and matching radius
inference}\label{a-local-upper-modulus-and-matching-radius-inference}

Fix \(\beta,r,\epsilon_0\) as in Theorem 5 and let \(\mathbf v^0\) be
the common limiting array in Corollary 5.1. The upper bound uses
observable restrictions on the anchor moments. Put \(d_r=\min(r,1-r)/4\)
and \(B_r=2d_r^2\). For group \(j\) define its normalized centered
moments \[
s_j^2=\frac{v_{+,j}}\beta-r^2,\qquad
q_j=\frac{v_{3,j}}\beta-3r\frac{v_{+,j}}\beta+2r^3.
\tag{22n}
\] For sufficiently small \(\rho>0\), consider the compact class \[
\mathcal D_\rho=\left\{\mathbf v\in\mathcal K_{1/2}:
 v_{-,j}=\beta,\ v_{1,j}=\beta r,\quad
0\le s_j^2\le B_r/4,\quad |q_j|\le d_rs_j^2/10,\quad
\|\mathbf v-\mathbf v^0\|_\infty\le\rho\right\}.
\tag{22o}
\] This is a known local model class with fixed weak-source mass and
first anchor. Its centered-third-moment restriction is a sufficient
regularity condition for the moment repair below. The class contains
both arrays of Corollary 5.1 for all sufficiently small \(\sigma\). All
restrictions in (22o), apart from full-band compatibility itself, are
linear equalities or inequalities in the raw probabilities.

\textbf{Lemma 6.1 (moment repair preserving calibration marginals).} Let
\(\mu\) and a target moment triple have the same mean \(r\), variances
\(v,v'\le B_r/4\), and centered third moments \(q,q'\) satisfying
\(|q|\le d_rv/10\), \(|q'|\le d_rv'/10\). Suppose the target triple has
a representing probability law on \([0,1]\). If
\(\delta=\max(|v-v'|,|q-q'|)\) is small, there is a Markov kernel
changing the exposure coordinate of \(\mu\) to the target moments with
expected absolute change at most \(C\sqrt\delta\). The kernel can be
applied conditional on any original calibration coordinate \(U\),
leaving its marginal unchanged. Constants depend on \(r\).

\textbf{Proof.} Write \(d=d_r\), \(B=B_r\), and assume \(\delta>0\).
There are two fixed laws \(\zeta_+,\zeta_-\) of mean \(r\), variance
\(B\), and centered third moments \(\pm dB\): use the two-point offsets
\((-d,2d)\) and \((-2d,d)\) with their mean-zero weights. Their convex
mixtures provide every third moment in \([-dB,dB]\) at the same mean and
variance.

Put \(T=20/(dB)\) and \(A=4(TB+1)\). If \(v\le A\delta\), then
\(v'\le(A+1)\delta\). Replacing the exposure independently by any target
representing law costs at most \(\sqrt v+\sqrt{v'}\le C\sqrt\delta\);
the original \(U\) is retained.

Otherwise take \(\lambda=T\delta\le1/4\) and \[
a=\sqrt{\frac{v'-\lambda B}{(1-\lambda)v}}.
\tag{22p}
\] The bounds \(v>A\delta\) and \(v\le B/4\) imply \(0<a\le1\) and
\(1-a\le2(\lambda B+\delta)/v\). Contract \(R\) to \(r+a(R-r)\) with
probability \(1-\lambda\), and with probability \(\lambda\) replace it
by a law \(\zeta\) from the preceding mixture. This gives the target
variance. The required third moment of \(\zeta\) is
\([q'-(1-\lambda)a^3q]/\lambda\). It is admissible because \[
|q'-(1-\lambda)a^3q|
\le\delta+\frac{d\lambda v}{10}+\frac{3d}{5}(\lambda B+\delta)
\le\frac58d\lambda B+(1+3d/5)\delta
<d\lambda B.
\tag{22q}
\] Here \(\lambda B=20\delta/d\) and \(d\le1/8\). The coupling cost is
at most
\((1-a)\sqrt v+\lambda(\sqrt v+\sqrt B)\le C\delta/\sqrt v+C\delta\le C\sqrt\delta\).
The contraction and replacement probabilities depend only on the two
moment triples, and the replacement retains the original \(U\). Thus
applying this kernel to a joint exposure-calibration measure preserves
its calibration marginal. For \(\delta=0\), use the identity kernel.
\(\square\)

\textbf{Lemma 6.2 (opening the response region).} There are
neighborhoods of \(\mathbf v^0\) and \(\epsilon_0\), and constants
\(c,t_0>0\), with the following property. Take any common/private
representation (9) with the fixed masses and first anchors of (22o), of
an array in that neighborhood, carried by a band \([l,h]\) of width at
most \(2\eta\), where \(\eta\) is in the radius neighborhood. Hold its
anchors fixed. For \(0<t\le t_0\), the model on \([l,h+t]\) contains
every intermediate-response pair within \(ct\) in \(\ell^\infty\)
distance of the original pair. The radius required for this larger band
is at most \(\eta+t/2\).

\textbf{Proof.} We first establish uniform nondegeneracy of these
representations. At \(\mathbf v^0\), every active exposure equals \(r\).
Its intermediate contrast is \(pF_{\epsilon_0}\), where \(p=1-\beta\).
If it has a representation at radius at most \(\epsilon_0\), equality in
the deterministic boundary forces \(l=0\), \(h=2\epsilon_0\), the first
private block to have \(U=0\), and the second to have \(U=2\epsilon_0\).
The common block satisfies
\(\kappa^{-1}\int f_U(r)\,d\gamma=[f_0(r)+f_{2\epsilon_0}(r)]/2\).
Choose \(b>0\) so that \(f_b(r)>[3f_0(r)+f_{2\epsilon_0}(r)]/4\). The
common mass at \(U\ge b\) is then at least \(\kappa/4\), by bounding
\(f_U(r)\) below by \(f_b(r)\) below \(b\) and by \(f_{2\epsilon_0}(r)\)
elsewhere. It therefore has a fixed positive amount of mass with \(U\) a
fixed positive distance above \(l\). Both exposure coordinates there
equal \(r\). Each private block has positive mass \(p\) with its active
exposure equal to \(r\).

These properties persist uniformly when the array and carrying radius
are sufficiently close to \(\mathbf v^0,\epsilon_0\). To verify this,
otherwise take shrinking neighborhoods and a sequence of violating
representations. Weak compactness of the common and private measures,
together with convergence of band endpoints, gives a limiting
representation of \(\mathbf v^0\) at radius at most \(\epsilon_0\). The
preceding characterization and the open-set part of weak convergence
then contradict the violation. Consequently \(h\) is bounded away from
one, each private block has uniformly positive mass with exposure in a
compact subinterval of \((0,1)\), and a uniformly positive common mass
has both exposures in that subinterval and \(U\ge l+b\) for some
\(b>0\).

Now apply three separate perturbations, each keeping all exposure
coordinates and active weights fixed. Increase \(U\) by \(t\) on the
first private block; increase it by \(t\) on the second private block;
or decrease \(U\) to \(\max(l,U-t)\) on the common block. For
\(t\le t_0\le b\), all three use the enlarged band
\([l,h+t]\subset[0,1]\). The resulting intermediate-response increments
have the forms \((-a_1t,0)\), \((0,-a_2t)\), and \((b_1t,b_2t)\),
respectively. The derivative \(\partial_u f_u(R)=2\log(R)R^{1+2u}\) and
the mass bounds above imply that \(a_1,a_2,b_1,b_2\) lie in a fixed
compact interval of strictly positive numbers. If all four coefficients
lie in \([m,M]\subset(0,\infty)\), divide the vertices by \(t\). The
edge joining \((-a_1,0)\) and \((b_1,b_2)\) has \(\ell^\infty\) distance
\(a_1b_2/(a_1+b_1+b_2)\ge m^2/(3M)\) from zero. The other distances are
\(a_1a_2/(a_1+a_2)\) and \(a_2b_1/(a_2+b_1+b_2)\), with the same lower
bound. Thus their convex hull contains the ball with \(c=m^2/(3M)\),
uniformly over those coefficients. Mixing the three representations
preserves their anchors and enlarged band. Finally its midpoint is an
admissible center and its half-width is at most \(\eta+t/2\).
\(\square\)

\textbf{Theorem 6 (local square-root upper modulus).} For sufficiently
small fixed \(\rho\), there is \(C<\infty\) such that \[
|\varepsilon_*(\mathbf v)-\varepsilon_*(\mathbf w)|
\le C\|\mathbf v-\mathbf w\|_\infty^{1/2},
\qquad \mathbf v,\mathbf w\in\mathcal D_\rho.
\tag{22r}
\] Together with Corollary 5.1, the exponent \(1/2\) is sharp on this
same class.

\textbf{Proof.} First, \(\varepsilon_*\) is continuous at
\(\mathbf v^0\) within the fixed-mass, fixed-first-anchor slice of
compatible arrays. For the lower limit, (20) with
\(V_j=\beta s_j^2\to0\) forces \(\liminf\varepsilon_*\ge\epsilon_0\).
For the upper limit, fix any small \(u>0\) and choose arbitrary
representing exposure laws for the anchors of a convergent sequence of
arrays. Put \(M_j=E R_j^{1+4(\epsilon_0+u)}\). Centering at \(r\) gives
\(M_j\to r^{1+4(\epsilon_0+u)}\). Allocate their exposures independently
of an endpoint calibration law on \(\{0,2(\epsilon_0+u)\}\). A required
intermediate response \(y_j\) then corresponds to the fraction
\(\theta_j=(y_j/\beta-M_j)/(r-M_j)\) at the lower endpoint. Such an
allocation exists when \(0\le\theta_j\le1\) and
\(\beta|\theta_1-\theta_2|\le p\), by Theorem 1 applied to these
two-point calibration marginals. At \(\mathbf v^0\) all inequalities are
strict when \(u>0\); they persist along the sequence. Hence
\(\limsup\varepsilon_*\le\epsilon_0+u\), and letting \(u\downarrow0\)
proves continuity there.

Let \(\Delta=\|\mathbf v-\mathbf w\|_\infty>0\), and start with a
minimizing representation for \(\mathbf v\). Apply Lemma 6.1 to each
exposure coordinate to match the anchors of \(\mathbf w\). Normalization
by fixed \(\beta\) gives moment changes at most a constant times
\(\Delta\). For each preparation, compute one kernel from its entire
normalized active exposure law and the target moments, then use this
same kernel on its common and private components. On the common block
apply the two preparations' kernels independently conditional on the
original coordinates. The kernels match the overall moments; no
blockwise moment equality is required. The active calibration marginals
and their overlap remain unchanged. The new array \(\mathbf z\) has the
target anchors and a representation at radius
\(\varepsilon_*(\mathbf v)\), while
\(|z_{2,j}-w_{2,j}|\le C\sqrt\Delta\), by the uniform exposure
derivative bound three.

Choose \(\rho\) small enough that these repaired arrays and carrying
radii lie in the neighborhoods of Lemma 6.2; this is possible since
\(\Delta\le2\rho\) and the continuity just proved is at \(\mathbf v^0\).
That lemma corrects both remaining response errors using
\(t\le C\sqrt\Delta\). Thus
\(\varepsilon_*(\mathbf w)\le\varepsilon_*(\mathbf v)+C\sqrt\Delta\).
Interchanging the arrays proves (22r). The pair of Corollary 5.1 belongs
to \(\mathcal D_\rho\) for all small \(\sigma\), because its
centered-third-moment-to-variance ratio tends to zero; it rules out
every larger exponent. \(\square\)

The minimax statements use the sampling experiment of Section 6.1: the
raw mean array has a shared-environment representation, while every
within-repeat observation coupling with those means is allowed.
Independent Bernoulli arms are therefore an admissible lower-bound
subexperiment. A protocol that prescribes a narrower physical replay law
defines a different statistical experiment.

\textbf{Theorem 7 (matching radius estimation and confidence sets).}
Assume the true array belongs to a specified class \(\mathcal D_\rho\)
from Theorem 6. Observe \(n\) complete repeats per preparation under
Section 6.1, with arbitrary allowed within-repeat coupling. Let
\(\widehat{\mathbf v}\) be the ten empirical void probabilities, let
\(\widehat{\mathbf v}^{\mathcal D}\) be a measurable nearest
\(\ell^\infty\) projection onto \(\mathcal D_\rho\), and put
\(\widehat\varepsilon=\varepsilon_*(\widehat{\mathbf v}^{\mathcal D})\).
Then \[
\sup_{P:\,\mathbf v(P)\in\mathcal D_\rho}
E_P|\widehat\varepsilon-\varepsilon_*(\mathbf v(P))|
\le C n^{-1/4}.
\tag{22s}
\] The reverse minimax inequality holds with another positive constant
for all sufficiently large \(n\). Thus \(n^{-1/4}\) is the minimax
expected absolute-error order on this specified local class.

For \(0<\alpha<1\), set \(b_n=\sqrt{\log(20/\alpha)/(2n)}\), and let
\(\mathcal C_n=\mathcal D_\rho\cap\{\mathbf v:\|\mathbf v-\widehat{\mathbf v}\|_\infty\le b_n\}\).
If it is nonempty, report \[
I_n=\left[\min_{\mathbf v\in\mathcal C_n}\varepsilon_*(\mathbf v),
          \max_{\mathbf v\in\mathcal C_n}\varepsilon_*(\mathbf v)\right].
\tag{22t}
\] Otherwise report the empty confidence set, with diameter defined as
zero. Uniformly over this class the confidence set covers the true
minimum radius with probability at least \(1-\alpha\). On every sample
path its diameter is at most \(C[\log(20/\alpha)/n]^{1/4}\). For every
fixed \(0<\alpha<1/4\), the minimax worst-case expected diameter among
uniformly honest, possibly empty confidence intervals on
\(\mathcal D_\rho\) has order \(n^{-1/4}\).

\textbf{Proof.} The class is nonempty and compact; (22r) makes the
radius functional continuous on it. At fixed \(n\) the empirical count
vector takes only finitely many values; fix one distance-minimizing
point for each possible value. This gives a measurable nearest
projection onto the fixed compact set. Its distance from the true array
is at most \(2\|\widehat{\mathbf v}-\mathbf v\|_\infty\). Ten marginal
Hoeffding inequalities give
\(P\{\|\widehat{\mathbf v}-\mathbf v\|_\infty>t\}\le20e^{-2nt^2}\),
without assuming independence among the ten coordinates. Integrating
this tail gives
\(E\|\widehat{\mathbf v}-\mathbf v\|_\infty^{1/2}\le Cn^{-1/4}\),
proving (22s). The lower-bound pair and Bernoulli product laws used in
Corollary 5.1 lie in this same class for large \(n\), proving the
matching minimax lower bound.

The Hoeffding event with threshold \(b_n\) contains the true array in
\(\mathcal C_n\), which is then nonempty. Whenever \(\mathcal C_n\) is
nonempty, compactness and continuity give the extrema in (22t), and
(22r) bounds their difference using the set's diameter \(2b_n\),
regardless of whether the coverage event occurs. The empty output has
diameter zero. This proves coverage and the all-sample-path diameter
bound, hence the expected-diameter upper bound for fixed \(\alpha\).

For its lower bound use the two compatible arrays in Corollary 5.1 with
\(\sigma=\tau n^{-1/4}\). Choose \(\tau\) small enough that their
data-law total variation is at most \(1/4\). For any confidence set
honest at level \(1-\alpha\) under both laws, under the first law the
probability of containing both radius values is at least
\(1-2\alpha-1/4>1/4\). Its expected diameter is therefore at least a
positive constant times the radius gap, which is bounded below by a
constant times \(n^{-1/4}\). Both arrays belong to the same
\(\mathcal D_\rho\) for large \(n\), proving the minimax
expected-diameter lower bound. \(\square\)

An empty confidence set records incompatibility of the empirical
confidence box with the specified local class; under that class this
happens with probability at most \(\alpha\). This procedure fixes the
local class, including \(\beta,r\) and the working neighborhood, before
sampling. The third-moment condition is imposed on the population
probabilities, with its uncertainty retained by projection or
confidence-set intersection. Section 3.6 releases the fixed mass and
first-anchor values. These are variational constructions over the
compact moment-feasibility class; the theorem establishes their
statistical properties without a general-purpose numerical solver
implementation. The connection between moduli of continuity and
statistical difficulty is classical in robust decision theory {[}15{]}
and optimal recovery {[}20{]}; the Bernoulli risk and coverage bounds
here follow from the displayed concentration arguments. The
model-specific work is the moment repair preserving calibration
marginals and the verified response-opening geometry. Lemma 6.2 states
explicitly the geometric margin needed by this inverse problem.

\textbf{Why the mass margin matters.} The restriction \(\beta<1\) has a
concrete role. At \(\beta=1\), take \(r<e^{-2}\), fixed \(0<e<1/2\),
equal masses on \(U=0,2e\), and the antithetic exposures
\((R_1,R_2)=(r+\sigma,r-\sigma)\) and \((r-\sigma,r+\sigma)\). Both
active weights are one. The contrast is \(\sigma G_e+O(\sigma^3)\) with
\(G_e>0\). Equation (22b), which holds at \(\beta=1\), forces every
representing radius to satisfy
\(\sigma G_e+O(\sigma^3)\le2C_r\sigma^2+2L_r\epsilon\sigma\). Thus its
minimum radius has positive lower limit as \(\sigma\downarrow0\). The
limiting array has deterministic exposure \(r\) and identical
intermediate responses \([r+r^{1+4e}]/2\); a constant calibration ratio
realizes it at radius zero. The radius functional is therefore
discontinuous at this boundary array. A full-model square-root upper
modulus is false. The fixed mass margin and the observable moment cone
in (22o) give a local class where matching estimation is established;
the cone is a verified sufficient condition, rather than a
characterization of all regular arrays.

\subsection{3.6. Unknown masses and first
anchors}\label{unknown-masses-and-first-anchors}

The mass and first-anchor equalities can be released without changing
the local statistical exponent. Fix reference values
\(\beta_0\in(1/2,1)\), \(r_0\in(0,e^{-2})\) and
\(\epsilon_0\in(0,1/2)\), and form the reference array \(\mathbf v^0\)
as in Theorem 5 at zero dispersion. Choose known compact ranges
\(1/2<\underline\beta<\beta_0<\overline\beta<1\) and
\(0<\underline r<r_0<\overline r<e^{-2}\). Put
\(d=\min(\underline r,1-\overline r)/4\) and \(B=2d^2\). For a candidate
raw array, define its own group-specific parameters \(\beta_j=v_{-,j}\),
\(r_j=v_{1,j}/\beta_j\), \(s_j^2=v_{+,j}/\beta_j-r_j^2\) and
\(q_j=v_{3,j}/\beta_j-3r_jv_{+,j}/\beta_j+2r_j^3\). Consider \[
\begin{aligned}
\mathcal E_\rho=\bigl\{\mathbf v\in\mathcal K_{1/2}:\;&
\underline\beta\le\beta_j\le\overline\beta,\quad \underline r\le r_j\le\overline r,\\
&0\le s_j^2\le B/4,\quad |q_j|\le ds_j^2/10,\\
&\|\mathbf v-\mathbf v^0\|_\infty\le\rho\bigr\}.
\end{aligned}
\tag{22u}
\] The ranges, reference array and neighborhood are specified before
sampling; the true \(\beta_j,r_j\) are unknown and can differ between
preparations. They vary across the candidate arrays used by the
estimator and confidence procedure. All denominators stay uniformly
positive. This is a compact class, generally with nonlinear moment
restrictions in the raw coordinates.

\textbf{Lemma 8.1 (joint adjustment of mass, mean and higher moments).}
Take two arrays \(\mathbf v,\mathbf w\) satisfying the restrictions in
(22u), and suppose \(\mathbf v\) has a representation on a band \(B_0\).
With \(\Delta=\|\mathbf v-\mathbf w\|_\infty\) small, there is an array
\(\mathbf z\) represented on that same band, with all weak-source and
anchor probabilities equal to those of \(\mathbf w\), and
\(|z_{2,j}-v_{2,j}|\le C\sqrt\Delta\). Constants depend only on the
fixed ranges. The construction keeps one ambient environment and its
unweighted calibration law throughout.

\textbf{Proof.} The functions taking raw coordinates to
\(\beta_j,r_j,s_j^2,q_j\) are uniformly Lipschitz on the prescribed
ranges. Begin with a binary-weight representation for \(\mathbf v\),
which exists by Theorem 1. We adjust each preparation on the same
environment, adding conditional randomization when needed.

First change its mass from \(b\) to \(b'\). If \(b'\le b\),
independently retain an active weight with probability \(b'/b\). If
\(b'>b\), independently activate an originally inactive weight with
probability \((b'-b)/(1-b)\), assigning newly active exposures the
current mean \(m\). The calibration coordinate is left unchanged. Each
raw response changes by at most \(|b'-b|\). Uniform thinning leaves the
normalized active exposure law unchanged; activation replaces it by
\((b/b')\mu+(1-b/b')\delta_m\). In either case its mean stays \(m\) and
its variance and centered third moment are scaled by the same factor at
most one. Thus the moment cone is preserved.

The mass step changes the active calibration marginals while preserving
their domination by the same ambient calibration probability law.
Consequently the adjusted marginals satisfy
\(\operatorname{ov}(\lambda'_1,\lambda'_2)\ge(\beta'_1+\beta'_2-1)_+\),
the compulsory budget for the new masses.

Next change the mean from \(m\) to \(m'\) using \[
T_{m,m'}(R)=
\begin{cases}
(m'/m)R,&m'\le m,\\
aR+1-a,\quad a=(1-m')/(1-m),&m'>m.
\end{cases}
\tag{22v}
\] This maps \([0,1]\) into itself, has mean \(m'\), and moves every
point by at most \(C|m'-m|\). Its centered variance and third moment are
multiplied by \(a^2,a^3\), with the analogous \(a=m'/m\) in the first
branch. Since \(0<a\le1\), the common cone \(|q|\le dv/10\) and variance
bound remain valid. The response change is at most \(3C|m'-m|\).

Finally apply Lemma 6.1 at the new mean to match the target variance and
third moment. Its proof uses only that the fixed tail nodes at mean
\(m'\) with offsets \((-d,2d)\) and \((-2d,d)\) lie in \([0,1]\). It
therefore holds uniformly for \(m'\in[\underline r,\overline r]\) with
this same \(d,B\). All these means satisfy \(m'-2d\ge\underline r/2>0\)
and \(m'+2d\le(1+\overline r)/2<1\). Take \(\Delta\) small enough that
the uniform bound on the centered-moment discrepancy also gives
\(\lambda=T\delta\le1/4\) in Lemma 6.1. The source and target centered
moments now differ by \(O(\Delta)\), so the exposure transport cost is
\(O(\sqrt\Delta)\).

For each preparation use one kernel calculated from its entire adjusted
active law on all active components. These exposure kernels preserve the
adjusted active calibration marginals. They may be applied independently
conditional on the enlarged common environment; the two preparations
still have a shared calibration coordinate on \(B_0\). Their first three
raw anchor probabilities and masses are now exactly the targets. The
exposure derivative bound three controls the remaining response change.
\(\square\)

\textbf{Lemma 8.2 (opening with varying masses and means).} The
conclusion of Lemma 6.2 remains valid in neighborhoods of the present
reference array and radius when the two masses and first anchors are
allowed to vary as in (22u). The constants are uniform over a
sufficiently small such neighborhood.

\textbf{Proof.} Use the common/private representation of Theorem 1 with
common mass \(\kappa(\mathbf v)=\beta_1+\beta_2-1\) and private masses
\(1-\beta_2,1-\beta_1\). The prescribed ranges give
\(\kappa(\mathbf v)\ge2\underline\beta-1>0\) and
\(1-\beta_j\ge1-\overline\beta>0\). In the compactness contradiction of
Lemma 6.2, arrays approaching \(\mathbf v^0\) have
\(\beta_j\to\beta_0\), \(r_j\to r_0\) and active exposure variance
tending to zero. The measures and band endpoints have convergent
subsequences; their limiting block masses are
\(2\beta_0-1,1-\beta_0,1-\beta_0\). At the limit the same deterministic
boundary equality forces the endpoint band and the positive common mass
away from its lower endpoint. Thus the remaining margins hold uniformly:
positive active mass in a fixed exposure interval \(J\subset(0,1)\),
positive common mass with \(U\ge l+b\) for some \(b>0\), and
\(h\le1-\tau\) for some \(\tau>0\). Together with the common/private
mass bounds, these are the uniformity conditions used in Lemma 6.2. Its
three perturbations still preserve all raw anchors, and its triangle
proof gives the same uniform two-response opening. \(\square\)

\textbf{Theorem 8 (square-root modulus with unknown group-specific
nuisance parameters).} For sufficiently small fixed \(\rho\), there is a
finite constant \(C\) such that \[
|\varepsilon_*(\mathbf v)-\varepsilon_*(\mathbf w)|
\le C\|\mathbf v-\mathbf w\|_\infty^{1/2},
\qquad \mathbf v,\mathbf w\in\mathcal E_\rho.
\tag{22w}
\] The exponent is sharp on this same class. The values of
\(\beta_j,r_j\) need not be known or equal across preparations.

\textbf{Proof.} First verify continuity of the minimum radius at
\(\mathbf v^0\) while masses and means vary. For the lower limit, use
(20) at \(r_0\); its quadratic deviations satisfy
\(V_j(r_0)=\beta_j[s_j^2+(r_j-r_0)^2]\to0\). The remaining bound
converges to the strictly increasing deterministic boundary at the
reference mass and mean, forcing \(\liminf\varepsilon_*\ge\epsilon_0\).

For the upper limit fix a small \(u>0\) and use exposure laws
representing each array's anchors. Their means tend to \(r_0\) and
variances to zero, so
\(M_j=ER_j^{1+4(\epsilon_0+u)}\to r_0^{1+4(\epsilon_0+u)}\). Allocating
exposures independently of an endpoint calibration on
\(\{0,2(\epsilon_0+u)\}\) requires the normalized lower-endpoint
fractions \(\theta_j=(y_j/\beta_j-M_j)/(r_j-M_j)\). For unequal masses
the exact environmental allocation condition is
\(\max(\beta_1\theta_1,\beta_2\theta_2)+\max(\beta_1(1-\theta_1),\beta_2(1-\theta_2))\le1\),
together with \(\theta_j\in[0,1]\). This is the mass of the least
measure dominating both two-point calibration marginals. At
\(\mathbf v^0\) and \(u>0\), the inequalities are strict, as in Theorem
6. They persist when masses and means vary near the reference. Hence
\(\limsup\varepsilon_*\le\epsilon_0+u\), proving continuity at the
reference after \(u\downarrow0\).

Start from an optimal representation of \(\mathbf v\). Lemma 8.1
produces target anchors on the same band with intermediate error
\(O(\sqrt\Delta)\) relative to \(\mathbf w\). Use Theorem 1 to put the
adjusted array in common/private form (9) at its new masses, on the same
band. By the continuity just proved and a sufficiently small choice of
\(\rho\), Lemma 8.2 applies uniformly to this representation. Opening
its band by \(O(\sqrt\Delta)\) matches both target intermediate
responses exactly. Thus
\(\varepsilon_*(\mathbf w)\le\varepsilon_*(\mathbf v)+C\sqrt\Delta\);
reverse the arrays for (22w).

The two arrays of Corollary 5.1 at the fixed interior reference values
belong to \(\mathcal E_\rho\) for all sufficiently small dispersion:
their masses and means lie in the ranges, their centered-third-moment
ratios tend to zero, and their raw arrays approach \(\mathbf v^0\). They
exclude every larger pairwise Hölder exponent. \(\square\)

\textbf{Theorem 9 (matching inference with unknown masses and means).}
In Theorem 7 replace \(\mathcal D_\rho\) everywhere by
\(\mathcal E_\rho\), including the nearest projection and confidence-box
intersection. This gives a measurable estimator and an honest, possibly
empty confidence interval for the minimum radius. Uniformly over all
allowed sampling laws with arrays in \(\mathcal E_\rho\), \[
\sup_P E_P|\widehat\varepsilon-\varepsilon_*(\mathbf v(P))|
\le Cn^{-1/4},\qquad
\inf_{\widetilde\varepsilon}\sup_P
E_P|\widetilde\varepsilon-\varepsilon_*(\mathbf v(P))|
\ge c n^{-1/4}
\tag{22x}
\] for sufficiently large \(n\). The confidence interval has coverage at
least \(1-\alpha\) and an all-sample-path diameter at most
\(C[\log(20/\alpha)/n]^{1/4}\), with diameter zero for an empty output.
For each fixed \(0<\alpha<1/4\), its expected-diameter order
\(n^{-1/4}\) is minimax among uniformly honest, possibly empty intervals
on this same class.

\textbf{Proof.} The class (22u) is nonempty and compact, and (22w) makes
the radius map continuous on it. A measurable nearest projection
therefore exists even though the class need not be convex. The ten-mean
Hoeffding bound is unchanged: it covers the raw probabilities from which
masses and normalized first anchors are inferred. The projection
inequality and the upper modulus prove the risk upper bound;
intersection with the same ten-mean box proves coverage and the diameter
bound exactly as in Theorem 7. Its expectation obeys the same
fixed-confidence bound.

For the two lower bounds, restrict the larger class to the compatible
two-array sequence at \((\beta_0,r_0)\) used in Corollary 5.1. That
sequence lies in \(\mathcal E_\rho\), so the same product-Bernoulli KL
and simultaneous-coverage arguments give the displayed risk lower bound
and the expected-diameter lower bound. Thus upper and lower results
again use one parameter class. \(\square\)

Masses and first anchors vary jointly with the radius across the raw
confidence region. The projection remains defined even if an empirical
weak-source frequency vanishes, since every candidate array has
\(\beta_j\ge\underline\beta>0\). The one raw-mean event covers nuisance
and radius uncertainty jointly. The ranges, moment cone and working
neighborhood remain prespecified. Uniform margins keep the normalized
moment map and activation probabilities controlled, while the positive
common and private masses support response opening. The mass-one
discontinuity example shows that the upper mass margin cannot be removed
in a theorem covering the full model. The centered-moment cone and the
other stated local restrictions are verified sufficient conditions; they
do not characterize every possible regular nuisance configuration.

\textbf{Strict interior masses without a uniform margin.} Failure
persists if mass one itself is excluded but masses may approach it. Fix
\(r\in(0,e^{-2})\) and \(e\in(0,1/2)\). In the four-environment
construction take \(\beta_\sigma=1-\sigma^2\),
\(\kappa_\sigma=1-2\sigma^2\) and dispersion \(\sigma\). Call its array
\(\mathbf a^\sigma\). Let \(\mathbf b^\sigma\) have the same weaker
voids and first anchor, deterministic exposures \(r\), and both
intermediate probabilities equal to the average of those of
\(\mathbf a^\sigma\). Both arrays have strictly positive exposure
representations and masses strictly below one. The common intermediate
probability of \(\mathbf b^\sigma\), divided by \(\beta_\sigma\), lies
strictly between \(r^3\) and \(r\) for small \(\sigma\), so a constant
calibration realizes it at radius zero. For \(\mathbf a^\sigma\), (22i)
gives contrast \(\sigma G_e+O(\sigma^2)\). Combining the mass bound used
in (20) with the centered remainder (22b) gives, at every representing
radius,
\(\sigma G_e+O(\sigma^2)\le r\sigma^2+2C_r\beta_\sigma\sigma^2+2L_r\epsilon\beta_\sigma\sigma\).
Consequently \(\liminf\varepsilon_*(\mathbf a^\sigma)\ge G_e/(2L_r)>0\),
whereas \(\varepsilon_*(\mathbf b^\sigma)=0\) and
\(\|\mathbf a^\sigma-\mathbf b^\sigma\|_\infty=O(\sigma)\).

Both arrays obey the same fixed centered-moment cone for small
\(\sigma\): the heterogeneous ratio is
\(|q|/s^2=2\sigma^3/\sqrt{1-2\sigma^2}\to0\), and the deterministic
ratio condition holds with \(s^2=q=0\). Let \(\mathcal F_{r,d}\) be the
class of compatible arrays with equal weak-source masses
\(\beta\in(1/2,1)\), common first-anchor mean \(r\), and
\(0\le s_j^2\le B/4\), \(|q_j|\le ds_j^2/10\), without the upper mass
bound or neighborhood box of (22u). Both sequences lie in this fixed
class for small \(\sigma\). No uniform modulus tending to zero is
possible on \(\mathcal F_{r,d}\), and uniform consistency of radius
estimation fails there under the sampling contract of Section 6.1.
Indeed, use independent Bernoulli arms for these two arrays. The
weaker-probe probabilities are identical; all changed coordinates have
interior limiting probabilities. Their \(n\)-repeat KL divergence is
\(O(n\sigma^2)\). Setting \(\sigma=n^{-1}\) makes the data laws
indistinguishable in total variation while their radius gap stays
bounded below. The same two-point testing argument as in Corollary 5.1
then gives
\(\inf_{\widehat\varepsilon_n}\sup_{P:\,\mathbf v(P)\in\mathcal F_{r,d}}E_P|\widehat\varepsilon_n-\varepsilon_*(\mathbf v(P))|\ge c_0>0\)
for all sufficiently large \(n\). This failure holds even at the fixed,
known mean \(r\); it concerns the larger mass-unrestricted class, while
(22u) remains a compact interior neighborhood.

Estimated moment targets already enter population-share sensitivity
frameworks {[}16, Section 4.2{]}, and fourth-root rates occur in
overspecified mixture inverse problems {[}21, Section 1.1{]}. Wu and
Yang {[}22, Sections 2--4 of the author version{]} develop moment-space
projection, Gauss quadrature and moment-to-Wasserstein comparison for
Gaussian mixture estimation. The target here is the minimum
shared-calibration radius from finite Bernoulli marginals. The specific
extension is the joint environment-preserving mass/mean repair and the
uniform response geometry, which allow the raw-array modulus to remain
sharp as the nuisance values vary.

\subsection{3.7. The critical boundary when the mass margin
shrinks}\label{the-critical-boundary-when-the-mass-margin-shrinks}

Let \(p\) denote a known scale for the unknown private masses
\(1-\beta_j\). We now track constants as \(p\downarrow0\). Fix
\(r\in(0,e^{-2})\) and \(e\in(0,1/2)\). Choose a fixed compact interval
\(J\subset(0,e^{-2})\) containing \(r\) in its interior and put
\(d=\min(\inf J,1-\sup J)/4\), \(B=2d^2\). Write \(s=r^{1+4e}\) and
define the reference intermediate probabilities \(Y_1(p)=r/2+(1-2p)s/2\)
and \(Y_2(p)=(1-2p)r/2+s/2\). For small constants \(a,p_0>0\), consider
the triangular local classes \[
\begin{aligned}
\mathcal T_p(a)=\bigl\{\mathbf v\in\mathcal K_{1/2}:\;&
|\beta_j-(1-p)|\le ap,\quad |r_j-r|\le ap,\quad r_j\in J,\\
&0\le s_j^2\le a^2p^2,\quad |q_j|\le ds_j^2/10,\\
&|v_{2,j}-Y_j(p)|\le ap\bigr\},\quad 0<p\le p_0.
\end{aligned}
\tag{22y}
\] The normalized moments are defined from each candidate array as in
Section 3.6. The constants \(a,p_0\) are fixed before sampling; \(p\)
may be a sequence \(p_n\). The true masses and means remain unknown and
unequal. The class localizes the exposure standard deviations and
response departures to the private-mass scale.

The constant choices are uniform across mass scales. Fix \(r,e,J,d,B\)
and the cross-scale enlargement factor \(A=8\). Choose the geometric
constants of Lemma 10.2, including \(K\) and \(t_0\), from the fixed
inputs. Choose a maximal tube width \(a_*>0\) small enough for that
geometry, the anchor repair and \(e+Ka_*<1/2\), then reduce \(p_0\) as
required. The single-scale theorem fixes any \(0<a\le a_*\); cross-scale
and adaptive inference fix \(0<a\le\min\{1/16,a_*/A\}\). For each such
fixed width, choose the small-distance threshold \(c_a>0\) to satisfy
\(c_ap_0\le a\) and the repair/opening conditions in Theorem 10.
Constants \(c,C\) may depend on these fixed choices and, for fixed-level
confidence bounds, on \(\alpha\); they are independent of \(n,p,p'\).
The larger class \(\mathcal F_{r,d}\) has the separate impossibility
result proved in Section 3.6.

\textbf{Lemma 10.1 (uniform anchor transport).} The repair in Lemma 8.1
has response cost \(C\sqrt\Delta\) with a constant independent of \(p\)
for arrays in \(\mathcal T_p(a)\), where \(\Delta\) is their raw-array
distance. The same holds for the relaxed tube with \(a\) replaced by
\(2a\).

\textbf{Proof.} Choose \(p_0\) so all masses exceed \(1/2\).
Raw-to-normalized moments then have uniform Lipschitz constants, and the
first means lie in fixed \(J\). In the activation step the conditional
probability may involve \((1-b)^{-1}\), but its total activated
probability is exactly \(b'-b\). Thus its raw-response cost and its
change of normalized moments are \(O(|b'-b|)\) uniformly, since
normalization divides by \(b'\ge1/2\). Thinning has the same bound. The
affine mean maps and the fixed-\(d,B\) higher-moment kernel also have
constants independent of \(p\). Validity of the activation probability
follows directly from \(b'\le1\) and does not require a uniform upper
mass bound. All later steps retain the adjusted calibration marginals.
\(\square\)

\textbf{Lemma 10.2 (uniform frontier geometry).} There are constants
\(K,c,C,t_0>0\), independent of \(p\), such that, for sufficiently small
fixed \(a,p_0\):

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Every array in \(\mathcal T_p(2a)\) has minimum radius in
  \([e-Ka,e+Ka]\).
\item
  Any common/private representation of such an array carried at radius
  \(\eta\le e+Ka\) has a band \([l,h]\) with \(l\le Ca\) and
  \(h\le1-\tau\) for a fixed \(\tau>0\). Each private block has at least
  \(cp\) mass with its active exposure in a fixed compact subinterval of
  \((0,1)\). A fixed positive common mass has both exposures in that
  interval and \(U\ge l+b\) for a fixed \(b>0\).
\item
  On the enlarged band \([l,h+t]\), \(0<t\le t_0\), the same anchors
  admit every intermediate-response pair within \(cpt\) of the original
  pair.
\end{enumerate}

\textbf{Proof.} Constants in this proof depend only on \(r,e,J,d\); they
may increase from line to line. From (22y),
\(V_j(r)=\beta_j[s_j^2+(r_j-r)^2]\le Ca^2p^2\),
\(|\beta_1-\beta_2|\le Cap\), and the two private masses are between
\((1-2a)p\) and \((1+2a)p\). The observed intermediate contrast is
\(pF_e+O(ap)\), with \(F_u=r(1-r^{4u})\).

For any band \([l,h]\) of width at most \(2\eta\), replace each exposure
by \(r\) in the intermediate response at a cost \(Cap\), using the
derivative bound three. The common contribution cancels. The private
contributions give
\(v_{2,1}-v_{2,2}\le p[f_l(r)-f_h(r)]+Cap\le pF_\eta+Cap\) for
\(\eta\le1/2\). Since \(F_u'\) is bounded below by \(4(-\log r)r^3>0\)
on \([0,1/2]\), this proves the lower half of (a).

For the upper half, set \(u=e+Ka<1/2\) and choose any exposure laws
representing the anchors. Uniformly in those laws,
\(M_j=ER_j^{1+4u}=r^{1+4u}+O(ap)\); the centering remainder is
\(O(a^2p^2)\) and the mean displacement is \(O(ap)\). In the endpoint
allocation used in Theorem 8, the lower-endpoint calibration masses are
\(z_j=(v_{2,j}-\beta_jM_j)/(r_j-M_j)\). Their denominators stay bounded
away from zero. At the reference array the least dominating mass equals
\(1-p+pF_e/F_u\), and each normalized endpoint fraction is bounded away
from zero and one. The perturbed least dominating mass is therefore at
most \(1-cp(u-e)+Cap\). Choose \(K\) sufficiently large, then \(a\)
sufficiently small. The endpoint allocation has mass at most one,
proving feasibility at \(e+Ka\) and (a).

For a representation as in (b), the sharper band inequality above
implies \(F_e\le r^{2l}F_{e+Ka}+Ca\). Consequently \(l\le Ca\), and
\(h\le2e+Ca<1-\tau\) after reducing \(a\). The common mass is
\(\kappa=\beta_1+\beta_2-1=1-2p+O(ap)\). Subtracting the first private
contribution, which is \(O(p)\), from \(v_{2,1}\) shows that the common
average of \(f_U(r)\) equals \((r+s)/2+O(p)\). Choose \(p_0\) small so
this average stays a fixed distance below \(r\). Since \(l\le Ca\), a
fixed positive common mass must have \(U\ge l+b\), for fixed small
\(b>0\). The quadratic deviations bound the active mass of exposures
outside a fixed interior interval around \(r\) by \(Ca^2p^2\). This is
smaller than half either private mass and smaller than the common
calibration mass just obtained, uniformly for small \(a,p_0\). Thus both
private-interiority and joint common-interiority claims hold.

Apply the three perturbations of Lemma 6.2. Their response increments
are \((-a_1t,0)\), \((0,-a_2t)\), and \((b_1t,b_2t)\), now with
\(cp\le a_i\le Cp\) and \(c\le b_i\le C\). Their edge distances after
division by \(t\) are \(a_1a_2/(a_1+a_2)\), \(a_1b_2/(a_1+b_1+b_2)\),
and \(a_2b_1/(a_2+b_1+b_2)\). Each is bounded below by a constant times
\(p\). Hence the convex hull contains a ball of radius \(cpt\), proving
(c). Using a single lower bound for all four coefficients would lose a
spurious factor of \(p\); the separate block scales give the stated
factor. \(\square\)

\textbf{Theorem 10 (mass-scaled modulus and matching hard pairs).} There
are \(a_*,p_0>0\) such that, for each fixed \(0<a\le a_*\), constants
\(c,C>0\) give, for every \(0<p\le p_0\), \[
 |\varepsilon_*(\mathbf v)-\varepsilon_*(\mathbf w)|
 \le \min\left\{\tfrac12,\frac C p\|\mathbf v-\mathbf w\|_\infty^{1/2}\right\},
 \qquad \mathbf v,\mathbf w\in\mathcal T_p(a).
\tag{22z}
\] For each sufficiently small \(0<\sigma\le c p\), the class contains a
pair at probability distance \(\beta\sigma^2\), with equal weak-source
masses \(\beta_1=\beta_2=\beta=1-p\), whose minimum-radius gap is at
least \(c\sigma/p\). The constants are uniform in both \(p\) and
\(\sigma\).

\textbf{Proof.} If \(\Delta=\|\mathbf v-\mathbf w\|_\infty\) is at least
a sufficiently small fixed multiple of \(p^2\), the radius range
\([0,1/2]\) gives (22z) by increasing \(C\). Otherwise Lemma 10.1
repairs the target anchors on an optimal band of \(\mathbf v\) with
intermediate error at most \(C\sqrt\Delta\). Restrict this case to
\(\Delta\le c_a p^2\), where \(c_a\) is a sufficiently small fixed
constant depending on \(a\). The repaired array then lies in
\(\mathcal T_p(2a)\). Lemma 10.2 applies to its common/private
representation, using (a) for the source carrying radius; its opening
corrects the remaining responses with \(t\le C\sqrt\Delta/p\le t_0\).
The band-radius increase is at most \(t/2\). Reversing the arrays proves
the modulus. The intermediate range \(c_a p^2<\Delta\) is again covered
by the trivial bound.

For the lower pair, use (22e) and (22i) with \(\beta=1-p\),
\(\kappa=1-2p\), radius \(e\) and dispersion \(\sigma\), and its
deterministic-anchor comparison from Theorem 5. These arrays lie in
\(\mathcal T_p(a)\) when \(\sigma/p\) is sufficiently small: their
response displacement is \(O(\sigma)\), their variance is \(\sigma^2\),
and their centered-third-moment ratio is \(2p\sigma/\sqrt\kappa\). Both
share all intermediate responses, masses and first anchors, so their
raw-array distance is exactly \(\beta\sigma^2\).

The following bounds are uniform as \(p\downarrow0\) and do not use a
fixed-\(\beta\) asymptotic remainder. The explicit construction gives
\(d_\sigma=pF_e+\sigma\sqrt\kappa G_e+O(\sigma^2)\) with remainder at
most \(\beta C_r\sigma^2\). For small \(p_0\), \(\kappa\ge1/2\). In the
deterministic comparison put \(z=r^{4e}\). At zero dispersion the three
branch margins are \(t_--z=\kappa(1-z)/(2\beta)\), \(z-r^2>0\), and
\(1-t_+=\kappa(1-z)/(2\beta)\). Each has a positive lower bound
independent of \(p\le p_0\), since \(e<1/2\) and \(\kappa\ge1/2\). Their
perturbations are \(O(\sigma/p)\). Thus the branch \(z_*=1-D\) persists
uniformly when \(\sigma/p\) is sufficiently small. Its radius satisfies
\(F_{\varepsilon_{\rm det}}=d_\sigma/p\). The inverse function has
uniformly bounded positive derivative in a fixed neighborhood of \(e\).
Therefore \(\varepsilon_{\rm det}-e\ge c\sigma/p\). The heterogeneous
array is realized at radius \(e\), so its minimum radius is at most
\(e\), giving the claimed gap. All exposure nodes are positive for the
chosen constants. \(\square\)

\textbf{Lemma 10.3 (comparing different mass scales).} Fix \(A=8\) and
\(0<a\le\min\{1/16,a_*/A\}\). For \(\mathbf v\in\mathcal T_p(a)\),
\(\mathbf w\in\mathcal T_{p'}(a)\),
\(|\varepsilon_*(\mathbf v)-\varepsilon_*(\mathbf w)|\le\min\{1/2,C\sqrt\Delta/p\}\),
where \(\Delta=\|\mathbf v-\mathbf w\|_\infty\). Constants are
independent of \(p,p'\).

\textbf{Proof.} For \(\Delta\ge c_a p^2\), the capped radius range
suffices. Otherwise the masses in the two tubes imply
\(|p'-p|\le a(p+p')+\Delta\). Since \(c_ap_0\le a\), we have
\(\Delta\le ap\), hence \(|p'-p|\le4ap\) and \(p'\le(1+4a)p\le5p/4\).
Moreover, \(Y_1(p)=(r+s)/2-ps\) and \(Y_2(p)=(r+s)/2-pr\), so
\(|Y_j(p')-Y_j(p)|\le4ap\). The mass and response windows for
\(\mathbf w\), measured at scale \(p\), are consequently at most
\((5/4+4)ap<8ap\); its mean window and standard deviations are at most
\(5ap/4\). The centered-moment cone is unchanged. Thus
\(\mathbf w\in\mathcal T_p(Aa)\) with the fixed \(A=8\). The source
array is in this relaxed tube as well. Apply Theorem 10 there, using
\(Aa\le a_*\). \(\square\)

\textbf{Theorem 11 (critical triangular minimax boundary).} Observe
\(n\) complete repeats per preparation in the sampling experiment of
Section 6.1. For every prescribed sequence \(0<p_n\le p_0\), without a
monotonicity requirement, use the class \(\mathcal T_{p_n}(a)\). Its
scale \(p_n\) is known; the individual \(\beta_j,r_j\) remain unknown.
The minimax expected absolute error \(R_n\), defined in Section 6.1,
satisfies, with constants independent of \(n,p_n\), \[
\begin{gathered}
c\min\left\{1,\frac{n^{-1/4}}{p_n}\right\}
\le R_n(\mathcal T_{p_n}(a))
\le C\min\left\{1,\frac{n^{-1/4}}{p_n}\right\}.\\
\text{Uniform consistency holds exactly when }np_n^4\longrightarrow\infty.
\end{gathered}
\tag{22aa}
\] A nearest raw-mean projection followed by the minimum-radius
functional attains the upper bound. Confidence-box inversion on this
same class, with empty output when the intersection is empty, is honest
at level \(1-\alpha\) and has all-sample-path diameter at most
\(\min\{1/2,C[\log(20/\alpha)/n]^{1/4}/p_n\}\). For every fixed
\(0<\alpha<1/4\), its worst-case expected diameter is minimax of order
\(\min\{1,n^{-1/4}/p_n\}\).

\textbf{Proof.} For each \(p>0\) the class is nonempty and compact, and
(22z) makes its radius functional continuous. The finite-count
measurable projection and ten-mean concentration argument of Theorem 7
therefore applies. Taking expectations in the capped modulus gives the
upper bound in (22aa), and confidence inversion gives the stated
diameter bound and coverage.

For the lower bound choose the hard pair in Theorem 10 with
\(\sigma=c_1\min(n^{-1/4},p_n)\). Only four anchor probabilities differ;
the changed anchor probabilities stay in a fixed compact subset of
\((0,1)\) for \(p_n\le p_0\). The identical weak-probe probabilities
contribute zero divergence even when they approach one. Thus the
\(n\)-repeat product-Bernoulli KL is at most \(C n\sigma^4\le Cc_1^4\).
Choose \(c_1\) small to make total variation at most \(1/4\). The radius
gap is at least \(c\sigma/p_n=c c_1\min\{1,n^{-1/4}/p_n\}\). The
two-point risk inequality proves the lower bound. The
simultaneous-coverage argument of Theorem 7 proves the expected-diameter
lower bound for fixed \(\alpha<1/4\). Both points belong to the same
triangular class for every sufficiently large \(n\).

The minimax risk tends to zero exactly when \(p_n n^{1/4}\to\infty\). If
\(np_n^4\) fails to diverge, it is bounded along a subsequence, and the
lower bound stays positive on that subsequence. This covers oscillating
mass scales as well. Because the radius lies in \([0,1/2]\), truncation
to that interval makes uniform expected-error consistency and uniform
probability consistency equivalent. This proves the consistency
assertion. \(\square\)

\textbf{Corollary 11.1 (adaptation without a known mass scale).} Fix the
width \(a\) in the cross-scale range of Lemma 10.3 and let \[
 \mathcal U=\bigcup_{0<p\le p_0}\mathcal T_p(a),\qquad
 \mathcal U_n=\bigcup_{n^{-1/2}\le p\le p_0}\mathcal T_p(a).
\tag{22ab}
\] For sufficiently large \(n\), project the ten empirical means onto
\(\mathcal U_n\) and report the minimum radius of a nearest point. This
single estimator does not use the true \(p\) and has, for every
\(0<p\le p_0\), worst-case expected error on \(\mathcal T_p(a)\) at most
\(C\min\{1,n^{-1/4}/p\}\). Thus it attains the triangular minimax rate
simultaneously over unknown mass scales. For the finitely many \(n\)
with \(n^{-1/2}>p_0\), take the estimate to be zero.

For confidence inference set \(b_n=\sqrt{\log(20/\alpha)/(2n)}\) as in
Theorem 7 and use
\(\mathcal C_n=\mathcal U\cap\{\mathbf v:\|\mathbf v-\widehat{\mathbf v}\|_\infty\le b_n\}\)
and the closed interval from the infimum to the supremum of its radius
values, with empty output for empty \(\mathcal C_n\). The infimum and
supremum are used because \(\mathcal U\) need not be compact. This
confidence set is honest over \(\mathcal U\). On each
\(\mathcal T_p(a)\), its diameter is at most
\(\min\{1/2,C[\log(20/\alpha)/n]^{1/4}/p\}\) on the ten-mean coverage
event. For each fixed \(0<\alpha<1/4\), its worst-case expected diameter
on every such class is at most \(C_\alpha\min\{1,n^{-1/4}/p\}\),
matching the lower bound of Theorem 11.

\textbf{Proof.} The joint set of \((p,\mathbf v)\) defining
\(\mathcal U_n\) is compact. Lemma 10.3 makes the radius continuous on
its projection \(\mathcal U_n\); finite-count selection again gives a
measurable nearest projection. If \(p\ge n^{-1/2}\), projection error is
at most twice empirical raw error, and Lemma 10.3, with the true scale
in its denominator, gives the asserted risk bound. If \(p<n^{-1/2}\),
the target bound is of constant order and bounded radius loss suffices.
All interval endpoints are measurable because there are only finitely
many empirical count vectors at fixed \(n\).

The true array belongs to \(\mathcal C_n\) on the ten-mean event,
proving honesty even without compactness. On that event, Lemma 10.3
compares every candidate to the true array and gives the diameter bound.

For expected diameter, also use the weaker event that each empirical
weak-source probability differs from its true mean by at most \(p/8\).
Its complement has probability at most \(4e^{-np^2/32}\). If
\(b_n\le p/8\), every candidate in \(\mathcal C_n\) has both weak-source
deficits between fixed positive multiples of the true \(p\); therefore
each candidate's tube scale is comparable to \(p\). Lemma 10.3 applied
between any two candidates then bounds the diameter by
\(C\sqrt{b_n}/p\), without requiring that the true array belongs to the
confidence box. The exceptional contribution to expectation is at most
\(2e^{-np^2/32}\), which is bounded by a constant times
\(\min\{1,n^{-1/4}/p\}\). For fixed \(\alpha\), the regime \(b_n>p/8\)
is covered by the trivial bound, with an adjusted constant. This proves
the expected-diameter assertion. \(\square\)

The adaptive procedure uses a fixed union of frontier tubes and includes
mass uncertainty inside its raw confidence region. Unlike the
known-scale interval, its scale-dependent diameter guarantee is a
high-probability and expected guarantee, rather than an all-sample-path
guarantee. Its expected guarantee uses concentration of the weak-source
frequencies in addition to the anchor-noise bound.

The three regimes are explicit. If \(np_n^4\to\infty\), the radius is
uniformly estimable at order \((np_n^4)^{-1/4}\). If \(np_n^4\) stays
bounded, some radius differences remain statistically unresolved; if
\(np_n^4\to0\), the minimax error stays of constant order. For example,
\(p_n=n^{-\gamma}\) gives rate \(n^{\gamma-1/4}\) for \(0<\gamma<1/4\),
while \(\gamma\ge1/4\) leaves a nonvanishing minimax error. Since
\((1-a)p_n\le1-\beta_j\le(1+a)p_n\), the same scale describes either
preparation's actual mass margin, up to fixed factors.

The frontier-tube specification is fixed before sampling. Theorem 11
uses a known scale \(p_n\); Corollary 11.1 adapts over the specified
scale union without knowing its true member. Both infer the masses and
first anchors jointly from the raw data. Exposure standard deviations at
most \(ap_n\) and response localization at scale \(ap_n\) keep this
triangular experiment near the deterministic joint frontier. These are
sufficient locality conditions for the matched boundary. The earlier
mass-margin counterexample has exposure standard deviation of order
\(\sqrt p\), outside this frontier tube; its full moment-cone
impossibility result remains in force. The quantitative mass factor
comes from the private/common response triangle, while the fourth-root
factor comes from the quadratic anchor separation in the hard pair.

\subsection{3.8. Jointly shrinking mass and heterogeneity
scales}\label{jointly-shrinking-mass-and-heterogeneity-scales}

The standard-deviation restriction in (22y) can be enlarged to a
variance budget proportional to the private mass. Keep the fixed
reference \(r,e,J,d,B\) and \(Y_j(p)\) from Section 3.7. For fixed
sufficiently small \(a,b,p_0>0\), and prescribed \(0\le h^2\le bp\),
define \[
\begin{aligned}
\mathcal V_{p,h}=\bigl\{\mathbf v\in\mathcal K_{1/2}:\;&
|\beta_j-(1-p)|\le ap,\quad |r_j-r|\le ap,\quad r_j\in J,\\
&0\le s_j^2\le h^2,\quad |q_j|\le ds_j^2/10,\\
&|v_{2,j}-Y_j(p)|\le ap\bigr\}.
\end{aligned}
\tag{22ac}
\] Both masses and means vary across candidate arrays. The new scale
\(h\) bounds standard deviation; it is not a band endpoint. Constants
below depend on the fixed inputs and fixed \(a,b\), but not on
\(p,h,n\). Write \(\mathcal V_{p,h}^{(2a)}\) for the same class with the
mass, first-mean and intermediate-response windows \(ap\) replaced by
\(2ap\); the variance bound \(h^2\), the cone and \(J\) are unchanged.
The minimax statements concern this standard-deviation envelope,
including deterministic arrays and least-favorable small-dispersion
pairs.

Choose \(K\) from the fixed reference inputs in a fixed neighborhood of
\(e\), then take \(a,b\) small enough for the radius bound below. Choose
\(p_0\) small enough for the private-tail and common-average margins and
\(bp_0\le B/4\). Finally choose \(t_0\le\min(\tau/2,u_0/2)\) using the
fixed margins constructed in the proof. These choices apply to the
original and relaxed classes with one common set of constants. The class
includes standard deviations much larger than \(p\): for example
\(h=p^{3/4}\) satisfies the variance budget for all sufficiently small
\(p\). This range has finite positive-exposure realizations: take each
normalized anchor law to put equal weights at \(r-h,r+h\) and set the
intermediate probabilities to \(Y_j(p)\). Its third centered moment is
zero; the endpoint allocation in Lemma 12.1 below realizes the two
responses jointly for small \(p\). The class retains response
localization at scale \(p\) and the centered-moment cone.

\textbf{Lemma 12.1 (two-sided opening under a variance budget).} For
sufficiently small fixed \(a,b,p_0\), every array in
\(\mathcal V_{p,h}\) has minimum radius at most \(e+K(a+b)<1/2-2\tau\),
for fixed \(K,\tau>0\). Any representation of such an array at a
carrying radius at most that bound admits all intermediate-response
pairs within \(cpt\) on the enlarged band \([\max(0,l-t),\min(1,H+t)]\),
for \(0<t\le t_0\). Anchors are held fixed, and the required radius
increases by at most \(t\). The same \(K,\tau,c,t_0\) apply to
\(\mathcal V_{p,h}^{(2a)}\), with the same upper carrying-radius bound
\(e+K(a+b)\).

\textbf{Proof.} First \(V_j(r)\le C(h^2+a^2p^2)\). For any
anchor-representing exposure law, centered Taylor expansion at its mean
gives \(ER_j^{1+4u}=r^{1+4u}+O(ap+h^2)\), uniformly for \(u\) in a fixed
neighborhood of \(e\). For the endpoint allocation put
\(z_j=(v_{2,j}-\beta_jM_j)/(r_j-M_j)\) and
\(L=\max_j z_j+\max_j(\beta_j-z_j)\). The denominators stay uniformly
positive. With \(L_0=1-p+pF_e/F_u\) at the reference, uniform Lipschitz
bounds give \(|L-L_0|\le C_0(ap+h^2)\); choose \(C_0\) to cover both the
original and \(2a\) windows. In the fixed neighborhood of \(e\),
\(1-L_0=p(1-F_e/F_u)\ge c_0p(u-e)\) for \(u\ge e\), with \(c_0>0\).
Since \(ap+h^2\le(a+b)p\), choosing \(K>C_0/c_0\) and setting
\(u=e+K(a+b)\) makes the reference slack absorb the perturbation. Then
choose \(a,b\) small enough to keep \(u\) in that neighborhood. Endpoint
fractions stay strictly between zero and one. This proves the radius
bound. Choose \(\tau\) so the bound is less than \(1/2-2\tau\).

Use the canonical common/private decomposition (9). Private block masses
are comparable to \(p\). Fix \(J_0=[r-\delta_0,r+\delta_0]\Subset(0,1)\)
with \(\delta_0>0\). For each active measure,
\(\nu_j(R_j\notin J_0)\le C_1(h^2+a^2p^2)\le C_1(b+a^2p_0)p\), where
\(C_1\) covers the \(2a\) mean window as well. Each private block has
mass at least \((1-2a)p\), hence retains at least
\([(1-2a)-C_1(b+a^2p_0)]p\ge p/2\) inside \(J_0\) after choosing
\(a,b,p_0\) small. On the common block exclude the union
\(\{R_1\notin J_0\}\cup\{R_2\notin J_0\}\); its mass is at most
\(2C_1(h^2+a^2p^2)\), and both retained exposure coordinates lie in
\(J_0\).

Its normalized intermediate-response average, after replacing exposure
by \(r\), equals \((r+s)/2+O(p+\sqrt{bp})\). For its normalized
calibration law \(Q\), write \(m_Q=E_Q f_U(r)\). Reducing \(p_0\) puts
\(m_Q\) in \([r^3+\zeta,r-\zeta]\) for a fixed \(\zeta>0\). Choose
\(u_0>0\) with \(f_{u_0}(r)\ge r-\zeta/2\) and
\(f_{1-u_0}(r)\le r^3+\zeta/2\). With \(q_+=Q(U\ge u_0)\) and
\(q_-=Q(U\le1-u_0)\), monotonicity gives
\(m_Q\ge(1-q_+)(r-\zeta/2)+q_+r^3\) and
\(m_Q\le q_-r+(1-q_-)(r^3+\zeta/2)\). Combining these with the interval
for \(m_Q\) gives \(q_+,q_-\ge\zeta/[2(r-r^3)]\). The common mass is
bounded below independently of \(p\). Excluding the joint exposure tails
costs at most \(C(h^2+a^2p^2)\), so both retained common masses remain
positive with both exposure coordinates interior.

Write the carrying band as \([l,H]\). Its width is at most \(1-4\tau\).
If \(l\ge\tau\) and \(H\le1-\tau\), move calibration both up and down on
each private block. These four axis increments have magnitude at least
\(cpt\) for \(t\le\tau/2\), and their convex hull contains a ball of
that order. If \(l<\tau\), then \(H<1-3\tau\). Increasing calibration on
each private block gives the two negative axis directions, each of size
comparable to \(pt\). Decreasing common calibration by \(t\), clipped at
zero, gives a positive two-coordinate direction with both coefficients
bounded above and below by fixed positive constants, using the common
mass with \(U\ge u_0\). The three edge-distance formulas in Lemma 10.2
give a \(cpt\) ball. If \(H>1-\tau\), the width bound forces
\(l>3\tau\); decrease private calibration and increase common
calibration, clipped at one. The common mass with \(U\le1-u_0\) gives
the reflected triangle and the same bound. These cases exhaust all
bands. All changes preserve exposures and weights, and use the stated
enlarged band. Its width increases by at most \(2t\), proving the radius
assertion. \(\square\)

\textbf{Theorem 12 (two-scale modulus and matching statistical
boundary).} Fix the class (22ac) before sampling and observe \(n\)
complete repeats per preparation in \(\mathfrak P_n(\mathcal V_{p,h})\).
Put \(\Gamma_h(\Delta)=\Delta+\min\{\sqrt\Delta,h\}\). Uniformly over
\(0<p\le p_0\) and \(0\le h^2\le bp\), \[
|\varepsilon_*(\mathbf v)-\varepsilon_*(\mathbf w)|
 \le \min\{1/2,C\Gamma_h(\|\mathbf v-\mathbf w\|_\infty)/p\},
 \qquad \mathbf v,\mathbf w\in\mathcal V_{p,h}.
\tag{22ad}
\] The minimax absolute risk satisfies \[
R_n(\mathcal V_{p,h})\asymp
 \min\left\{1,\frac{n^{-1/2}+\min\{h,n^{-1/4}\}}p\right\}.
\tag{22ae}
\] A nearest raw-mean projection onto this same class attains the upper
bound. Confidence-box inversion, with empty output of diameter zero, is
honest and has all-sample-path diameter at most
\(\min\{1/2,C[b_n+\min\{\sqrt{b_n},h\}]/p\}\). At each fixed
\(0<\alpha<1/4\) its worst-case expected diameter has the matching order
(22ae). Here \(b_n=\sqrt{\log(20/\alpha)/(2n)}\).

\textbf{Proof.} The mass and affine-mean steps cost \(O(\Delta)\) and
leave each source exposure variance at most \(h^2\). At the target mean
there are two repairs. Lemma 6.1 costs \(C\sqrt\Delta\). Alternatively
replace the exposure independently by any law representing the target
anchors: since source and target now have the same mean and standard
deviations at most \(h\), the expected absolute change is at most
\(2h\). Both kernels keep the adjusted calibration marginal. Choosing
the cheaper kernel yields total response error at most
\(C\Gamma_h(\Delta)\).

Start with an optimal representation of \(\mathbf v\). If
\(\Gamma_h(\Delta)\le c_a p\) for a sufficiently small fixed \(c_a\),
the repaired array has target anchors, variance at most \(h^2\), and
response windows at most \(2ap\). Lemma 12.1 applies on the source
carrying band and corrects the remaining responses using
\(t\le C\Gamma_h(\Delta)/p\). Reverse the arrays to obtain (22ad). If
\(\Gamma_h(\Delta)>c_a p\), increase \(C\) and use the bounded radius
range.

For each \(p,h\) the class is nonempty and compact, including \(h=0\).
The modulus makes the radius continuous, so the finite-count projection
argument applies. If \(\eta\) is empirical raw error, projection error
is at most \(2\eta\). Ten-mean concentration gives
\(E\eta\le Cn^{-1/2}\) and \(E\sqrt\eta\le Cn^{-1/4}\). Also
\(E\min(\sqrt\eta,h)\le\min(E\sqrt\eta,h)\). The capped modulus proves
the risk upper bound, and inversion of the same raw box proves coverage
and the pathwise diameter bound.

Two separate pairs give the matching lower bound. For the regular pair
take deterministic anchors at \(\beta=1-p,r\), keep the second group's
response \(Y_2(p)\), and change the first from \(Y_1(p)\) to
\(Y_1(p)+\delta\), where \(\delta=c_1\min(n^{-1/2},p)\). Both arrays
belong to (22ac), even when \(h=0\), for small fixed \(c_1\). The
uniform deterministic branch margins in Theorem 10 persist. Their radii
satisfy \(F_{\varepsilon_\delta}=F_e+\delta/p\), giving gap at least
\(c\delta/p\). Only one interior Bernoulli probability changes, so
product-law KL is at most \(Cn\delta^2\).

For the heterogeneous pair use Theorem 10's explicit construction and
deterministic-anchor comparison with \(\sigma=c_1\min(h,n^{-1/4},p)\).
Both are in the same \(\mathcal V_{p,h}\): \(\sigma\le h\), \(\sigma/p\)
is small, and the response and moment-cone restrictions hold. Their
radius gap is at least \(c\sigma/p\), and KL is at most \(Cn\sigma^4\).
For \(h=0\) this second lower bound is zero. Choose \(c_1\) small to
bound both total variations by \(1/4\). The two testing inequalities
give the maximum of \(\min(1,n^{-1/2}/p)\) and
\(\min(1,h/p,n^{-1/4}/p)\). This maximum is within fixed factors of
(22ae). The simultaneous-coverage argument for each pair gives the same
lower order for expected confidence diameter at fixed \(\alpha<1/4\).
\(\square\)

For every prescribed pair of sequences \(p_n,h_n\) satisfying
\(h_n^2\le bp_n\), the necessary and sufficient condition for uniform
consistency on these moving classes is \[
np_n^2\longrightarrow\infty,\qquad
\min\{h_n/p_n,\ n^{-1/4}/p_n\}\longrightarrow0.
\tag{22af}
\] This follows directly from (22ae), including nonmonotone sequences.
If \(h_n/p_n\to0\), the heterogeneity part of the consistency criterion
vanishes and the remaining requirement is \(np_n^2\to\infty\). If
\(h_n/p_n\) is bounded below by a positive constant, the criterion
reduces to \(np_n^4\to\infty\). Thus the earlier critical rate persists
even when standard deviations substantially exceed \(p_n\), throughout
the small variance-to-private-mass regime. At \(h_n=0\), the risk is
\(\min\{1,n^{-1/2}/p_n\}\) and uniform consistency is equivalent to
\(np_n^2\to\infty\). For example, \(p_n=n^{-3/10}\) and \(h_n=p_n^2\)
give risk of order \(n^{-1/5}\) although \(np_n^4\to0\). In contrast,
\(h_n=p_n^{3/4}\) lies in the enlarged variance-budget class and retains
the \(np_n^4\to\infty\) criterion.

The known inputs in Theorem 12 are the envelope scales \(p_n,h_n\) and
the fixed local specification; the individual masses and means remain
unknown. Corollary 11.1 provides unknown-mass-scale adaptation for its
original tube family. Section 3.9 treats unknown envelopes on the larger
class and identifies the additional inferential costs.

The variance budget has a geometric role: \(h^2\le bp\) prevents
exposure tails from consuming an entire private block and gives slack in
the endpoint allocation. The full-cone counterexample in Section 3.6 has
variance \(p\), so it lies outside this result when \(b\) is
sufficiently small. Classification at unrestricted variance-to-mass
ratios requires additional geometry. The extension proved here replaces
the previous standard-deviation condition \(O(p)\) by the substantially
larger range \(O(\sqrt p)\) with a fixed small squared coefficient.

The local classes separate the available inferential guarantees as
follows. Each row also carries its stated centered-moment cone and
response-locality restrictions; the risks are minimax over the indicated
envelopes.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Prescribed inputs; unknown nuisance values
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Variance envelope
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Expected absolute-risk order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scale adaptation established
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal D_\rho\) & Fixed \(\beta,r\) and local reference &
\(s_j^2\le B_r/4\) within the local box & \(n^{-1/4}\) & Fixed class \\
\(\mathcal E_\rho\) & Compact nuisance ranges and reference;
\(\beta_j,r_j\) unknown & \(s_j^2\le B/4\) within the local box &
\(n^{-1/4}\) & Joint nuisance inference within the fixed class \\
\(\mathcal T_p(a)\) & Envelope \(p\); \(\beta_j,r_j\) unknown in \(ap\)
windows & \(s_j^2\le a^2p^2\) & \(\min\{1,n^{-1/4}/p\}\) & Corollary
11.1 adapts over its prescribed union of \(p\) scales \\
\(\mathcal V_{p,h}\) & Envelopes \(p,h\); \(\beta_j,r_j\) unknown in
\(ap\) windows & \(s_j^2\le h^2\le bp\) &
\(\min\{1,[n^{-1/2}+\min(h,n^{-1/4})]/p\}\) & Theorems 13--14 quantify
the costs of unknown envelopes \\
\end{longtable}
}

\subsection{3.9. Unknown envelopes: estimation and honest confidence
have different
costs}\label{unknown-envelopes-estimation-and-honest-confidence-have-different-costs}

Let \(\mathcal W_p=\mathcal V_{p,\sqrt{bp}}\),
\(\mathcal Z_p=\mathcal V_{p,0}\), and \[
\mathcal W=\bigcup_{0<p\le p_0}\mathcal W_p,\quad
\mathcal W_n=\bigcup_{n^{-1/2}\le p\le p_0}\mathcal W_p,\quad
\mathcal Z_n=\bigcup_{n^{-1/2}\le p\le p_0}\mathcal Z_p .
\tag{22ag}
\] The constants \(a,b,p_0\) remain specified; neither the true mass
scale nor an actual standard-deviation envelope is supplied to the
procedures below. The full-union procedure optimizes fourth-root
worst-case risk and honest expected diameter; the thresholded procedure
instead preserves the deterministic regular risk and optimizes the
remaining cost subject to that protection. Choose \(a,b\) small enough
that the fixed enlargements \(8a,2b\) also satisfy Section 3.8. Write
\(\theta(\mathbf v)=\varepsilon_*(\mathbf v)\).

\textbf{Lemma 13.1 (cross-scale comparison and deterministic collapse).}
If \(\mathbf v\in\mathcal W_p\) and \(\mathbf w\in\mathcal W_{p'}\),
then
\(|\theta(\mathbf v)-\theta(\mathbf w)|\le\min\{1/2,C\sqrt\Delta/p\}\),
where \(\Delta=\|\mathbf v-\mathbf w\|_\infty\). For
\(\mathbf v\in\mathcal Z_p,\mathbf w\in\mathcal Z_{p'}\), the sharper
bound is \(\min\{1/2,C\Delta/p\}\).

Let \(C\mathbf v\) replace the second and third normalized exposure
moments by \(r_j^2,r_j^3\), keeping masses, first anchors and
intermediate responses. For \(\mathbf v\in\mathcal W_p\), this collapse
belongs to \(\mathcal Z_p\). If \(s=\max_j s_j\), then
\(\|\mathbf v-C\mathbf v\|_\infty\le Cs^2\) and
\(|\theta(\mathbf v)-\theta(C\mathbf v)|\le\min\{1/2,Cs/p\}\).

\textbf{Proof.} For \(\Delta\le c_a p\) with \(c_a\le a\), the mass
windows imply \(|p'-p|\le4ap\) and \(p'\le5p/4\), as in Lemma 10.3. The
two arrays lie in one class at scale \(p\) with windows \(8ap\) and
variance budget at most \((5/4)bp\). Apply Theorem 12 with these fixed
enlarged constants. Its modulus is bounded by \(C\sqrt\Delta/p\) on the
probability cube. For two deterministic arrays use its \(h=0\) linear
modulus instead. When \(\Delta>c_a p\), bounded radii give both claimed
capped bounds after increasing \(C\).

The collapse has positive deterministic exposure means in \(J\). The
endpoint-allocation argument of Lemma 12.1 with zero variance and the
unchanged mass, mean and response windows directly constructs its
full-band representation; hence it is in \(\mathcal Z_p\). Its raw
anchor changes are \(\beta_js_j^2\) and \(\beta_j(3r_js_j^2+q_j)\),
bounded by \(Cs^2\) under the cone. Theorem 12 on \(\mathcal V_{p,s}\)
then gives the radius comparison. \(\square\)

\textbf{Theorem 13 (unknown-scale upper bound and sharp
honest-confidence obstruction).} A nearest projection onto
\(\mathcal W_n\) followed by \(\theta\) has expected absolute error at
most \(C\min\{1,n^{-1/4}/p\}\) on every \(\mathcal V_{p,h}\),
simultaneously over unknown \(p,h\). For the finitely many \(n\) with an
empty scale range take estimate zero.

Invert the raw ten-mean box on \(\mathcal W\), using the closed interval
of infimum and supremum radius values and empty output for an empty
intersection. This single confidence procedure is honest over
\(\mathcal W\). At fixed \(0<\alpha<1/4\), \[
\inf_{I_n:\ \mathrm{coverage}_{\mathcal W}\ge1-\alpha}
 \ \sup_{P\in\mathfrak P_n(\mathcal V_{p,h})}E_P\operatorname{diam}(I_n)
 \asymp \min\{1,n^{-1/4}/p\},
 \qquad 0\le h^2\le bp.
\tag{22ah}
\] The upper bound is attained by that one procedure. In particular, the
same lower bound holds with the supremum restricted to \(\mathcal Z_p\).

\textbf{Proof.} The sets \(\mathcal W_n,\mathcal Z_n\) are compact
projections of compact joint \((p,\mathbf v)\) constraint sets. Lemma
13.1 gives continuity of the radius on them, and finite-count selection
gives measurable projections. If \(p\ge n^{-1/2}\), the true array lies
in \(\mathcal W_n\) and projection error is at most twice empirical raw
error. The cross-scale modulus and concentration prove the risk bound.
If \(p<n^{-1/2}\), the capped target bound is constant and bounded loss
suffices.

The full-union box covers the true array on the ten-mean event, proving
honesty. On that event all candidate radii are within \(C\sqrt{b_n}/p\)
of the true radius. To control expected diameter, use the additional
event \(|\widehat\beta_j-\beta_j|\le p/8\) for both groups, whose
complement has probability at most \(4e^{-np^2/32}\). If \(b_n\le p/8\),
all surviving candidates have tube scales comparable to \(p\). Lemma
13.1 applied between any two candidates bounds their diameter by
\(C\sqrt{b_n}/p\) on this event, even if the true array is outside the
box. The exceptional expected contribution is at most \(2e^{-np^2/32}\),
absorbed by the capped rate. If \(b_n>p/8\), bounded diameter gives the
same order with a constant depending on fixed \(\alpha\). This is a
high-probability and expected, rather than a scale-dependent all-path,
diameter bound.

For the lower bound use the heterogeneous pair from Theorem 10 with
\(\sigma=c_1\min(n^{-1/4},p)\). Take \(p_0\) small enough that
\(\sigma^2\le bp\) throughout. Its deterministic comparison
\(\mathbf b^\sigma\) belongs to \(\mathcal Z_p\), hence to every
\(\mathcal V_{p,h}\), while its heterogeneous partner belongs to
\(\mathcal W_p\). Their radius gap is at least \(c\sigma/p\) and their
product-law total variation is at most \(1/4\). Any interval honest over
\(\mathcal W\) must cover both radii under the deterministic law with
probability at least \(1-2\alpha-1/4>1/4\). This proves the lower bound
at the deterministic comparison sequence itself, and thus (22ah). All
interval endpoints are measurable by the finite-count argument, even
though \(\mathcal W\) need not be compact. \(\square\)

Consequently a full-union honest interval can have uniformly shrinking
expected diameter on the deterministic classes \(\mathcal Z_{p_n}\)
exactly when \(np_n^4\to\infty\). Knowing \(h_n=0\) instead permits the
weaker condition \(np_n^2\to\infty\) in Theorem 12. The obstruction is
already present at known \(p\): the deterministic comparisons and
heterogeneous partners above share the same mass scale. The lower bound
concerns a sequence of deterministic arrays inside the class, not every
individual deterministic array.

Point estimation can retain the deterministic rate, but constant-factor
adaptation to all the oracle rates in (22ae) is impossible. Its optimal
cost under that deterministic-rate requirement is logarithmic. Put \[
q_n=\{\log(en)/n\}^{1/4},\qquad
\Psi_n(p,h)=\min\{1,[n^{-1/2}+\min(h,q_n)]/p\}.
\tag{22ai}
\]

\textbf{Theorem 14 (sharp cost of adaptation with uniform
deterministic-rate protection).} There is one estimator, using neither
\(p\) nor \(h\), whose risk on every \(\mathcal V_{p,h}\) is at most
\(C\Psi_n(p,h)\). In particular its risk on \(\mathcal Z_p\) is at most
\(C\min\{1,n^{-1/2}/p\}\).

Conversely fix \(0<A<\infty\). Suppose there is a finite \(N_A\),
independent of \(p\), such that the estimator sequence satisfies the
following protection simultaneously for every \(n\ge N_A\) and every
\(0<p\le p_0\): \[
\sup_{P\in\mathfrak P_n(\mathcal Z_p)}
 E_P|\widehat\theta_n-\theta(\mathbf v(P))|
 \le A\min\{1,n^{-1/2}/p\}
\tag{22aj}
\] Then there are \(c_A>0\) and \(N_A'<\infty\) such that, for every
\(n\ge N_A'\) and every admissible \(p,h\), \[
\sup_{P\in\mathfrak P_n(\mathcal V_{p,h})}E_P|\widehat\theta_n-\theta(\mathbf v(P))|\ge c_A\Psi_n(p,h).
\tag{22ak}
\] Here \(N_A'\) may depend on \(N_A,A\) and the fixed class constants,
but not on \(p,h\); \(c_A\) depends only on \(A\) and the fixed class
constants. For any protection constant at least that achieved by the
displayed construction, the upper and lower bounds match within this
uniformly protected family.

\textbf{Proof of the upper bound.} Let
\(\widehat{\mathbf v}^{\,Z},\widehat{\mathbf v}^{\,W}\) be nearest raw
projections onto \(\mathcal Z_n,\mathcal W_n\). Define
\(\widehat\beta_j^c=\max(1/2,\widehat v_{-,j})\) and
\(\widehat S=\max_j[\widehat v_{+,j}/\widehat\beta_j^c-(\widehat v_{1,j}/\widehat\beta_j^c)^2]_+\).
This statistic uses a variance proxy rather than an inferred envelope.
It obeys \(|\widehat S-s^2|\le C\eta\), where \(s=\max_j s_j\) and
\(\eta=\|\widehat{\mathbf v}-\mathbf v\|_\infty\), because the clipped
normalization is uniformly Lipschitz and true masses exceed \(1/2\).

For a sufficiently large fixed \(L\), set \(t_n=L\sqrt{\log(en)/n}\).
Report \(\theta(\widehat{\mathbf v}^{\,Z})\) if \(\widehat S\le t_n\),
and \(\theta(\widehat{\mathbf v}^{\,W})\) otherwise. For empty scale
ranges report zero. If \(p<n^{-1/2}\) the target \(\Psi_n\) is constant,
so consider \(p\ge n^{-1/2}\).

On the deterministic-projection branch, compare with
\(C\mathbf v\in\mathcal Z_p\). Projection error relative to it is at
most \(2(\eta+Cs^2)\). Lemma 13.1 and the collapse comparison bound the
radius error by \(\min\{1/2,C(\eta+s)/p\}\). If \(h^2\le t_n/2\), the
probability of selecting the other branch is at most \(20(en)^{-D}\),
with \(D\) arbitrarily large by choosing \(L\). Its bounded contribution
is absorbed by \(n^{-1/2}/p\). The risk is therefore at most the capped
order \((n^{-1/2}+h)/p\).

If \(h^2>t_n/2\), selection of the deterministic branch implies
\(s\le\sqrt{t_n}+\sqrt{C\eta}\). Its expected error is at most
\(C(q_n+n^{-1/2})/p\). The other branch contributes at most the
unconditional risk of the full-union projection, \(Cn^{-1/4}/p\). Since
\(\sqrt{t_n}\) is a fixed multiple of \(q_n\), in this regime
\(\min(h,q_n)\) is comparable to \(q_n\). In the first regime
\(h\le\sqrt{L/2}q_n\), so its bound is also within a fixed factor of
\(\Psi_n\). The two regimes prove the upper bound, including the case
\(h=0\).

\textbf{Proof of the lower bound.} Use the deterministic comparison law
\(P_0\) and heterogeneous law \(P_1\) of Theorem 10. For their full
\(n\)-repeat likelihood ratio \(\Lambda=dP_1/dP_0\), \[
E_0\Lambda^2\le \exp(Cn\sigma^4).
\tag{22al}
\] Indeed a changed Bernoulli coordinate with probabilities \(x,y\) has
second likelihood moment \(1+(x-y)^2/[y(1-y)]\). All changed coordinates
are uniformly interior and have differences \(O(\sigma^2)\); unchanged
coordinates contribute exactly one. Multiply over coordinates and
independent repeats.

Set \(\sigma=c_1\min(h,p,q_n)\), with a sufficiently small fixed
\(c_1\), and let
\(d_\sigma=|\theta(\mathbf a^\sigma)-\theta(\mathbf b^\sigma)|\ge c\sigma/p\).
If \(\sigma\le K_A n^{-1/2}\), then either \(p\le (K_A/c_1)n^{-1/2}\),
so the capped regular lower bound is bounded below by an \(A\)-dependent
positive constant, or \(\min(h,q_n)\le(K_A/c_1)n^{-1/2}\), so \(\Psi_n\)
is at most a fixed \(A\)-dependent multiple of the regular rate. Theorem
12 therefore supplies the required lower bound in both cases. Otherwise
(22aj), Markov's inequality and Cauchy--Schwarz give \[
P_1\{|\widehat\theta_n-\theta(\mathbf b^\sigma)|\ge d_\sigma/2\}
 \le \exp(Cn\sigma^4/2)\sqrt{C_A n^{-1/2}/\sigma}.
\tag{22am}
\] Choose \(K_A\) large and \(c_1\) small so this is at most \(1/2\)
uniformly for \(K_A n^{-1/2}\le\sigma\le c_1q_n\). To see uniformity,
the logarithm of the right side has a single interior minimum as a
function of \(\sigma\). At the lower endpoint it is made small by
\(K_A\); at the upper endpoint it is bounded by a constant times
\(n^{Cc_1^4/2-1/8}\{\log(en)\}^{-1/8}\), which tends to zero. Under
\(P_1\) the complementary event then has estimation error at least
\(d_\sigma/2\). This yields risk at least \(c\sigma/p\). Combining with
the regular lower bound gives \(c_A\Psi_n\), including the capped
regime. \(\square\)

Uniformity of the protection start time is necessary for moving-envelope
conclusions. To see this, let \(T_n\) be the protected estimator above
and set \(c_n=n^{-1/10}\). Use the full-union projection whenever both
empirical weak-source deficits are at most \(2c_n\), and \(T_n\)
otherwise. At every fixed \(p>0\), the extra branch eventually has
exponentially small probability, so this gated estimator satisfies
regular protection from a possibly \(p\)-dependent start time. On the
moving classes \(p_n=c_n,h_n=q_n\), however, that branch has
exponentially high probability and risk \(O(n^{-1/4}/p_n)\), below
\(\Psi_n\) by a diverging logarithmic factor. Thus protection only
eventually at each fixed \(p\) cannot replace (22aj).

For example, take \(p_n=n^{-1/10}\) and \(h_n=q_n\). Oracle risk (22ae)
has order \(n^{-1/4}/p_n\), whereas uniform deterministic-rate
protection forces order \(q_n/p_n\), a factor \(\{\log(en)\}^{1/4}\)
larger. Thus simultaneous constant-factor oracle adaptation fails even
when both envelopes tend to zero well inside \(h_n^2\le bp_n\). Under
the uniform protection requirement (22aj), the matching consistency
criterion is \(np_n^2\to\infty\) and \(\min(h_n/p_n,q_n/p_n)\to0\).

The distinction between coverage on a union and expected length on a
subclass is central to adaptive confidence theory {[}23, Section 2{]}.
Constrained-risk methods quantify the cost of unusually small risk on a
simpler class {[}24, Section 2 of the 2018 author version{]}. The proofs
here instantiate these principles through legal finite-Bernoulli
comparison pairs, their \(\sigma^2\) probability separation and
\(\sigma/p\) radius gap. Unknown mass scale can be accommodated by joint
projection; unknown heterogeneity introduces the interval obstruction
and the logarithmic point-estimation cost just proved.

\subsection{3.10. Finite-sample certificates for the joint
boundary}\label{finite-sample-certificates-for-the-joint-boundary}

The overlap formulation is exact for all anchor laws, including their
moment boundaries. Finite confidence certificates can test the entire
resulting feasible set. Use the compact convex set
\(\mathcal K_B\subset\mathbb R^{10}\) defined in Section 3.1. For
coefficient vectors \(d_j\in\mathbb R^5\), define \[
s_j(u;d_j)=\max_{0\le r\le1}d_j\cdot g(r,u),\qquad
h_B(d)=\max_{u\in B}\{[s_1(u;d_1)]_+ +[s_2(u;d_2)]_+\}.
\tag{23}
\] The exact dual boundary is \[
\mathbf v\in\mathcal K_B
\quad\Longleftrightarrow\quad
d\cdot\mathbf v\le h_B(d)\ \text{for every }d\in\mathbb R^{10}.
\tag{24}
\] This is finite-dimensional convex separation, within the moment-dual
framework {[}14{]}. The two positive parts encode the choice of active
preparation weights; omitting them or normalizing the groups separately
changes the model.

For a fixed error radius write
\(\mathcal K_\epsilon=\bigcup_{x\in[0,1]}\mathcal K_{B_x}\),
\(B_x=[\max(0,x-\epsilon),\min(1,x+\epsilon)]\). This union is compact
and need not be convex. Testing it by one unrestricted convex-hull
separation would discard restrictions associated with the central ratio.

\textbf{Theorem 15 (complete finite covering certificates).} Cover
\([0,1]\) by finitely many center intervals \(J_g=[a_g,b_g]\). Put
\(\widetilde B_g=[\max(0,a_g-\epsilon),\min(1,b_g+\epsilon)]\). For each
\(g\) choose \(d_g\) and a certified upper bound on
\(h_{\widetilde B_g}(d_g)\). Reject when a lower confidence bound for
\(d_g\cdot\mathbf v\) exceeds that upper bound for every \(g\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  On the eighteen-frequency event this rule never rejects
  \(\mathcal K_\epsilon\). It can be combined with the other
  certificates in this paper, and coefficients and intervals can be
  selected from the same fixed-size data if all support bounds are
  valid.
\item
  Every array outside \(\mathcal K_\epsilon\) has such a finite strictly
  separating certificate. More quantitatively, if
  \(\operatorname{dist}_\infty(\mathbf v,\mathcal K_\epsilon)\ge\delta>0\),
  a center cover with \(O(1+\delta^{-1})\) intervals and coefficient
  vectors of total \(\ell^1\) norm one suffices. There is an absolute
  \(C\) such that \[
  n\ge C\delta^{-2}\log(36/\alpha)
  \tag{25}
  \] complete repeats per preparation give rejection on the simultaneous
  event, hence power at least \(1-\alpha\). This is a guarantee for
  valid support certificates; it does not assume an unverified numerical
  optimizer returns them.
\item
  Over the full marginal model and unrestricted within-repeat coupling
  contract, the \(\delta^{-2}\log(1/\alpha)\) order is necessary for a
  test with size \(\alpha\) and power at least \(3/4\) uniformly over
  alternatives at distance at least \(\delta\), for sufficiently small
  \(\delta\) and \(\alpha\le1/8\). The lower-bound alternatives are
  ordinary shape violations in the full class.
\end{enumerate}

\textbf{Proof.} At one environment each active weight can be maximized
over its endpoints zero and one. The exposure coordinates maximize
independently conditional on \(u\), giving (23). The
separating-hyperplane characterization of a compact convex set gives
(24).

For a linear functional the raw means satisfy \[
d_j\cdot\mathbf v_j=(\textstyle\sum_{k=0}^4d_{k,j})v_{1,j}
-d_{0,j}\delta_{-,j}-d_{2,j}\delta_{+,j}
-d_{3,j}\delta_{3,j}-d_{4,j}\delta_{2,j}.
\tag{26}
\] The corresponding absolute-coefficient radius is valid for every
coefficient vector on the same event. A null central ratio lies in some
\(J_g\) and its calibration band is contained in \(\widetilde B_g\). It
cannot be separated there. This proves (a) without a further
multiple-testing allocation.

For (b), the function \(r^{1+2u}\) has \(u\) derivative bounded by
\(2/e\) on the whole compact domain, with the continuous zero-node
extension. Moving a calibration value by \(h\) therefore moves each
coordinate of a generated array by at most \(2h/e\). The same bound
holds after mixing. If every center interval has length at most
\(e\delta/8\), the outer-band class for that interval lies within
\(\delta/4\) of the class at any chosen center in it. It is still at
distance at least \(3\delta/4\) from the alternative. Convex separation
in the \(\ell^\infty\) metric supplies a coefficient vector of
\(\ell^1\) norm one with at least that margin. This yields the stated
finite cover. A concrete fixed-separation procedure scans a finite
rational net of the coefficient unit sphere, with mesh a sufficiently
small constant times \(\delta\), and computes support upper bounds to
the same accuracy. The support functions and data functionals are
Lipschitz in those coefficients on the bounded observation domain, so
this finite search retains a positive gap. Its computational cost is
separate from the number of replicates.

Every empirical primitive mean has radius at most
\(C_0(\sqrt{t/n}+t/n)\), since its frequency is at most one. A raw arm
void has radius at most three times this bound. Thus (26), with total
coefficient norm one, has radius at most \(3C_0(\sqrt{t/n}+t/n)\)
uniformly over all selected coefficients. Under (25), its estimate and
lower endpoint together spend less than half the separation margin. All
intervals then reject on the event. Support bounds can themselves be
obtained to any positive tolerance by finite grids: the \(r\) derivative
of \(d_j\cdot g\) is bounded by \(3\|d_j\|_1\), and the \(u\) derivative
by \(2|d_{4,j}|/e\). Grid maxima with these remainder bounds give
certified upper approximations. Rational nodes and exponents admit
outward root enclosures as in Appendix C. Strict gaps also permit
rational approximation of separating coefficients. Thus no exact
nonlinear optimization oracle is required for strict certificates.

For (c), use the null with \(R_j=1/2\), \(A_j=3/4\), \(U=1\); all five
marginal void probabilities are strictly inside \((0,1)\), and
\(v_{2,j}=v_{3,j}=3/32\). Choose independent Bernoulli arms and
independent groups, which are allowed couplings. Change only the first
group's intermediate void to \(3/32-2\delta\). Every null array has
\(v_{2,1}\ge v_{3,1}\), so this alternative is at \(\ell^\infty\)
distance at least \(\delta\) from the full null union. The product-law
Kullback--Leibler divergence for \(n\) repeats is at most
\(C_1n\delta^2\), with an absolute constant for small \(\delta\). Any
rejection event with alternative probability at least \(3/4\) and null
probability at most \(\alpha\) has binary divergence at least
\((3/4)\log(1/\alpha)-\log2\). The data-processing inequality gives the
claimed order. \(\square\)

Increasing the number of center cells or searching more separating
directions spends no additional confidence probability on the same
event. Each reported support bound still requires certification. Theorem
15 gives a finite search construction; Section 7 specifies the
implemented closed-form and scalar certificates.

\section{4. Marginal benchmarks and simpler
certificates}\label{marginal-benchmarks-and-simpler-certificates}

\subsection{4.1. Exact marginal profiles at zero calibration
error}\label{exact-marginal-profiles-at-zero-calibration-error}

The half-step design \(s=1/2\) admits an exact description of the
shared-position information. We first impose \(\epsilon=0\), so
\(x_E=x\) is an unknown constant common to the preparations. Normalize
at the weaker probe and define \[
R_j=e^{-\Delta_3N_j^*/2},\qquad
 d\mu_j=\frac{Z_je^{-\phi_-N_j^*}}{v_{-,j}}\,dP,
\qquad
m_{k,j}=\frac{v_{a_k,j}}{v_{-,j}},\quad (a_1,a_2,a_3)=(1,+,3).
\tag{27}
\] Then \(0<R_j\le1\), \(m_{k,j}=E_{\mu_j}R_j^k\), and \[
w_j:=\frac{v_{2,j}}{v_{-,j}}=E_{\mu_j}R_j^{\,1+2x}.
\tag{28}
\] Thus four anchor probabilities identify the first three moments of a
probability measure on the unit interval. The unknown intermediate
source position becomes an unknown fractional exponent shared by two
moment problems.

For one preparation suppress \(j\). We give explicit formulas for the
interior moment class \[
H_R=\begin{pmatrix}m_1&m_2\\m_2&m_3\end{pmatrix}\succ0,
\qquad
H_{1-R}=\begin{pmatrix}1-m_1&m_1-m_2\\m_1-m_2&m_2-m_3\end{pmatrix}\succ0.
\tag{29}
\] Put \(d=m_1-m_2\), \(e=m_2-m_3\) and define a three-point measure
\(\mu_L\) on \(\{0,z,1\}\) by \[
z=e/d,\qquad
\lambda_z=\frac{d}{z(1-z)},\quad
\lambda_1=\frac{m_1m_3-m_2^2}{d-e},\quad
\lambda_0=\frac{(1-m_1)e-d^2}{e}.
\tag{30}
\] Define a two-point measure \(\mu_G\) as follows: \[
S=\frac{m_3-m_1m_2}{m_2-m_1^2},\qquad p=Sm_1-m_2,
\qquad a,b=\frac{S\mp\sqrt{S^2-4p}}2,
\qquad g_a=\frac{b-m_1}{b-a},\quad g_b=1-g_a.
\tag{31}
\] Under (29), all weights are positive and sum to one, \(0<z<1\), and
\(0<a<b<1\). Both measures match \(m_0=1,m_1,m_2,m_3\). Set \[
\begin{aligned}
G_r&=g_a a^r+g_b b^r,\qquad J_r=\lambda_z z^r+\lambda_1,\\
F_-(x)&=\min(G_{1+2x},J_{1+2x}),\quad F_+(x)=\max(G_{1+2x},J_{1+2x}).
\end{aligned}
\tag{32}
\] The notation \(J_r\) distinguishes the Lobatto sum from the
determinant \(L\).

\textbf{Theorem 16 (sharp shared-calibration profile).} Suppose
\(0<v_{-,j}\le1\) and (29) holds for both preparations.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Among all measures on \([0,1]\) with the given first three moments,
  the exact range of \(E R^{1+2x}\) is \[
  [F_-(x),F_+(x)].
  \tag{33}
  \] For \(1<r<2\) the lower and upper endpoints are \(G_r,J_r\); for
  \(2<r<3\) their order reverses. At \(r=1,2,3\) both equal \(m_r\).
\item
  Each set \[
  I_j=\{x\in[0,1]:F_{-,j}(x)\le w_j\le F_{+,j}(x)\}
  \tag{34}
  \] is a possibly empty closed interval. The given marginal probability
  array is in the closure of the finite-covering-mean representation
  (1), with half-step probes and a common constant ratio, if and only if
  \[
  I_1\cap I_2\ne\varnothing.
  \tag{35}
  \]
\item
  Under the pointwise error contract (5), let \(I_j=[A_j,B_j]\) be the
  profiles computed from the observed anchors and intermediate
  probabilities. A necessary condition is \[
  [\max(0,A_1-\epsilon),\min(1,B_1+\epsilon)]
  \cap
  [\max(0,A_2-\epsilon),\min(1,B_2+\epsilon)]\ne\varnothing.
  \tag{36}
  \] An empty \(I_j\) already excludes its preparation. In particular, a
  profile gap \(A_1-B_2>2\epsilon\) excludes the shared-ratio contract.
  Part (c) is a necessary condition; the necessary-and-sufficient
  assertion in (b) uses \(\epsilon=0\).
\end{enumerate}

\textbf{Proof.} We provide the low-order argument explicitly. The two
matrices in (29) are the integrals of \(R(1,R)^{\mathsf T}(1,R)\) and
\((1-R)(1,R)^{\mathsf T}(1,R)\) when a representing measure exists.
Conversely, their strict positivity gives \(d>e>0\), the positive
weights in (30), and direct substitution verifies all four moments of
\(\mu_L\). This also proves existence of a representing measure from
(29).

The polynomial \(q(t)=t^2-St+p\) is orthogonal to \(1,t\) under
\(\mu_L\). It has two distinct zeros in \((0,1)\). Indeed, if it had
fewer than two interior sign changes, multiplying it by the polynomial
of degree at most one with those sign-change zeros would have constant
sign on \([0,1]\) and would not vanish on all three support points; its
integral would contradict orthogonality. Polynomial division by \(q\)
shows that evaluation at its two roots with the weights in (31)
integrates every polynomial of degree at most three correctly. The
weights are positive: the integral of the square of either degree-one
cardinal polynomial equals the corresponding weight. This proves the
claims about \(\mu_G\).

For \(f(t)=t^r\), \(1<r<2\), the fourth derivative is positive on
\((0,1]\). Its cubic Hermite interpolant at the two double nodes \(a,b\)
is a pointwise minorant, since its remainder has the sign of
\((t-a)^2(t-b)^2\). The cubic interpolant at the single nodes \(0,1\)
and double node \(z\) is a pointwise majorant, since its remainder has
the sign of \(t(t-z)^2(t-1)\). To cover the nonsmooth zero endpoint,
apply the remainder formula first to \((t+\eta)^r\), \(\eta>0\), and
pass to its uniform limit as \(\eta\downarrow0\). Integrating the cubic
polynomials uses only the four matched moments and yields
\(G_r\le E R^r\le J_r\). For \(2<r<3\), the fourth derivative is
negative and the inequalities reverse. Integer exponents give the known
moments. Convex mixtures of \(\mu_G\) and \(\mu_L\) attain every value
between the two bounds. These are the classical Gaussian and Lobatto
extremal constructions; their quadrature exactness and derivative-sign
principle are reviewed in {[}13, Sections 2.1 and 2.2.2{]}. Their role
here is to eliminate the preparation-specific mixing laws while
retaining the unknown common exponent.

For a finite covering mean, \(R=0\) is excluded. The Gaussian extremum
is attained; the noninteger Lobatto extremum is a closure point. To
preserve the first three moments while removing its zero atom, replace
its nodes by \(\delta,z_\delta,1\), where \[
z_\delta=\frac{e-\delta d}{d-\delta(1-m_1)}.
\tag{37}
\] Solve the first three linear moment equations for the weights. The
identity \(E[(R-\delta)(R-z_\delta)(R-1)]=0\) then gives the fourth
equation. For sufficiently small \(\delta>0\) the nodes and weights
remain positive and converge to (30). Mixing these measures with
\(\mu_G\) attains every strict intermediate value with positive nodes.
Thus the finite-positive-\(R\) ranges are \([G_r,J_r)\) for \(1<r<2\)
and \((J_r,G_r]\) for \(2<r<3\), with the stated closed ranges as their
closures.

Both functions in (32) are continuous and strictly decreasing on
\([0,1]\), because each quadrature sum has a positive-weight node in
\((0,1)\). Therefore (34) is a closed interval. It is empty if
\(w\notin[m_3,m_1]\); \(w=m_1,m_2,m_3\) respectively gives the singleton
\(0,1/2,1\).

For sufficiency in (b), choose a common \(x\) in the intersection and
measures realizing (33). Use positive-node approximations when needed.
On the common product environment \(E=(R_1,R_2)\) set \[
Z_j=v_{-,j},\quad N_j^*=-\log R_j,\quad
(\phi_-,\phi_1,\phi_+,\phi_3)=(0,1,2,3),\quad\phi_2=1+2x.
\] This reconstructs all the marginal probabilities, exactly or in the
required limit. Necessity follows from the change of measure. For a
convergent sequence of compatible arrays, take a subsequence of their
common ratios converging in \([0,1]\) and of their measures converging
weakly on \([0,1]\). Joint continuity of \(t^r\) on \([0,1]\times[1,3]\)
transmits both moments and intermediate responses to the limit.

For (c), write \(x_\pm=\min(1,\max(0,x\pm\epsilon))\). Pointwise
monotonicity gives \(F_-(x_+)\le w\le F_+(x_-)\). Inverting the two
decreasing boundaries gives \(A-\epsilon\le x\le B+\epsilon\),
intersected with \([0,1]\). Applying this to both preparations proves
(36). \(\square\)

Theorem 16 characterizes the zero-error marginal compatibility boundary
for this design and interior moment class. Sections 3.1--3.10 retain the
absolute weak-source masses to resolve the nonzero-error
common-environment problem. The variance inequality in Theorem 18 is a
simpler necessary outer constraint. Its constant-step generality and
explicit error allowance remain useful when half-step probes are
unavailable. On half-step data, the sharp profile can contain
substantially more information than that outer inequality.

\textbf{Corollary 16.1 (when expanded profiles are sufficient).} In the
interior moment class (29), if \(\beta_1+\beta_2\le1\), the
expanded-profile intersection (36) is necessary and sufficient for
compatibility in the closure under the pointwise error contract. If
\(\beta_1+\beta_2>1\), it is in general only necessary.

\textbf{Proof.} For fixed \(B=[l,h]\), one preparation's exact range is
\(F_{-,j}(h)\le w_j\le F_{+,j}(l)\). Monotonicity gives necessity.
Constant \(U=h\) and \(U=l\) with the extremal measures of Theorem 16
attain the two endpoints; mixtures of these joint \((R,U)\) measures
fill the interval while preserving the anchor moments. This condition is
equivalent to \(I_j\cap B\ne\varnothing\). When \(\kappa=0\), Theorem 1
places the two groups on disjoint active blocks, so the separate
conditions are sufficient. Existence of a common center gives (36).

For failure above the threshold, take the same deterministic
\(R=r\in(0,1)\) and the same \(\beta>1/2\) in both groups, with
normalized intermediate responses \(w_1=r^{1+2l}\) and \(w_2=r^{1+2h}\),
where \(l<h\). Each separately fits the band, but strict monotonicity
forces its entire calibration marginal to opposite endpoints. Their
overlap is zero, contradicting \(\kappa=2\beta-1>0\). Theorem 2 gives
the full boundary for this anchor class. Section 3.3 supplies a
counterexample with both moment matrices strictly positive, so the
insufficiency also holds inside (29). \(\square\)

\subsection{4.2. Polynomial certificates from separate
profiles}\label{polynomial-certificates-from-separate-profiles}

The same eighteen frequencies used in Theorem 18 certify a profile
separation through cubic polynomial bounds. Their use follows the
moment-dual principle {[}14{]}; the shared unknown source position
supplies the two incompatible inequalities.

Choose a threshold \(x_0\) and an error budget satisfying
\(0\le\epsilon<\min(x_0,1/2-x_0)\). Put \(r_h=1+2(x_0+\epsilon)\) and
\(r_l=1+2(x_0-\epsilon)\), so both lie in \((1,2)\). Let
\(p(t)=\sum_{k=0}^3p_kt^k\) be the cubic Hermite interpolant of
\(t^{r_h}\) at any two distinct double nodes in \((0,1)\). Let
\(q(t)=\sum_{k=0}^3q_kt^k\) interpolate \(t^{r_l}\) at the single nodes
\(0,1\) and any double node \(z\in(0,1)\). The preceding remainder
argument gives the global bounds \(p(t)\le t^{r_h}\) and
\(q(t)\ge t^{r_l}\) on \([0,1]\).

For any cubic coefficient vector \(c\), define the observable linear
functional \[
\mathcal A_j(c)=c_0v_{-,j}+c_1v_{1,j}+c_2v_{+,j}+c_3v_{3,j},
\qquad
H_1=\mathcal A_1(p)-v_{2,1},\quad H_2=v_{2,2}-\mathcal A_2(q).
\tag{38}
\]

\textbf{Theorem 17 (simultaneous linear separation).} Under (1), (5) and
half-step probes, \(H_1\) and \(H_2\) cannot both be positive. On the
simultaneous event of Section 6.2, lower confidence endpoints for these
two linear functionals therefore give a type-I-error-\(\alpha\)
rejection when both endpoints are positive. This rejection can be
combined with both legs of Theorem 18 on that same event.

\textbf{Proof.} If the common central ratio satisfies \(x\le x_0\), then
\(x_E\le x_0+\epsilon\), and \[
v_{2,1}/v_{-,1}=E_{\mu_1}R_1^{1+2x_E}
\ge E_{\mu_1}R_1^{r_h}\ge E_{\mu_1}p(R_1).
\] Thus \(H_1\le0\). If \(x\ge x_0\), the reversed monotonicity and the
majorant give \(H_2\le0\). Every \(x\) satisfies at least one of these
alternatives.

For completeness, the signed differences in (2) give \[
\mathcal A_j(c)-v_{2,j}
=(\textstyle\sum_kc_k-1)v_{1,j}
+\delta_{2,j}-c_0\delta_{-,j}-c_2\delta_{+,j}-c_3\delta_{3,j}.
\tag{39}
\] Use the baseline estimate and signed-difference estimates from
Section 6.2. A valid radius is \[
\mathcal S_j(c)=|\textstyle\sum_kc_k-1|b_j+r_{2,j}
+|c_0|r_{-,j}+|c_2|r_{+,j}+|c_3|r_{3,j}.
\tag{40}
\] Subtract this radius from the estimate of \(H_1\) or \(H_2\), with
the appropriate sign. Every linear functional is covered on the same
event. Hence every combined false rejection lies in the complement of
that event. \(\square\)

The polynomial certificate needs no safe logarithms and remains defined
when log rectangles are unsafe. Nodes and thresholds can be fixed by
design. Selecting them from the same data also preserves the
mathematical coverage argument if each selected polynomial has the
proved global bound: the event covers the entire finite mean vector, and
(39)--(40) then hold for every coefficient vector. The numerical
implementation uses fixed nodes for the example below; it does not
substitute rounded polynomial coefficients for an exact global-bound
proof.

\subsection{4.3. A shared-position exclusion beyond separate
curves}\label{a-shared-position-exclusion-beyond-separate-curves}

Consider the probability measure assigning equal mass to
\(R=1/10,1/2,9/10\). In both preparations take \(v_-=4/5\) and the
anchor moments \[
(m_1,m_2,m_3)=(1/2,107/300,57/200).
\tag{41}
\] For the intermediate arm use the same full mixture curve, evaluated
at \(x_1=3/8\) in preparation 1 and \(x_2=1/8\) in preparation 2. Each
preparation separately is generated by the constant-rate Poisson mixture
\(v_j(\phi)=(4/5)E R^\phi\), with anchor rates \(0,1,2,3\) and
intermediate rate \(1+2x_j\). Thus every single-preparation Laplace
shape and moment restriction holds at its own intermediate position. Its
conditional exposure has three well-separated values; both probe
dispersions are strictly positive.

For (41), the Gaussian nodes are \(a,b=1/2\mp2\sqrt6/15\) with equal
weights, and the Lobatto weights at \(0,1/2,1\) are
\(16/75,43/75,16/75\). The profiles are

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Preparation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Intermediate moment \(w_j\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Common-ratio profile \(I_j\), approximately
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(0.3822345169\) & \([0.3720447100,0.3815973607]\) \\
2 & \(0.4510952373\) & \([0.1219377785,0.1349282925]\) \\
\end{longtable}
}

Their gap is approximately \(0.2371164175\). Equation (36) excludes
every pointwise ratio-error budget below approximately \(0.1185582087\).
The displayed profile endpoints are numerical summaries; the following
algebraic witness certifies exclusion at the fixed nonzero budget
\(\epsilon=1/10\) without relying on rounded profile roots.

Take \(x_0=1/4\), use the Gaussian nodes for the minorant of
\(t^{17/10}\) and the Lobatto internal node \(1/2\) for the majorant of
\(t^{13/10}\). Since the four moments match the corresponding quadrature
rules, the exact population margins are \[
H_1=\tfrac45(G_{17/10}-w_1)>0.00393195,
\qquad
H_2=\tfrac45(w_2-J_{13/10})>0.00393297.
\tag{42}
\] Outward rational root enclosures certify these inequalities. The two
preparations consequently reject the shared calibration contract even
with a pointwise ratio error of \(0.1\).

For the same array, \[
\begin{aligned}
u&=-\log(57/100),\quad D_s=\log(107/75),\quad \overline K=128/75,\\
L&=u\log(w_2/w_1)\simeq0.0931117091,\quad
B_0=\tfrac{64}{171}u\simeq0.2103836887.
\end{aligned}
\tag{43}
\] The original determinant allowance fails to reject even at zero ratio
error. Its failure follows directly from \(w_2/w_1<6/5\) and
\(\log(6/5)<1/5<64/171\). The profile and linear certificate therefore
strictly strengthen that allowance on the same anchor and intermediate
information. Positive definiteness and both strict margins persist in a
neighborhood of this array. The separation covers an open set of
heterogeneous curves, beyond perturbations of a deterministic-exposure
example.

A deterministic synthetic five-bit fixture with \(10^{12}\) complete
repeats per preparation, obtained by rounding a nested coupling of these
marginals, yields lower endpoints above \(0.0039293\) and \(0.0039310\)
at \(\alpha=0.05\) for (38). Appendix C records the counts and their
rational certificates. The population construction diagnoses a failure
of the shared-calibration contract.

\subsection{4.4. Variance certificates for general probe
steps}\label{variance-certificates-for-general-probe-steps}

For \(u,K\ge0\) define \[
M(u,K)=u+\frac12e^uK,
\] \[
B_\epsilon(u,K)
=\frac18u_2e^{u_1}K_1
+\epsilon\{u_2M(u_1,K_1)+u_1M(u_2,K_2)\}.                            \tag{44}
\] This function is nondecreasing in every component of \(u\) and \(K\).

\textbf{Theorem 18 (variance allowance and observable certification).}\\
Suppose (1), (4) and (5) hold.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  If \(\operatorname{Var}_{Q_j}(Y_j)\le K_j<\infty\), then \[
  L\le B_\epsilon(u,K).                                               \tag{45}
  \] No positive exponential moment of \(Y_j\) is needed for this part.
\item
  If the probes satisfy (6), let \[
  D_{s,j}=\log\frac{v_{-,j}v_{+,j}}{v_{1,j}^2}.
  \] Then \[
  D_{s,j}\ge0,\qquad
  \operatorname{Var}_{Q_j}(Y_j)
  \le\overline K_j(s):=\frac{e^{D_{s,j}}-1}{s^2}.                       \tag{46}
  \] Thus (45) holds with \(K_j=\overline K_j(s)\). The lifetime kernels
  can be unknown, and the original environment distribution can have
  infinite rate moments.
\item
  Under the fixed-design replication contract in Section 6, eighteen
  Bernoulli frequencies provide simultaneous intervals at confidence
  \(1-\alpha\). Write \(\overline D_{s,j}\) for a safe upper endpoint
  for \(D_{s,j}\). Reject if any such endpoint is negative. Otherwise,
  when all required log intervals are safe, put \[
  K_j^+=\frac{e^{\overline D_{s,j}}-1}{s^2},
  \qquad U_j=\max(0,-\underline\ell_{3,j})
  \] and reject if \[
  \underline L>B_\epsilon(U,K^+).                                    \tag{47}
  \] The union of these two rejection rules has type-I error at most
  \(\alpha\) for every law satisfying the full contract. If a required
  interval is unsafe, that leg supplies no certificate. A safe probe
  group can still reject by curvature when the main determinant
  intervals are unsafe.
\end{enumerate}

The first rejection uses classical log-Laplace convexity. The second
calibrates a residual-mixture allowance using measured probe responses.
Their use of a shared confidence event avoids an independence
requirement between \(\underline L\) and \(K^+\).

\subsubsection{4.4.1. Proof of the variance
allowance}\label{proof-of-the-variance-allowance}

For a single preparation suppress the index \(j\) and write \[
h(t)=\log E_Qe^{-tY},\quad 0\le t\le1,\quad
u=-h(1),\quad \mu=E_QY.
\] Finite variance here includes a finite second moment. Differentiating
under the expectation gives \[
h'(t)=-E_{Q_t}Y,\qquad h''(t)=\operatorname{Var}_{Q_t}(Y),\qquad
\frac{dQ_t}{dQ}=\frac{e^{-tY}}{E_Qe^{-tY}}.
\] These identities extend to \(t=0\) by dominated convergence. Since
\(Y\ge0\), \[
\operatorname{Var}_{Q_t}(Y)
\le E_{Q_t}(Y-\mu)^2
\le e^uK.                                                         \tag{48}
\] Taylor's integral formula yields \[
u\le\mu\le u+\tfrac12e^uK.
\] Moreover \(E_{Q_t}Y\) decreases with \(t\), because its derivative is
\(-\operatorname{Var}_{Q_t}(Y)\). Therefore \[
\sup_{0\le t\le1}|h'(t)|\le\mu\le M(u,K).                           \tag{49}
\]

Convexity and (48) bound the chord gap: \[
0\le d:=xh(1)-h(x)
\le\tfrac12x(1-x)e^uK\le e^uK/8.                                  \tag{50}
\] For completeness, subtract \(\tfrac12e^uK\,t(1-t)\) from
\(th(1)-h(t)\). The result has zero endpoints and nonnegative second
derivative, hence is nonpositive.

By (5), \(e^{-x_EY}\) is between the exponentials with parameters
\(\max(0,x-\epsilon)\) and \(\min(1,x+\epsilon)\). Taking expectations
and logs, and using (49), gives \[
r:=\log E_Qe^{-x_EY}-h(x),\qquad |r|\le\epsilon M(u,K).              \tag{51}
\] No independence between \(x_E\) and \(Y\) is used. In each
preparation, \[
\ell_{2,j}=-xu_j-d_j+r_j,\qquad \ell_{3,j}=-u_j.
\] The common \(x\) term cancels: \[
L=u_2d_1-u_1d_2-u_2r_1+u_1r_2.                                  \tag{52}
\] Using \(d_2\ge0\), (50) and (51) proves (45). Interchanging
preparations gives the companion lower bound \[
L\ge-\tfrac18u_1e^{u_2}K_2
-\epsilon\{u_2M(u_1,K_1)+u_1M(u_2,K_2)\}.                          \tag{53}
\] The exponential-family covariance identity is standard {[}3, Section
3.5.1{]}; the one-sided allowance in (45) is its consequence for this
preparation determinant.

\subsubsection{4.4.2. Proof of probe
certification}\label{proof-of-probe-certification}

The weaker source rate gives \[
E_{Q_j}e^{sY_j}=v_{-,j}/v_{1,j}<\infty,
\qquad
E_{Q_j}e^{-sY_j}=v_{+,j}/v_{1,j}.
\] Thus all moments needed below exist. If \(Y'\) is an independent copy
under \(Q_j\), exchangeability gives \[
e^{D_{s,j}}
=E_{Q_j}e^{sY_j}E_{Q_j}e^{-sY_j}
=E\cosh[s(Y_j-Y')]
\ge1+s^2\operatorname{Var}_{Q_j}(Y_j).                              \tag{54}
\] This proves (46). The independent copy is used in the proof and does
not impose independence between experimental arms.

The coefficient one in (46) is sharp. For an equally weighted two-point
law \(Y=m\pm w/2\), with \(m\ge w/2\), \[
\frac{e^{D_s}-1}{s^2\operatorname{Var}Y}
=\left[\frac{\sinh(sw/2)}{sw/2}\right]^2\longrightarrow1.
\] For deterministic \(Y\), the certified variance is exactly zero. The
improvement over a second-moment bound is its cancellation of a common
mean. Feasibility of the weaker probe already implies a coarse finite
second-moment bound through exposure domination, as shown in Appendix A;
the measured probes provide the finer, mean-cancelled budget.

\subsubsection{4.4.3. Resolution of the determinant
allowance}\label{resolution-of-the-determinant-allowance}

\textbf{Proposition 1 (resolution of the determinant allowance).} For
any ordered main void probabilities \(v_{1,j}\ge v_{2,j}\ge v_{3,j}>0\),
regardless of whether the coverage null holds, \[
L\le u_1u_2,\qquad B_\epsilon(u,K)\ge2\epsilon u_1u_2.
\tag{55}
\] Consequently the population margin \(L-B_\epsilon(u,K)\) is
nonpositive whenever \(\epsilon\ge1/2\) and \(K_j\ge0\). The curvature
leg remains a separate restriction.

\textbf{Proof.} When \(u_j>0\), put \(t_j=-\ell_{2,j}/u_j\in[0,1]\).
Then \(L=u_1u_2(t_1-t_2)\le u_1u_2\). If either \(u_j=0\), ordering
makes both relevant log responses zero and the same inequality holds.
Since \(M(u,K)\ge u\), (44) gives the second inequality. \(\square\)

Every \(x_E\in[0,1]\) satisfies (5) with \(x=1/2,\epsilon=1/2\). This
uninformative envelope therefore cannot resolve the ordered-response
alternatives through the determinant allowance. Useful
residual-calibration information must be tighter. More specifically, for
an alternative family with \(u_j\asymp P\), \(L\asymp P^3\) and
\(K_j=O(P^2)\), the variance term in (44) is \(O(P^3)\) while the
ratio-error term is at least of order \(\epsilon P^2\). A positive
cubic-scale margin requires \(\epsilon=O(P)\); a sufficiently small
constant and the variance allowance must still leave a strictly positive
margin. The cooperative example in Appendix E is detected directly by
curvature and does not by itself establish power for this determinant
leg.

There is a concrete cross-preparation restriction beyond fitting a
separate exponential curve to each preparation. Take \(s=1/4\), a common
target factor \(Z=9/10\), reference rate \(\phi_1=1\), endpoint rate
\(\phi_3=3\), and deterministic covering means \(N_1^*=1/10\),
\(N_2^*=1/5\). Let the intermediate rates be \(2\) in the first
preparation and \(3/2\) in the second, with probes at rates \(1/2\) and
\(3/2\). The relative log probabilities are

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Preparation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_-\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\ell_+\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Required intermediate ratio
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(-1/10\) & \(-1/5\) & \(1/20\) & \(-1/20\) & \(1/2\) \\
2 & \(-1/10\) & \(-2/5\) & \(1/10\) & \(-1/10\) & \(1/4\) \\
\end{longtable}
}

The baseline voids are \(v_{1,j}=(9/10)e^{-N_j^*}\). Within each
preparation every entry is on the exact exponential curve
\(v_j(\phi)=Ze^{-\phi N_j^*}\). Thus all its single-preparation Laplace
shape and moment constraints hold. Both local probe dispersions equal
zero, and the measured budgets in (46) are zero. Across preparations,
however, \[
L=\frac1{50},\qquad
L-B_\epsilon(u,0)=\frac{1-8\epsilon}{50}.
\tag{56}
\] The determinant certificate separates this array for
\(\epsilon<1/8\). The array isolates a preparation-dependent calibration
change. Each separate curve fits its own intermediate position, while a
common-position requirement excludes their joint fit. The boundary in
Section 3 retains this restriction, and (44)--(47) supply a simpler
variance allowance with a finite confidence construction.

\section{5. What main-response data alone
identify}\label{what-main-response-data-alone-identify}

\subsection{5.1. Unknown calibration and the rank
constraint}\label{unknown-calibration-and-the-rank-constraint}

For linear old rates \(\rho,2\rho,3\rho\), conditional Poisson coverage
gives \[
q_{3,j}-2q_{2,j}+q_{1,j}
=-E[Z_je^{-\rho N_j^*}(1-e^{-\rho N_j^*})^2]\le0.                  \tag{57}
\] This sign is preserved by environmental averaging. It is not
preserved by arbitrary common nonlinear calibration. For example, take
\(\phi(a)=a^2\), \(Z_j=z_j>0\) and \(N_j^*=c_jA(T)\), where
\(A(T)\downarrow0\). Then \[
\frac{q_{3,j}-2q_{2,j}+q_{1,j}}{A(T)}
\longrightarrow2z_jc_j\rho^2>0.                                  \tag{58}
\]

A second preparation provides a calibration-free leading restriction
under a sparse-residue contract.

\textbf{Proposition 2 (common-calibration response rank).}\\
In (1), let the three \(\phi_i\) be deterministic finite nonnegative
numbers, common across preparations, without a monotonicity assumption.
If \[
E[Z_jN_j^*]=O(A),\qquad E[Z_j(N_j^*)^2]=o(A),\qquad A\downarrow0,
                                                                    \tag{59}
\] then \(\mathscr D/A^2\to0\).

\textbf{Proof.} The bound \(|e^{-z}-1+z|\le z^2/2\) for \(z\ge0\) gives
\[
\delta_{i,j}=(\phi_i-\phi_1)m_j+r_{i,j},\qquad
|r_{i,j}|\le\tfrac12(\phi_i^2+\phi_1^2)E[Z_j(N_j^*)^2]=o(A).
\] The leading matrix is an outer product; its determinant vanishes.
Each remaining term is \(O(A)o(A)\) or \(o(A)^2\). \(\square\)

For a fixed, repeatably conditioned environment \(e\), no sparsity is
needed: \[
\ell_{i,j|e}=-(\phi_i(e)-\phi_1(e))N_j^*(e),\qquad L_e=0.            \tag{60}
\] Both statements require a calibration shared across preparations.
Equation (60) takes conditional probabilities before logarithms. It does
not assert that the determinant formed from unobserved environment
averages is zero.

The experimental restriction in (59) is separability of a common control
vector and a preparation vector. Equation (60) is its exact conditional
counterpart. These are direct algebraic consequences of the probability
model, with a different role from rank ordering in unknown-link
regression {[}2{]}.

\subsection{5.2. Finite mixture
saturation}\label{finite-mixture-saturation}

\textbf{Proposition 3 (finite response compatibility).}\\
Given any finite collection of triples
\(0\le q_{1,\lambda}<q_{2,\lambda}<q_{3,\lambda}<1\), there is a common
strictly increasing three-point calibration \((0,1,R)\) and, for each
label \(\lambda\), a two-point environment satisfying (1) and matching
all three probabilities exactly.

\textbf{Proof.} Put \(v_i=1-q_i\), \(u_\lambda=v_2/v_1\),
\(w_\lambda=v_3/v_1\) and choose a common integer \[
R>\max_\lambda\frac{\log w_\lambda}{\log u_\lambda}.
\] Then \(R\ge2\) and \(u_\lambda^R<w_\lambda<u_\lambda<1\). The
increasing polynomial \(g_R(z)=(1-z^R)/(1-z)\) has a unique root
\(z_\lambda\in(0,u_\lambda)\) of \[
g_R(z_\lambda)=\frac{1-w_\lambda}{1-u_\lambda}.
\] Set \[
Z_\lambda=v_1,\quad
\theta_\lambda=\frac{1-u_\lambda}{1-z_\lambda},\qquad
N_\lambda^*=
\begin{cases}
0&\text{with probability }1-\theta_\lambda,\\
-\log z_\lambda&\text{with probability }\theta_\lambda.
\end{cases}
\] Both probabilities lie strictly between zero and one. Direct
substitution gives \(E[Z_\lambda e^{-\phi_iN_\lambda^*}]=v_i\) for
\(\phi_i=0,1,R\). \(\square\)

The two-point support in Proposition 3 is labelwise. All labels can be
placed on a common product environment, whose total support generally
contains more than two points. A shared mother Poisson process and a
common target Bernoulli factor within each label realize nested triples
\(X_1\le X_2\le X_3\). A nested binary triple has only the outcomes
\(000,001,011,111\), whose probabilities are determined by its three
marginals. Thus the construction also matches its complete triple law.
For independent experimental blocks at finitely many labels it matches
the product data law.

If labels include finitely many observation times, set \(N_j^*(T)=0\)
after the largest selected time. Conditions (59) then hold eventually.
Consequently the asymptotic contract alone supplies no nontrivial
uniformly valid finite test for those independent blocks: a matching
null law has exactly the same data distribution. This finite-label
construction does not enforce a common lifetime kernel or a single
space-time process. The next construction enforces both.

\subsection{5.3. A fixed Cox grain process with false positive averaged
determinants}\label{a-fixed-cox-grain-process-with-false-positive-averaged-determinants}

At each integer site and birth row, let singleton grains have
conditionally independent Poisson births and a fixed lifetime \(h=12k\),
where \(k\ge1\) is an integer specifying one law. Draw a global
environment once: \[
P(E=1)=\varepsilon,\qquad
\beta_0=\varepsilon/(100k),\quad \beta_1=2/k.                        \tag{61}
\] An independent stream of rate \(\eta>0\) has lifetime survival \[
S(a)=(a+1)^{-2},\qquad a=0,1,\ldots,\qquad
B=\sum_{a\ge0}S(a)<2.                                               \tag{62}
\] Every grain remains at its birth site and is present at age \(a\)
when its lifetime exceeds \(a\). This gives a spatially
translation-invariant frozen-grain mechanism. At constant forcing its
birth rule is also time-translation invariant. Old controls multiply
both streams by \(i=1,2,3\); the target multiplier is one.

For any \(T,H\), define \[
n_H=\min\{\lfloor HT\rfloor,(12k-T)_+\},\quad m=\min(T,12k),
\] \[
J_H=\sum_{a=T}^{T+\lfloor HT\rfloor-1}S(a),\quad
J_0=\sum_{a=0}^{T-1}S(a).
\] The same law for all times gives \[
v_{i,H}(T)=E\exp[-\beta_E(m+in_H)-\eta(J_0+iJ_H)].                   \tag{63}
\] This is a genuine conditional Poisson birth-and-lifetime model with a
common target factor and nested preparation windows.

At \(T=k\), \(H_1=1,H_2=10\), first set \(\eta=0\). Then \[
v^0_{i,j}=(1-\varepsilon)e^{-c\varepsilon(1+iH_j)}
+\varepsilon e^{-2(1+iH_j)},\qquad c=1/100.                         \tag{64}
\] As \(\varepsilon\downarrow0\), both \(\mathscr D^0/\varepsilon^2\)
and \(L^0/\varepsilon^2\) converge to \[
\begin{aligned}
K={}&c[10e^{-4}(1-e^{-2})^2-e^{-22}(1-e^{-20})^2]\\
&-e^{-26}(1-e^{-2})(1-e^{-20})(e^{-2}-e^{-20})>10^{-3}.              
\end{aligned}
\tag{65}
\] To verify the expansion, write
\(\delta_{2,j}=\varepsilon[cH_j+a_j(1-b_j)]+O(\varepsilon^2)\) and
\(\delta_{3,j}=\varepsilon[2cH_j+a_j(1-b_j^2)]+O(\varepsilon^2)\), where
\(a_j=e^{-2(1+H_j)}\), \(b_j=e^{-2H_j}\). Multiply the two pairs in (2).
Since \(v_{1,j}\to1\), (3) has the same coefficient. The elementary
bounds \(.135<e^{-2}<.136\), \(e^{-4}>.018\), \(e^{-22}<10^{-9}\) and
\(e^{-26}<10^{-11}\) prove the last inequality.

Take \(\eta(\varepsilon)=\varepsilon^2/10000\). Since
\(J_0,J_H\le B<2\), adding this nonzero tail changes each probability by
\(O(\varepsilon^2)\) and each determinant by \(O(\varepsilon^3)\). For
all sufficiently small \(\varepsilon\), both averaged determinants are
positive and all hole probabilities are \(O(\varepsilon)\). Conditional
on either environment, (60) still gives \(L_E=0\), while (57) remains
nonpositive before and after averaging.

There is also an explicit finite certificate. For
\(\varepsilon=10^{-3}\) and \(\eta=10^{-10}\), rational exponential and
logarithm bounds give \[
\mathscr D^0>10^{-9},\qquad L^0>10^{-9},\qquad
\max q^0_{i,j}<131/100000.
\] Here \(J_0(k)<2\) and \(J_H(k)\le1\) for every \(k\ge1\). Each void
changes by at most \(5\eta\), so each response changes by at most
\(10\eta\). Product expansion bounds the determinant change by
\(40(131/100000)\eta+200\eta^2<6\times10^{-12}\). The voids exceed
\(1/2\), so the corresponding bound for \(L\) is
\(160(131/100000)\eta+800\eta^2<3\times10^{-11}\). Thus, uniformly over
\(k\), \[
\mathscr D(k)>9\times10^{-10},\qquad L(k)>9\times10^{-10},\qquad
\max q_{i,j}(k)<.002.                                               \tag{66}
\] The rational enclosure procedure is specified in Section 7.

For each fixed \(k\), when \(T\ge12k\) the compact old grains disappear.
Formula (63) becomes \(\overline Z_Te^{-i\eta J_H}\), hence \(L=0\)
exactly. Also \[
J_H(T)\sim\frac{H}{1+H}\frac1T,
\] by comparison with the integral of \((a+1)^{-2}\); the weighted first
old moment is \(O(T^{-1})\) and the second is \(O(T^{-2})\). Thus this
law satisfies the pointwise sparse-residue contract. Its stationary void
curve at normalized rate \(a\ge0\) is \[
v_{\rm stat}(a)=e^{-a\eta B}
[(1-\varepsilon)e^{-12c\varepsilon a}+\varepsilon e^{-24a}],          \tag{67}
\] independent of \(k\). Its leading old-tail response is independent of
\(k\) as well. Yet (66) can occur after any prescribed time by selecting
a larger \(k\). Stationary calibration and that leading tail coefficient
do not give a uniform sign onset for this family. A single member does
not remain positive at all late times.

\section{6. Complete replication and simultaneous
inference}\label{complete-replication-and-simultaneous-inference}

\subsection{6.1. The joint frequency
event}\label{the-joint-frequency-event}

For preparation \(j\), a complete repeat gives \[
(X_{1,j,r},X_{2,j,r},X_{3,j,r},X_{-,j,r},X_{+,j,r})\in\{0,1\}^5,
\] where \(X=1\) denotes covered or damaged and \(X=0\) denotes void or
open. Across \(r=1,\ldots,n_j\), these vectors are independent and
identically distributed. Their internal dependence is unrestricted. The
two preparation samples may also be dependent, provided each has the
stated independent-repeat property.

For a class \(\mathcal A\) of compatible marginal arrays, define
\(\mathfrak P_n(\mathcal A)\) to consist of all joint laws of two
size-\(n\) preparation samples whose group marginal laws are
\(Q_j^{\otimes n}\), where \(Q_j\) is a law on \(\{0,1\}^5\) with void
means \(1-E_{Q_j}X_{i,j}=v_{i,j}\) for one array
\(\mathbf v\in\mathcal A\). The two group samples may have any coupling.
The shared-environment representation is imposed on \(\mathbf v\); the
admissible \(Q_j\) include every five-bit law with those means. In
particular, independent Bernoulli arms and independent preparation
samples belong to this experiment. The minimax radius risk used above is
\(R_n(\mathcal A)=\inf_{\widehat\varepsilon}\sup_{P\in\mathfrak P_n(\mathcal A)}E_P|\widehat\varepsilon-\varepsilon_*(\mathbf v(P))|\).
A specified Poisson replay protocol gives a more structured observation
law within the marginal framework.

For a mixed-law probability the environment is redrawn in each complete
repeat. For a conditional-environment probability the same environment
is retained while the controlled noise is independently redrawn. These
estimate different probabilities. Separate spatial sites from a
long-range field are not automatically independent repeats.

For each preparation measure the baseline void frequency
\(\widehat v_j\) and, for \(a\in\{2,3,-,+\}\), the two frequencies \[
\widehat p_{a,j}^\pm
=\frac1{n_j}\sum_r\mathbf1\{X_{a,j,r}-X_{1,j,r}=\pm1\}.
\] There are \(2(1+4\cdot2)=18\) Bernoulli means. Let \[
t=\log(36/\alpha),\qquad z_j=t/n_j,\qquad
R(y,z)=\min\left\{1,\frac53z+\sqrt{2yz+\frac73z^2}\right\}.           \tag{68}
\]

\textbf{Lemma 1 (simultaneous mean coverage).}\\
With probability at least \(1-\alpha\), all eighteen true means differ
from their empirical frequencies by at most their radius \(R\).

\textbf{Proof.} If \(B\) is Bernoulli with mean \(\mu\), then for
integers \(k\ge2\), \(E|B-\mu|^k\le\mu\) and \(k!\ge2\cdot3^{k-2}\).
Hence, for \(|\lambda|<3\), \[
\log Ee^{\lambda(B-\mu)}
\le\frac{\mu\lambda^2}{2(1-|\lambda|/3)}.
\] Chernoff's argument for the empirical mean gives \[
P\{|\widehat\mu-\mu|>\sqrt{2\mu z}+2z/3\}\le2e^{-t}.
\] Write \(d=|\widehat\mu-\mu|\). If \(d\ge2z/3\), use
\(\mu\le\widehat\mu+d\), square the inequality, and solve the quadratic
to obtain \(d\le5z/3+\sqrt{2\widehat\mu z+7z^2/3}\). If \(d<2z/3\) this
bound also holds. Truncation at one is valid. A union bound over
eighteen means proves the result. \(\square\)

The radius follows directly from the Bernoulli Bernstein argument above;
{[}4{]} supplies the broader variance-sensitive inference context.

\subsection{6.2. Safe logarithms and the determinant
interval}\label{safe-logarithms-and-the-determinant-interval}

On the event in Lemma 1, \[
v_{1,j}\in V_j=[\max(0,\widehat v_j-b_j),\min(1,\widehat v_j+b_j)],
\qquad b_j=R(\widehat v_j,z_j),
\] \[
\delta_{a,j}\in I_{a,j}
=[\widehat\delta_{a,j}-r_{a,j},\widehat\delta_{a,j}+r_{a,j}],
\] where \(\widehat\delta=\widehat p^+-\widehat p^-\) and
\(r_{a,j}=R(\widehat p^+_{a,j},z_j)+R(\widehat p^-_{a,j},z_j)\).

For \(f(v,d)=\log(1-d/v)\), call the rectangle \(V_j\times I_{a,j}\)
safe when \[
\inf V_j>0,\qquad \inf V_j-\sup I_{a,j}>0.                           \tag{69}
\] On a safe rectangle, \(f_d=-1/(v-d)<0\) and \(f_v=d/[v(v-d)]\) has
constant sign along any horizontal edge. The minimum and maximum
therefore occur at the four corners, even for negative responses. Their
extrema give \([\underline\ell_{a,j},\overline\ell_{a,j}]\).

For the four main log responses, let
\(\widehat\ell_{i,j}=f(\widehat v_j,\widehat\delta_{i,j})\) and let
\(\eta_{i,j}\) be the maximum distance from this value to its interval
endpoints. Then a valid determinant half-width is \[
\begin{aligned}
\mathcal R={}&
|\widehat\ell_{3,2}|\eta_{2,1}
+|\widehat\ell_{2,1}|\eta_{3,2}
+|\widehat\ell_{3,1}|\eta_{2,2}
+|\widehat\ell_{2,2}|\eta_{3,1}\\
&+\eta_{3,2}\eta_{2,1}+\eta_{3,1}\eta_{2,2}.
\end{aligned}                                                       \tag{70}
\] Thus \(\underline L=\widehat L-\mathcal R\) is a lower confidence
endpoint. It follows by expanding both products, without assuming that
their estimates are independent or unbiased.

Each safe probe pair gives \[
\overline D_{s,j}=\overline\ell_{-,j}+\overline\ell_{+,j}.
\] Under the null it is at least \(D_{s,j}\ge0\) on the same event. If
some \(\overline D_{s,j}<0\), the curvature rejection is valid.
Otherwise, when all rectangles needed for the determinant leg are safe,
\(K_j\le K_j^+\) and \(u_j\le U_j\). Monotonicity of (44) gives \[
L\le B_\epsilon(u,K)\le B_\epsilon(U,K^+),
\] which excludes (47) on the coverage event. Both false rejections are
therefore contained in its complement. This proves Theorem 18(c).

For the exact conditional null (60), both preparations must use the same
fixed or repeatably conditioned environment \(e\), with its calibration
shared across preparations. Three-arm repeats then need only ten
frequencies: two baselines and eight signed difference frequencies.
Taking \(t=\log(20/\alpha)\) and using (69)--(70), \(\underline L>0\)
rejects that conditional class. Applying this zero allowance to an
unknown environmental average is invalid.

\subsection{6.3. What rare pairing pays
for}\label{what-rare-pairing-pays-for}

Suppose the void probabilities are bounded below by a fixed positive
constant and the actual paired differences satisfy \[
P(X_{a,j}\ne X_{1,j})\le P,\qquad a=2,3,-,+.                         \tag{71}
\] The arms can have much larger individual damage probabilities. Under
monotone replay using a mother Poisson process, (71) is paid for by the
response probability itself; mere closeness of marginal means does not
imply it for an arbitrary coupling.

Let \(n_1=n_2=n\) and \(z=t/n\). Lemma 1 and the corner derivatives give
log-endpoint errors \[
\eta=O\!\left(\sqrt{Pz}+z+P\sqrt z\right)
=O\!\left(\sqrt{Pz}+z\right),                                      \tag{72}
\] where the final bound uses \(P\le1\) and sufficiently small \(z\).
The determinant error is \(O(P\eta+\eta^2)\).

\textbf{Proposition 4 (sufficient replication orders).} Fix a void lower
bound \(v_*>0\), a feasible step \(s>0\) and a finite variance-envelope
constant \(C_K\). There are constants \(C<\infty\) and \(P_0>0\),
depending only on these fixed quantities, with the following property.
Consider any fixed-design experiment satisfying Section 6.1, (71),
\(0<P\le P_0\), and \(v_{a,j}\ge v_*\) for every arm. Let
\(t=\log(36/\alpha)\) and take \(n\) complete repeats per preparation.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Suppose the main responses are ordered, \(D_{s,j}\ge0\),
  \(\overline K_j(s)\le C_KP^2\), \(0\le\epsilon\le1\), and
  \(\Delta=L-B_\epsilon(u,\overline K(s))>0\). If \[
  n\ge C\frac{P^3}{\Delta^2}\log(36/\alpha),
  \tag{73}
  \] then, on the simultaneous event of Section 6.2, the determinant
  certificate rejects unless the curvature leg has already rejected. In
  particular, its rejection probability is at least \(1-\alpha\).
\item
  If \(D_{s,j}=-g<0\) for one preparation, then \[
  n\ge C\frac{P}{g^2}\log(36/\alpha)
  \tag{74}
  \] is sufficient for curvature rejection on that event. For this part
  the constant depends only on \(v_*\), and no variance envelope is
  needed.
\end{enumerate}

\textbf{Proof.} On the coverage event, a Bernoulli frequency whose true
mean is at most \(P\) has empirical radius \(O(\sqrt{Pz}+z)\):
substitute \(\widehat p\le P+R(\widehat p,z)\) into (68) and solve its
square-root bound. The baseline radius is \(O(\sqrt z+z)\). The
rare-pair contract gives \(|\delta_{a,j}|\le P\). Together with the void
bound this gives \(u_j=O(P)\) and \(|D_{s,j}|=O(P)\). Thus
\(\Delta=O(P^2)\) in part (a) and \(g=O(P)\) in part (b). Either sample
condition implies \(z=O(P)\). The difference rectangles consequently
have \(d=O(P)\) throughout. For sufficiently small \(P_0\), the common
void bound makes every required log rectangle safe; the
baseline-coordinate derivative is \(O(P)\) and the difference-coordinate
derivative is uniformly bounded. This proves (72) on the event with
uniform constants.

For (a), the determinant error is \(O(P\eta+\eta^2)\). The measured
variance budget changes by \(O(\eta/s^2)\), and the upper log endpoints
change by \(O(\eta)\). On \(\overline K_j(s)\le C_KP^2\) the resulting
allowance error is again \(O(P\eta+\eta^2)\), uniformly over
\(0\le\epsilon\le1\). Since \(0<\Delta\le L=O(P^2)\), (73) with a
sufficiently large constant pays both the square-root and linear terms
in (72), and makes their total contribution smaller than \(\Delta\). It
also ensures safe rectangles by taking \(P_0\) small enough. For (b),
\(g=O(P)\) and (74) makes the two probe-log errors smaller than \(g\).
\(\square\)

These are uniform sufficient orders under specified envelopes. In the
balanced regime \(u_j\asymp P\), a cubic determinant margin additionally
requires the calibration precision described in Proposition 1.
Substitution of an estimated margin alone does not establish these
sample conditions. The linear certificate in Theorem 17 has its own
explicit finite radii (40); Proposition 4 concerns the two variance-test
legs. Moving the probe step toward zero, adaptive stopping, or using
correlated spatial observations as repeats changes the sampling
contract.

\section{7. Reproducible analytic and synthetic
checks}\label{reproducible-analytic-and-synthetic-checks}

The package contains deterministic analytic calculations, fixed
synthetic count fixtures and implementations of the confidence formulas.
Section 6 proves the probability guarantees for complete repeats.

The scalar sign calculations use rational interval endpoints. For
\(x\ge0\), a finite positive Taylor sum for \(e^x\) has remainder at
most the next term divided by \(1-x/(m+2)\) when \(x<m+2\). Taking
reciprocals encloses \(e^{-x}\). For \(0<v\le1\), the series \[
-\log v=\sum_{r=1}^m\frac{(1-v)^r}{r}+\mathcal E,\qquad
0\le\mathcal E\le
\frac{(1-v)^{m+1}}{(m+1)v}
\] gives log enclosures. Each rational operation is rounded outward to a
fixed rational grid. These bounds certify (66) and (86).

The general-step count calculator implements (68)--(70) and the two
variance-test rejection legs. It accepts two sets of five-bit outcome
counts, \(\alpha\), a fixed probe step and a valid ratio-error bound.
Bits are ordered \((1,2,3,-,+)\). The calculator uses 80-digit Decimal
arithmetic with numerical guards. Generic decisions near a numerical
boundary require separate interval certification; the rational scripts
certify the specified scalar and count decisions.

The local-boundary module reconstructs the four environments, checks
their three anchor moments, evaluates the radius comparison at
decreasing dispersion, checks the common-block variance inequality on a
fixed-seed set of one thousand configurations, and evaluates the
probability distance and Bernoulli divergence of the radius-comparison
pair. These are deterministic construction diagnostics using 80-digit
Decimal arithmetic; the analytic bounds in Section 3.4 establish the
uniform claims.

The radius-upper module checks both moment-repair branches on 160
fixed-seed pairs, target moments and exposure support, the
calibration-marginal kernel identity, the response-opening triangle, and
the positive radius lower bound in the mass-one discontinuity example.

The unknown-mass/mean module checks twelve finite shared-environment
fixtures with unequal mass and mean changes. It verifies thinning and
activation, the ambient calibration law and updated overlap budget,
affine support/cone preservation, and both higher-moment repair branches
against the target moments.

The critical-mass module checks four shrinking-mass realizations and
hard pairs in the subcritical, critical and consistent regimes. It
verifies exact raw distances, uniform Taylor remainders,
deterministic-branch margins, the response triangle's linear
private-mass scale and the product-Bernoulli divergence. These are
deterministic finite-construction checks; Section 3.7 proves the uniform
modulus and matching risk bounds. The projection estimators and
confidence inversions remain variational constructions.

The two-scale module verifies positive-exposure symmetric anchor laws
with dispersion exceeding the private-mass scale, their joint endpoint
allocations, and both lower-bound pairs including the zero-heterogeneity
edge. It uses Decimal construction diagnostics. The uniform two-sided
opening, modulus and minimax conclusions are proved in Section 3.8;
projection and confidence inversion are variational procedures.

The half-step modules compute the population profiles, the polynomial
certificate, the deterministic-anchor nonzero-error boundary and minimum
radius, and the stable overlap count certificate. Three hundred
constructed common environments check the closed-form boundary across
unequal masses and exposure ratios, with compatible common-law controls.
Theorem 15 supplies the general center-cover search as a finite
construction; the implemented programs cover the listed closed-form and
scalar certificates.

The adaptation module checks the product-Bernoulli likelihood
second-moment identity, its fourth-order scaling, logarithmic
alternative budgets and the absolute-risk transfer bound on 24 finite
comparison fixtures. These Decimal diagnostics accompany the analytic
proofs in Section 3.9; they neither optimize the variational estimators
nor simulate coverage.

The profile module computes the linear certificate in Theorem 17. For
the heterogeneous array (41), exact rational root comparisons enclose
the Gaussian nodes, fractional powers and Hermite coefficients. Interval
Gaussian elimination retains the coefficient uncertainty in the linear
functions, and outward rational square-root bounds propagate the
confidence radii. The rational choice \(t=6.58>\log(720)\) is certified
by a positive Taylor partial sum for \(e^{6.58}\). It supplies the
displayed finite-sample lower endpoints at \(\alpha=0.05\). The profile
roots in the table are high-precision numerical summaries; the positive
population and count margins are certified independently of those roots.

Synthetic checks cover a deterministic-coverage null; the
cross-preparation array (56), including its separate exact exponential
curves and loss of a positive allowance margin at \(\epsilon=1/8\);
negative signed responses; unsafe logarithms; a safe curvature rejection
when the main determinant is unsafe; the heterogeneous
shared-calibration separation and a compatible common-ratio control; the
fixed Cox counterexample; finite-mixture reconstruction; and exact
enumeration of the cooperative finite cone. Fixed seeds and all
constructions are included in the check script. The replication unit
remains a complete repeat, independently of how many coordinates are
recorded within it.

\section{8. Discussion}\label{discussion}

Separate heterogeneous coverage fits do not guarantee a shared
explanation. The absolute weaker-source void probabilities retain a
common environmental mass budget that disappears under separate
normalization. Combining that budget with exposure moments and the
calibration band gives the exact joint boundary for the closure of the
finite-label probability representation.

The local theory also quantifies what exposure heterogeneity can change.
On the anchor family of Theorems 4--5, matching upper bounds and
four-environment realizations determine the first-order support
correction \(\sigma\sqrt\kappa G_\epsilon\). The full array has a
minimum calibration radius stable to second order around its realizing
radius. The deterministic-anchor comparison differs at first order with
the explicit coefficient in (22k). These results retain all three anchor
moments and optimize over the unknown central ratio.

The minimum calibration radius makes the gain concrete. With \(r=1/2\),
\(\beta=3/4\) and normalized intermediate responses \(3/5,4/5\),
separate fits within one calibration band need radius about \(0.10376\),
while joint compatibility needs about \(0.33048\). The stable overlap
inequality extends the distinction to heterogeneous anchors. Its strict
example remains outside the joint model even when separate profiles and
the variance-adjusted determinant are feasible.

Finite-sample certificates preserve these restrictions on one
eighteen-frequency event. The \(\delta^{-2}\log(1/\alpha)\) replication
order and its matching lower bound concern the entire testing class; the
lower-bound construction uses ordinary shape violations. They calibrate
the sampling cost of compatibility testing. Corollary 5.1 addresses
radius estimation: a quadratic change in anchor probabilities can
produce a linear change in the required radius, yielding a local
\(n^{-1/4}\) risk lower bound. This lower bound uses two compatible
arrays rather than a shape violation. Theorems 6--7 establish the
matching upper rate on the observable local moment class (22o), using a
calibration-preserving moment repair and verified response-opening
margin. The estimator and confidence interval are defined by compact
variational problems. Theorems 8--9 release the fixed nuisance values:
the same square-root exponent and matching statistical orders hold when
each preparation's mass and first anchor vary over the compact ranges in
(22u). The mass and mean adjustments preserve a common environment
before the higher-moment repair.

Theorems 10--11 quantify the shrinking-margin case on the stated
frontier tube: the factor \(1/p_n\) in the sharp modulus leads to risk
\(\min\{1,n^{-1/4}/p_n\}\) and the critical quantity \(np_n^4\). A
scale-adaptive construction attains the same estimation and
fixed-confidence expected-diameter orders without knowing \(p_n\). The
mass-one counterexample identifies a boundary where the radius map loses
continuity.

Theorem 12 separates the mass scale from the exposure standard-deviation
envelope. The condition \(h^2\le bp\) permits dispersions much larger
than \(p\), while preserving private-block interior mass. Its matching
risk contains a regular \(n^{-1/2}/p\) term and a capped heterogeneity
term \(\min(h,n^{-1/4})/p\). Uniform consistency therefore requires both
\(np^2\to\infty\) and \(\min(h/p,n^{-1/4}/p)\to0\). The former \(np^4\)
boundary is recovered whenever \(h/p\) stays bounded below; smaller
heterogeneity can permit consistency beyond that boundary.

Unknown-envelope inference changes these oracle guarantees. Theorem 13
proves that full-union honesty forces fourth-root expected diameter even
on deterministic arrays. Theorem 14 shows that point estimation can
uniformly retain the deterministic regular rate, with an optimal
logarithmic price over the heterogeneity envelopes. Its thresholded
projection uses only the observed raw frequencies; both lower bounds use
compatible pairs in the same finite-label model.

The particle-process examples explain why these observation contracts
matter. A frozen Cox environment can change averaged determinant signs,
and the cooperative recovery model in Appendix E yields a source-probe
curvature exclusion. A specified common space-time grain process adds
restrictions beyond the finite-label representation. A rejection of the
representation excludes every grain law satisfying its observation
contract; a feasible array must also satisfy the additional process
constraints to admit that physical interpretation.

For an application, the essential inputs are the absolute source-void
probabilities, the certified affine probe relation and the pointwise
calibration-error budget. Independently repeated complete experiments
estimate the required binary means. These inputs connect the joint
feasibility question to moment problems, partial identification,
heterogeneous mixtures and finite-sample tests.

\section{Appendix A. Alternative budgets and
sharpness}\label{appendix-a.-alternative-budgets-and-sharpness}

\subsection{A.1. Bounded residual
support}\label{a.1.-bounded-residual-support}

If \(Y_j\) has essential support width at most \(w_j\), every
exponential tilt has variance at most \(w_j^2/4\). To see this, write
its support as \([m,m+w]\) and use \(E[(Y-m)(m+w-Y)]\ge0\) to obtain
\(\operatorname{Var}Y\le(EY-m)(m+w-EY)\le w^2/4\). Repeating the
chord-gap proof gives \[
0\le xh_j(1)-h_j(x)\le x(1-x)w_j^2/8\le w_j^2/32.
\] Since \(m\le u_j\le m+w_j\), \(\sup Y_j\le u_j+w_j\), so (51) can
instead be bounded by \(\epsilon(u_j+w_j)\). Thus \[
L\le\frac{u_2w_1^2}{32}
+\epsilon(2u_1u_2+u_2w_1+u_1w_2).                                 \tag{75}
\] A support-width bound is not an empirical ordinary variance estimate.

Both \(1/32\) in (75) and \(1/8\) in (45) are asymptotically sharp
within actual frozen grain processes. For \(w>0\), take a low
environment with lifetime-five grains at rate \(w/4\). In a high
environment use lifetime-two grains at rate \(2w/3\) and lifetime-five
grains at rate \(w/12\). Use \(T=1\), preparation lengths one and four,
old multipliers \(1,2,3\), and target multiplier one. Add an
environment-independent stream of rate \(\eta=w^2\) with survival (62).
Choose \[
P(E=\mathrm{low})=(1+e^w)^{-1},\quad
P(E=\mathrm{high})=e^w/(1+e^w).
\] In the short preparation, total reference void exponents differ by
\(w\); the reference-void weights are exactly equal. Hence \(Y_1\) under
\(Q_1\) has two equally likely values of width \(w\), and \(K_1=w^2/4\).
In the long preparation \(Y_2=b=2w+2\eta J_2\) is constant, where
\(J_2=\sum_{a=1}^4S(a)\). With \(x=1/2\), \[
L=b\left[\tfrac12\log\cosh(w/2)-\log\cosh(w/4)\right],
\qquad u_2=b.
\] Expansion at zero gives \(L/(u_2w^2/32)\to1\) and
\(L/(u_2e^{u_1}K_1/8)\to1\). The same example realizes the two-point
sharpness in (54), and its nonzero lifetime tail persists for every
\(w>0\).

\subsection{A.2. Exposure domination with known lifetime
kernels}\label{a.2.-exposure-domination-with-known-lifetime-kernels}

Let \(C_j=-\log Z_j+\phi_1N_j^*\) be the total reference covering mean;
put \(C_j=\infty\) when \(Z_j=0\). If a valid geometric bound gives
\(Y_j\le r_jC_j\) wherever \(C_j<\infty\), then \[
E_{Q_j}Y_j^2
=\frac{E[Y_j^2e^{-C_j}]}{v_{1,j}}
\le\frac{4e^{-2}r_j^2}{v_{1,j}},                                   \tag{76}
\] using \(\sup_{c\ge0}c^2e^{-c}=4e^{-2}\). Zero-weight environments
contribute zero. No original-environment rate moment is required.

For finitely many fixed known lifetime survival kernels \(S_k(a)\) and
arbitrary correlated, finite almost surely environmental rates
\(\beta_k\), set \[
J_{0,k}=\sum_{a=0}^{T-1}S_k(a),\qquad
J_{j,k}=\sum_{a=T}^{T+N_j-1}S_k(a).
\] For old multipliers \(1,2,3\) and target one, \[
C_j=\sum_k\beta_k(J_{0,k}+J_{j,k}),\quad
Y_j=2\sum_k\beta_kJ_{j,k},\quad
r_j=\max_k\frac{2J_{j,k}}{J_{0,k}+J_{j,k}}.                         \tag{77}
\] Assume \(S_k(0)=1\), so the denominators are positive for \(T\ge1\).
A safe lower confidence bound for \(v_{1,j}\) can be used in (76) on the
same coverage event. Unknown kernels require an independent geometric
certification.

If the stationary reference void is uniformly at least \(v_0>0\), then
finite-reference voids are at least \(v_0\), and Cauchy--Schwarz gives
\(u_j\le E_{Q_j}Y_j\le2e^{-1}r_j/\sqrt{v_0}\). At \(\epsilon=0\), (45)
implies the uniform bound \[
L\le
\frac{e^{-3}r_1^2r_2}{v_0^{3/2}}
\exp\!\left(\frac{2e^{-1}r_1}{\sqrt{v_0}}\right).                    \tag{78}
\] For fixed kernels with \(r_j=O(A(T))\) this is \(O(A(T)^3)\). This
stronger kernel contract excludes the moving compact-lifetime family
used for nonuniformity in Section 5.3.

For probes satisfying (6), \(\phi_1\ge s\Delta_3\) implies
\(Y_j\le C_j/s\). Thus (76) already gives a coarse finite budget for
that subclass. The two measured probes retain the finer variance
information and remove the squared mean.

\section{Appendix B. A one-sided observation
obstruction}\label{appendix-b.-a-one-sided-observation-obstruction}

The wider representation experiment in this appendix observes arbitrary
nonnegative finite \(Y\) under a distribution \(Q\), with no tail
budget. Each environment draw permits finitely many binary void queries
with conditional means \(e^{-tY}\), \(t\ge0\). Queries can be paired or
sequentially chosen. The total number of independently redrawn
environments is at most a fixed \(m\). No weaker-forcing query
corresponding to a negative Laplace parameter is available.

\textbf{Proposition 5.} If a possibly randomized upper confidence bound
\(U\in[0,\infty]\) satisfies \[
P_Q\{\operatorname{Var}_QY\le U\}\ge1-\alpha
\] for every finite-variance law in this experiment, then at
\(Q_0=\delta_0\), \[
P_{Q_0}\{U=\infty\}\ge1-\alpha.                                    \tag{79}
\]

\textbf{Proof.} Suppose \(P_{Q_0}(U<\infty)>\alpha\). Choose a finite
\(c\) with \(P_{Q_0}(U\le c)>\alpha\). Set
\(Q_M=(1-\delta)\delta_0+\delta\delta_M\). With probability at least
\((1-\delta)^m\) all environment draws equal zero and the complete query
data have exactly their \(Q_0\) distribution. Choose \(\delta>0\) small
enough that \((1-\delta)^mP_{Q_0}(U\le c)>\alpha\) and then choose \(M\)
so large that \(\delta(1-\delta)M^2>c\). On that identical-data event
coverage fails, contradicting the assumed bound. \(\square\)

This is an elementary rare-contamination obstruction for the stated
query experiment, within the general nonparametric impossibility setting
discussed in {[}8{]}. Known-rate exposure control in Appendix A and the
weaker-rate intervention in (6) provide the additional information
supporting finite budgets.

\section{Appendix C. A self-contained finite-count
witness}\label{appendix-c.-a-self-contained-finite-count-witness}

For the array in Section 4.3, the exact minorant \(p\) is defined by
value and derivative interpolation of \(t^{17/10}\) at
\(a,b=1/2\mp2\sqrt6/15\). The exact majorant \(q\) interpolates
\(t^{13/10}\) at \(0,1\) and twice at \(1/2\). The following displayed
coefficient centers enclose the corresponding exact coefficients with
error at most \(5\times10^{-13}\) per entry; \(q_0=0\) exactly.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Coefficient & Minorant \(p\) & Majorant \(q\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \(-0.006914452375\) & \(0\) \\
1 & \(0.162611267906\) & \(0.512648562186\) \\
2 & \(1.013345008781\) & \(0.711063898866\) \\
3 & \(-0.170765293415\) & \(-0.223712461052\) \\
\end{longtable}
}

Each root enclosure is obtained by integer comparisons: for rational
\(y\ge0\), choose consecutive grid points \(k/10^{70},(k+1)/10^{70}\)
bracketing the positive root through their exact integer powers.
Applying this to the Gaussian square root and fractional powers, then
solving the four Hermite equations by outward interval elimination,
gives coefficient enclosures contained in the displayed cells. Bounds on
the exact polynomials follow from interpolation; the rounded centers
need not retain their contact properties.

The complete five-bit integer counts, with bits ordered \((1,2,3,-,+)\),
are:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Outcome & Preparation 1 & Preparation 2 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
11111 & 200000000000 & 200000000000 \\
11101 & 400000000000 & 400000000000 \\
01101 & 94212386486 & 39123810152 \\
00101 & 20454280180 & 75542856514 \\
00100 & 57333333333 & 57333333333 \\
00000 & 228000000001 & 228000000001 \\
\end{longtable}
}

All unlisted outcomes have zero count, and each column sums to
\(10^{12}\). Use \(\alpha=1/20\), \(s=1/2\), \(x_0=1/4\),
\(\epsilon=1/10\) and the conservative rational value
\(t=329/50>\log(720)\). The last inequality follows by summing the
positive Taylor series of \(e^{329/50}\) through degree 39; its partial
sum already exceeds 720. Compute the radii in (68) by outward rational
square-root bounds, and propagate the displayed coefficient cells
through (39)--(40). The resulting exact rational lower endpoints exceed
\(0.0039293\) and \(0.0039310\). This calculation includes the
coefficient uncertainty and establishes the stated finite-count
rejection without a floating-point boundary decision.

\section{Appendix D. Finite counts for the nonzero-error overlap
exclusion}\label{appendix-d.-finite-counts-for-the-nonzero-error-overlap-exclusion}

For the heterogeneous example in Section 3.3, the five-bit counts below
use the same order \((1,2,3,-,+)\) and \(10^{12}\) complete repeats per
preparation.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Outcome & Preparation 1 & Preparation 2 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
11111 & 100000000000 & 100000000000 \\
11101 & 450000000000 & 450000000000 \\
01101 & 182358160847 & 71572961889 \\
00101 & 42551839152 & 153337038110 \\
00100 & 112455000000 & 112455000000 \\
00000 & 112635000001 & 112635000001 \\
\end{longtable}
}

All other counts vanish. Use \(r=1/2\), \(s=1/2\), \(\epsilon=1/8\),
\(\alpha=1/20\) and the certified rational \(t=6.58\) from Appendix C.
Propagate the eighteen-frequency radii into the weak-void intervals,
quadratic-deviation upper endpoints and absolute intermediate-difference
lower endpoint as specified after (21). Fraction endpoints and outward
square-root bounds give a finite overlap-margin lower bound above
\(0.04125\). The same counts do not reject through the older
variance-adjusted determinant.

A second, entirely linear certificate uses (22) at \(r=1/2\),
\(\lambda=150\). In the five-coordinate order of (7) its coefficient
vectors are \(d_1=(-37,150,-150,0,-1)\) and
\(d_2=(-301/8,150,-150,0,1)\). The certified rational support upper
bound is \(81/200\). The rational radii from (26) give a count-margin
lower bound above \(0.01540\). This single direction is valid over the
whole band \([0,1]\), so it is also a finite covering certificate for
any allowed central ratio at error \(1/8\).

The population intermediate probabilities are algebraic:
\(\beta E R^{7/4}\) and \(\beta E R^{5/4}\) for equal weights on
\(49/100,51/100\). Integer fourth-root enclosures certify the population
margins in (21); rational logarithmic remainders separately certify the
old allowance's positive slack. The counts are a specified deterministic
fixture. The certificate verifies the finite decision under the stated
replication contract.

\section{Appendix E. Cooperative recovery as an
application}\label{appendix-e.-cooperative-recovery-as-an-application}

Random-grain models with long-range dependence and nonlinear readouts
provide a related probabilistic setting {[}6{]}. Here the cooperative
interval process illustrates the source-probe statistics.

We evaluate the new statistics in the interval-disaster model shared
with {[}9{]}. Its finite-cone reduction {[}9, Proposition 8.1{]} applies
to this protocol. The calculation below is a self-contained
short-protocol illustration of the inference rules. Let the hole set
evolve on \(\mathbb Z\) by \[
H_{n+1}=(H_n\cap(H_n+1))\cup D_{n+1},\qquad H_0=\varnothing.         \tag{80}
\] At each integer origin, a Poisson event of length \(r\ge2\) and rate
\(a\nu_r\) places \(r\) consecutive holes in the current row. Rows and
origin-length streams are independent. Assume \[
C=\sum_{r\ge2}\nu_r>0,\qquad A=\sum_{r\ge2}r\nu_r<\infty.            \tag{81}
\] All intervals have length at least two, so \(A\ge2C\). This is a
noisy one-dimensional AND eroder, related to the classical dynamics
considered in {[}5{]}. Its interval births may be unbounded and
correlated across sites.

Prepare for \(j=1\) or \(j=2\) old updates at rate \(a\), then make one
target update at any fixed rate \(b\ge0\). Let \(v_{a,j}(b)\) denote the
terminal open probability.

\textbf{Proposition 6 (exact short-protocol evaluation).}\\
For the model (80)--(81), \[
\begin{aligned}
v_{a,1}(b)&=e^{-bA}g_1(a),
&g_1(a)&=e^{-aA}(2-e^{-aC}),\\
v_{a,2}(b)&=e^{-bA}g_2(a),
&g_2(a)&=e^{-2aA}(4-3e^{-aC}).
\end{aligned}                                                       \tag{82}
\] For old rates \(a=\rho,2\rho,3\rho\), define \(L\) by (3). Then, as
\(\rho\downarrow0\), \[
L=2C^2(4A-3C)\rho^3+O(\rho^4)>0                                  \tag{83}
\] for all sufficiently small \(\rho>0\). For preparation one and every
feasible \(0<s\le1/2\), use \(a_\pm=(1\pm2s)\rho\). Its source-affine
probe curvature satisfies \[
D_{s,1}^{\rm coop}
=\log\frac{g_1((1-2s)\rho)g_1((1+2s)\rho)}{g_1(\rho)^2}<0.          \tag{84}
\] These conclusions include every nonzero law
\(\nu_r\sim r^{-p}\mathcal L(r)\) with \(p>3\) and eventually positive
slowly varying \(\mathcal L\). No long-time limit is used.

\textbf{Proof.} Write \(O_x\) for the event that site \(x\) is open in
one disaster row. Poisson avoidance gives \[
P(O_x)=e^{-aA},\quad
P(O_x\cap O_{x+1})=e^{-a(A+C)},\quad
P(O_{x-1}\cap O_x\cap O_{x+1})=e^{-a(A+2C)}.                       \tag{85}
\] The number of origins of a length-\(r\) interval hitting \(k\)
consecutive sites is \(r+k-1\).

After one old row the hole set is exactly that row. At the next
deterministic erosion step the terminal site is open if either of its
two ancestors is open. The independent target row is open at that site
with probability \(e^{-bA}\). Inclusion-exclusion proves the first
formula in (82).

For two old rows, write \(A_x,B_x\) for the hole indicators in the first
and second rows. At an intermediate site, \[
H_{2,x}=B_x\vee(A_xA_{x-1}).
\] Let \(U_x\) be its open event. Independence across rows gives \[
P(U_x)=2e^{-2aA}-e^{-a(2A+C)}.
\] Both \(U_x\) and \(U_{x-1}\) require the second row open at two
adjacent sites. The first-row requirement is
\(O_{x-1}\cup(O_x\cap O_{x-2})\). For intervals of length at least two,
the incidence measures for the pair \(\{x-2,x\}\) and the triple
\(\{x-2,x-1,x\}\) coincide: any interval hitting the middle site hits an
endpoint. Hence the first-row union has probability \[
e^{-aA}+e^{-a(A+2C)}-e^{-a(A+2C)}=e^{-aA}.
\] It follows that \(P(U_x\cap U_{x-1})=e^{-a(2A+C)}\). The final
erosion step is open with probability \(2P(U_x)-P(U_x\cap U_{x-1})\),
giving \(g_2\).

Let \(f_j=\log g_j\). Taylor expansion of these explicit analytic
functions at zero gives \[
f_1(a)=-(A-C)a-C^2a^2+O(a^3),\qquad
f_2(a)=-(2A-3C)a-6C^2a^2+O(a^3).
\] The target factor cancels from every log ratio. Substituting
\(\ell_{i,j}=f_j(i\rho)-f_j(\rho)\) into (3) gives (83); its coefficient
is positive because \(A\ge2C>0\).

Finally, \[
f_1''(a)=-\frac{2C^2e^{-aC}}{(2-e^{-aC})^2}<0,\qquad a\ge0.
\] Strict concavity proves (84), including \(a_-=0\) at \(s=1/2\). The
zero-rate case is an ordinary finite update, so it needs no
zero-intensity stationary phase or limiting argument. \(\square\)

For a concrete law take \(\nu_r=\mathbf1_{\{r=2\}}+10^{-9}r^{-4}\),
\(r\ge2\). This has a genuine nonzero unbounded tail. At \(\rho=.1\), \[
2\le A\le2+10^{-9}/4,\qquad
1\le C\le1+5\cdot10^{-9}/48.
\] The bounds follow from decreasing-series integral comparisons after
the first term. Substitution in (82), with outward rational exponential
and log bounds, gives \[
.002675298<L<.002675300.                                            \tag{86}
\] For the pure dimer law the tighter enclosure is
\(.002675298677<L<.002675298678\). Equation (84) supplies a strict
negative probe curvature for the heavy-tailed law itself, for every
fixed permitted step.

The positive \(L\) rejects the exactly conditioned coverage class (60).
The two-moment reduction here is the \(L\le3\) case of the finite-cone
framework in {[}9{]}; the new evaluations concern the present
determinant and probe statistic. By Section 5.3 it does not alone reject
unrestricted Cox mixtures. Equation (84) rejects the affine-probe
contract even under arbitrary allowed mixing. For a three-arm
residual-mixture test one must compare \(L\) with a separately certified
allowance (45), or add the two probes and apply Theorem 18.

\section{Statements and declarations}\label{statements-and-declarations}

\textbf{Competing interests.} The author is employed by a public fund
management institution in China. This research was conducted
independently and does not represent the views of the author's employer,
any fund, or any client. The study did not use non-public employer or
client information and does not constitute investment advice.

\textbf{Data and code availability.} All results are mathematical. The
accompanying reproducibility directory contains deterministic analytic
certificates, synthetic count fixtures, the finite count calculator, and
the half-step profile and polynomial-certificate modules. The proofs and
explicit probability arrays are contained in this manuscript. No
empirical dataset or original-field simulation is used.

\textbf{Declaration of generative AI and AI-assisted technologies in the
writing process.} During the preparation of this work, the author used
OpenAI GPT-6.1 Sol and xAI Grok 4.7 to assist with literature synthesis,
development of argumentative and theoretical structure, expansion of the
author's propositions into manuscript drafts, mathematical and code
checks, and language revision. The author takes responsibility for the
content. No AI system is listed as an author. This declaration records
the tools used and does not assert that a human has independently
certified every proof or line of code.

\section{References}\label{references}
\begingroup
\interlinepenalty=10000
\clubpenalty=10000
\widowpenalty=10000

{[}1{]} Last, G. and Penrose, M. (2017). \emph{Lectures on the Poisson
Process}. Cambridge University Press.
\url{https://doi.org/10.1017/9781316104477}. Author manuscript, 21 August
2017: \url{https://stoch.math.kit.edu/img/Last/lastpenrose2017.pdf}.

{[}2{]} Balabdaoui, F., Durot, C. and Jankowski, H. (2019). Least
squares estimation in the monotone single index model. \emph{Bernoulli}
\textbf{25}(4B), 3276--3310. \url{https://doi.org/10.3150/18-BEJ1090}.
\href{https://arxiv.org/abs/1610.06026v2}{Author version 2}.

{[}3{]} Wainwright, M. J. and Jordan, M. I. (2008). Graphical models,
exponential families, and variational inference. \emph{Foundations and
Trends in Machine Learning} \textbf{1}(1--2), 1--305.
\url{https://doi.org/10.1561/2200000001}.

{[}4{]} Maurer, A. and Pontil, M. (2009). Empirical Bernstein bounds and
sample variance penalization. In \emph{Proceedings of the 22nd Annual
Conference on Learning Theory}.
\href{https://www.cs.mcgill.ca/~colt2009/papers/012.pdf}{Official
conference paper}. \href{https://arxiv.org/abs/0907.3740v1}{Author
version 1}.

{[}5{]} Rakovszky, T., Gopalakrishnan, S. and von Keyserlingk, C.
(2024). Defining stable phases of open quantum systems. \emph{Physical
Review X} \textbf{14}(4), 041031.
\url{https://doi.org/10.1103/PhysRevX.14.041031}.

{[}6{]} Surgailis, D. (2024). Scaling limits of nonlinear functions of
random grain model, with application to Burgers' equation.
\emph{Stochastic Processes and their Applications} \textbf{174}, 104390.
\url{https://doi.org/10.1016/j.spa.2024.104390}.
\href{https://arxiv.org/abs/2212.12203v2}{Author version 2}.

{[}7{]} Balan, T. A. and Putter, H. (2019). Nonproportional hazards and
unobserved heterogeneity in clustered survival data: When can we tell
the difference? \emph{Statistics in Medicine} \textbf{38}(18),
3405--3420. \url{https://doi.org/10.1002/sim.8171}.

{[}8{]} Bertanha, M. and Moreira, M. J. (2020). Impossible inference in
econometrics: Theory and applications. \emph{Journal of Econometrics}
\textbf{218}(2), 247--270.
\url{https://doi.org/10.1016/j.jeconom.2020.04.016}.
\href{https://arxiv.org/abs/1612.02024v5}{Author version 5}.

{[}9{]} Huang, M. (2026). \emph{Finite-preparation response under
heavy-tailed catastrophes: exact amplitudes and separation from Poisson
coverage}. Zenodo preprint, version 1, published 3 November 2026.
\href{https://doi.org/10.5281/zenodo.23912425}{Version DOI}.

{[}10{]} Heckman, J. J., Robb, R. and Walker, J. R. (1990). Testing the
mixture of exponentials hypothesis and estimating the mixing
distribution by the method of moments. \emph{Journal of the American
Statistical Association} \textbf{85}(410), 582--589.
\href{https://doi.org/10.1080/01621459.1990.10476239}{DOI}. The
historical summary in Section 1 uses the
\href{https://www.tandfonline.com/doi/abs/10.1080/01621459.1990.10476239}{publisher
abstract}, checked 11 November 2026. The full article was unavailable
for this revision; the detailed moment-condition and test-statistic
comparison uses the open text of {[}11{]}.

{[}11{]} Robb, R., Frydman, H. and Robertson, A. (2017). Heterogeneity
versus duration dependence with competing risks: an application to the
labor market. \emph{Applied Stochastic Models in Business and Industry}
\textbf{33}(5), 465--475. \href{https://doi.org/10.1002/asmb.2242}{DOI
and open text}.

{[}12{]} Liao, J. G. and Berg, A. (2019). Sharpening Jensen's
inequality. \emph{The American Statistician} \textbf{73}(3), 278--281.
\href{https://doi.org/10.1080/00031305.2017.1419145}{DOI}.
\href{https://arthurberg.com/papers/Liao_19.pdf}{Author-hosted text}.

{[}13{]} Gautschi, W. (2002). The interplay between classical analysis
and (numerical) linear algebra---a tribute to Gene H. Golub.
\emph{Electronic Transactions on Numerical Analysis} \textbf{13},
119--147.
\href{https://etna.ricam.oeaw.ac.at/vol.13.2002/pp119-147.dir/pp119-147.pdf}{Journal
text}. \href{https://web.stanford.edu/class/cme335/Golub.pdf}{Author
text}.

{[}14{]} Bertsimas, D. and Popescu, I. (2005). Optimal inequalities in
probability theory: a convex optimization approach. \emph{SIAM Journal
on Optimization} \textbf{15}(3), 780--804.
\href{https://doi.org/10.1137/S1052623401399903}{DOI}.
\href{https://www.mit.edu/~dbertsim/papers/MomentProblems/Optimal-inequalities-in-probability-theory-A-convex-optimization-approach-SIAM15.pdf}{Author-hosted
text}.

{[}15{]} Chen, M., Gao, C. and Ren, Z. (2016). A general decision theory
for Huber's \(\epsilon\)-contamination model. \emph{Electronic Journal
of Statistics} \textbf{10}(2), 3752--3774.
\href{https://doi.org/10.1214/16-EJS1216}{DOI}.
\href{https://arxiv.org/abs/1511.04144v2}{Author version 2, revised 16
January 2017}.

{[}16{]} Palomba, F. (2026). \emph{Sensitivity Analysis in Population
Shares}. Working paper, version 3 November 2026, accessed 4 November
2026.
\href{https://filippopalomba.github.io/assets/docs/Palomba_2026_JMP.pdf}{Author
manuscript}.

{[}17{]} Huang, M. (2026). \emph{An exact moment criterion for survival
under renewed spatial catastrophes}. Zenodo preprint, version 1,
published 3 November 2026.
\href{https://doi.org/10.5281/zenodo.23911961}{Version DOI}.

{[}18{]} Kitagawa, J. and Pass, B. (2015). The multi-marginal optimal
partial transport problem. \emph{Forum of Mathematics, Sigma}
\textbf{3}, e17. \href{https://doi.org/10.1017/fms.2015.20}{DOI and open
text}.

{[}19{]} Lam, H. (2016). Robust sensitivity analysis for stochastic
systems. \emph{Mathematics of Operations Research} \textbf{41}(4),
1248--1275. \href{https://doi.org/10.1287/moor.2015.0776}{DOI}.
\href{https://www.columbia.edu/~khl2114/files/LamMOR7.pdf}{Author
manuscript}.

{[}20{]} Donoho, D. L. (1994). Statistical estimation and optimal
recovery. \emph{The Annals of Statistics} \textbf{22}(1), 238--270.
\href{https://doi.org/10.1214/aos/1176325367}{DOI}.
\href{https://web.stanford.edu/dept/statistics/cgi-bin/donoho/wp-content/uploads/2018/08/SEOR.pdf}{Author-hosted
scan}.

{[}21{]} Le, D., Pham, T., Rinaldo, A. and Ho, N. (2026). \emph{Weak
limits of parameter estimation in strongly identifiable mixture models}.
arXiv preprint 2610.25857, version 1, 19 October 2026.
\href{https://arxiv.org/html/2610.25857v1}{Versioned author text}.
\href{https://doi.org/10.48550/arXiv.2610.25857}{Preprint DOI}.

{[}22{]} Wu, Y. and Yang, P. (2020). Optimal estimation of Gaussian
mixtures via denoised method of moments. \emph{The Annals of Statistics}
\textbf{48}(4), 1981--2007.
\href{https://doi.org/10.1214/19-AOS1873}{DOI}.
\href{https://arxiv.org/html/1807.07237v2}{Author version 2, 13 April
2019}.

{[}23{]} Cai, T. T. and Low, M. G. (2004). An adaptation theory for
nonparametric confidence intervals. \emph{The Annals of Statistics}
\textbf{32}(5), 1805--1840.
\href{https://doi.org/10.1214/009053604000000049}{DOI}.
\href{https://arxiv.org/pdf/math/0503662v1}{Author reprint, arXiv
version 1}.

{[}24{]} Duchi, J. C. and Ruan, F. (2021). A constrained risk inequality
for general losses. In \emph{Proceedings of the 24th International
Conference on Artificial Intelligence and Statistics}, \emph{Proceedings
of Machine Learning Research} \textbf{130}, 802--810.
\href{https://proceedings.mlr.press/v130/duchi21a.html}{Published
version}. The comparison here uses the author preprint arXiv:1804.08116,
version 1, 22 April 2018.
\href{https://arxiv.org/html/1804.08116v1}{Versioned author text}.
\href{https://doi.org/10.48550/arXiv.1804.08116}{Preprint DOI}.

\endgroup
\end{document}